\documentclass[11pt,letterpaper,reqno]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{tgpagella}
\usepackage[letterpaper,left=27mm,right=27mm,top=26mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage{booktabs,array,longtable,enumitem,needspace,setspace}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz,tikz-cd}
\usetikzlibrary{arrows.meta,positioning,calc,fit,backgrounds,decorations.pathreplacing}
\definecolor{ink}{gray}{0}
\definecolor{accent}{gray}{.15}
\definecolor{warm}{gray}{.35}
\definecolor{pale}{gray}{.96}
\definecolor{palewarm}{gray}{.91}
\usepackage[unicode,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,
 urlcolor=MidnightBlue,bookmarksnumbered=true,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Ladder generators and Orlov spectra},
 pdfauthor={Nuno Filipe Cardoso},
 pdfsubject={Generation times in derived categories of smooth projective varieties},
 pdfkeywords={Orlov spectrum, diagonal spectrum, ladder generators, generation time, exceptional collections}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\introprooftarget}{}
\newcommand{\linkintroto}[1]{\def\introprooftarget{proof:#1}}
\newtheoremstyle{introstatement}{\topsep}{\topsep}{\itshape}{}%
  {\bfseries}{.}{.5em}%
  {\thmname{#1}\thmnumber{ \hyperlink{\introprooftarget}{#2}}\thmnote{ \textnormal{(#3)}}}
\theoremstyle{introstatement}
\newtheorem{introtheorem}[theorem]{Theorem}
\newtheorem{introproposition}[theorem]{Proposition}

\makeatletter
\newenvironment{mainproof}[2]
 {\begin{proof}[\normalfont\itshape\Hy@raisedlink{\hypertarget{proof:#2}{}}Proof of #1~\ref{#2}]}
 {\end{proof}}
\makeatother

\newcommand{\kk}{\mathbf{C}}

\newcommand{\RHom}{\operatorname{RHom}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\OSpec}{\operatorname{OSpec}}
\newcommand{\DSpec}{\operatorname{Spec}_\Delta}
\newcommand{\Ddim}{\operatorname{Ddim}}
\newcommand{\Rdim}{\operatorname{Rdim}}
\newcommand{\lev}{\operatorname{lev}}
\newcommand{\add}{\operatorname{add}}
\newcommand{\Cone}{\operatorname{Cone}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coker}{\operatorname{coker}}

\newcommand{\gen}[2]{\langle #1\rangle_{#2}}

\newcommand{\xto}[1]{\xrightarrow{#1}}

\newcommand{\OO}{\mathcal O}
\newcommand{\id}{\operatorname{id}}
\newcommand{\PP}{\mathbf{P}}
\newcommand{\FF}{\mathbf{F}}

\newcommand{\thick}{\operatorname{thick}}

\newcommand{\TT}{\mathcal T}

\newcommand{\Lcat}{\mathsf L}
\newcommand{\marr}[1]{\bar{#1}}
\newcommand{\equationlabelalias}[1]{\csname ltx@label\endcsname{#1}}

\newif\ifappendixsection
\AddToHook{cmd/appendix/after}{\appendixsectiontrue}
\AddToHook{cmd/subsection/before}{%
  \ifappendixsection\setcounter{theorem}{0}\else
    \ifnum\value{section}>1 \setcounter{theorem}{0}\fi\fi}
\newcommand{\bodytheoremnumber}{%
  \ifnum\value{subsection}=0 \thesection\else\thesubsection\fi.\arabic{theorem}}
\renewcommand{\thetheorem}{%
  \ifappendixsection\bodytheoremnumber\else
    \ifnum\value{section}=1 \thesection.\arabic{theorem}\else\bodytheoremnumber\fi
  \fi}
\numberwithin{equation}{subsection}
\renewcommand{\theequation}{\ifnum\value{subsection}>0 \thesubsection\else\thesection\fi.\arabic{equation}}

\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{1.45em}}
\makeatother
\setlist{itemsep=2pt,topsep=4pt,parsep=0pt}
\allowdisplaybreaks[2]
\AddToHook{begindocument/end}{\lefthyphenmin=2\relax\righthyphenmin=3\relax}
\hypersetup{bookmarksdepth=2}
\title{Ladder generators and Orlov spectra}
\author{Nuno Filipe Cardoso}
\date{}

\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\endgroup
\begin{abstract}
Let \(X\) be a complex projective space or smooth quadric of dimension
at least two, or a Hirzebruch surface. For every integer \(t\ge\dim X\)
we construct a vector bundle \(B_t\) of generation time \(t\) such that
the diagonal has level \(t\) with respect to \(B_t^\vee\boxtimes B_t\).
Our construction replaces two members of a full strong exceptional
collection by complexes with ladder-shaped differentials. Successive
deletions of rows and columns bound the levels of the omitted members,
and a single geometric witness, tested by an exact functor to the
derived category of a line quiver, proves that both bounds are exact.
We also construct algebraic families of bundles of fixed rank and
\(K_0\)-class in which the generation time and diagonal level coincide
and their common value is neither upper nor lower semicontinuous.
On the projective plane, this common value can jump by an arbitrarily
large amount in such families. Additivity of diagonal levels under exterior products extends
the realization theorem to products.
\end{abstract}

\begingroup
\normalsize
\setlength{\parskip}{0pt}
\hypersetup{linktoc=page}
\tableofcontents
\endgroup

\section{Introduction}
\label{ch:introduction}\label{sec:intro:main}\label{sec:intro:literature}

Let \(X\) be a smooth projective variety over \(\kk\), and write
\(D^b(X)\) for the bounded derived category of coherent sheaves on \(X\).
Given an object that generates \(D^b(X)\) in exactly \(t\) cones, can one
find a vector bundle that does the same?

The difficulty is twofold. One must find a way to build every object
from the bundle in at most \(t\) cones and exhibit an object for which
fewer cones do not suffice. We shall give the bundle and such an
object together.

For objects \(G,F\) of \(D^b(X)\), the \emph{level} \(\lev_G(F)\)
is the least number of cones needed to build \(F\) from \(G\), with
finite sums, shifts and direct summands of \(G\) at level zero. An
object \(G\) is a \emph{strong generator} if its generation time
\(\Theta_X(G)=\sup_{F\in D^b(X)}\lev_G(F)\) is finite. The set of all finite generation times is the \emph{Orlov
spectrum} \(\OSpec(X)\), and its minimum is the Rouquier dimension
\(\Rdim(X)\)~\cite{Rouquier,Orlov,BFK}. Orlov asked whether this spectrum
is bounded and whether it is an interval of integers~\cite[Questions~12--13]{Orlov}.
Even on \(\PP^1\), the question about bundles differs from that about
arbitrary objects. Every vector bundle splits into line bundles, and
a generating bundle must contain two distinct line bundles, so its
time is one by~\cite[Proposition~15]{Orlov}. The ordinary spectrum
is \(\{1,2\}\).

\subsection{Vector bundles and the diagonal spectrum}
\label{sec:intro:diagonal}

To bound the generation time of a strong generator, we seek a
construction that applies uniformly to every object of \(D^b(X)\).
The geometry of the diagonal provides a way to do this. Write
\(\Delta_X\) for the diagonal of \(X\times X\) and \(\boxtimes\)
for the derived exterior product. Ballard and Favero introduced
the \emph{diagonal dimension} of \(X\)~\cite[Definition~2.15]{BallardFavero},
which in our notation is
\[
 \Ddim(X)=\min_{A,G\in D^b(X)}\lev_{A\boxtimes G}(\OO_{\Delta_X}).
\]
Elagin and Lunts developed the corresponding notion for dg categories
and proved its agreement with the geometric definition~\cite[Section~4.1]{ElaginLunts}.

The structure sheaf \(\OO_{\Delta_X}\) is the kernel of the identity
functor. On the other hand, the integral transform with kernel
\(A\boxtimes G\) sends an object \(F\) to
\(R\Gamma(X,F\otimes A)\otimes_\kk G\), a finite direct sum of shifts
of \(G\). Since evaluation of an integral transform at \(F\) is
exact in the kernel, a construction of the diagonal from
\(A\boxtimes G\) in \(d\) cones gives a construction of every
\(F\) from \(G\) in at most \(d\) cones.

Minimizing over both factors measures the best possible diagonal
presentation, without recording its cost for a particular generator.
We therefore refine diagonal dimension by keeping the second factor
fixed. For a strong generator \(G\), define its
\emph{diagonal level} by
\[
 \delta_X(G)=\min_{A\in D^b(X)}\lev_{A\boxtimes G}(\OO_{\Delta_X}).
\]
Proposition~\ref{prop:optimal-factor} shows that the minimum is always
attained by the derived dual \(G^\vee\). As \(G\) varies over all
strong generators, the values of \(\delta_X(G)\) form the
\emph{diagonal spectrum} \(\DSpec(X)\).
By the kernel argument, the second factor of any finite diagonal
construction must be a strong generator. It follows that
\[
 \Theta_X(G)\le\delta_X(G),\qquad
 \min\DSpec(X)=\Ddim(X).
\]
The equality is the diagonal analogue of
\(\min\OSpec(X)=\Rdim(X)\).

The inequality can be strict. On a smooth projective curve of
positive genus, Orlov constructs a vector bundle of generation time
one~\cite[Theorem~6 and its proof]{Orlov}, while Olander proves that
the diagonal dimension is two~\cite{Olander}.

\Needspace{11\baselineskip}
Our first result exhibits vector bundles for which the ordinary
generation time and the diagonal level attain the same prescribed
value.

\linkintroto{thm:paper:main}
\begin{introtheorem}[Simultaneous realization]\label{thm:paper:main}\label{thm:intro:pn}\label{thm:intro:quadrics}\label{thm:intro:hirz}
Let \(X=X_1\times\cdots\times X_m\), where \(m\ge1\) and
\(\dim X\ge2\). Suppose that each \(X_i\) is a positive-dimensional
projective space, a smooth quadric of dimension at least two,
or a Hirzebruch surface.
For every integer \(t\ge\dim X\) there is a vector bundle \(B_t\)
such that
\[
 \Theta_X(B_t)=\delta_X(B_t)
   =\lev_{B_t^\vee\boxtimes B_t}(\OO_{\Delta_X})=t.
\]
In particular,
\[
 \OSpec(X)=\DSpec(X)=\{\,t\in\mathbf Z:t\ge\dim X\,\}.
\]
\end{introtheorem}

Ballard, Favero and Katzarkov recorded that the Orlov spectrum of
\(\PP^n\) contains \(n,n+1,\ldots,2n\) and suggested that these
might be all its elements~\cite[Remark~2.27]{BFK}.
Already on \(\PP^2\), the bundle \(B_5\) constructed in
Section~\ref{sec:plane-extension} has rank twenty and generation time five.

In fact, Theorem~\ref{thm:paper:main} shows that the spectrum of
\(\PP^n\) is unbounded for every \(n\ge2\). This answers the first
part of Orlov's Question 12 in the negative. For every variety in the
theorem the spectrum is an interval of integers, giving an affirmative
answer to Question 13 in these cases.

\subsection{Ladder generators}
\label{sec:intro:organization}

The usefulness of an exceptional collection is that it gives a
filtration of every object of the derived category. Starting with a
full strong exceptional collection, we replace two consecutive
members by complexes formed from them. The aim is to control exactly
the number of cones required to recover each of the omitted members.

Write the collection as \((P_1,\ldots,P_p,U,V,T)\) and put \(N=p+3\),
allowing \(p=0\). When \(p\ge1\), we may also replace the first
member by a block of mutually orthogonal objects and count that block
once (Corollary~\ref{lem:quad:block}). Suppose \(G\) contains all the
members outside the pair \(U,V\) as direct summands. To build an
arbitrary object, we first build the factors of its exceptional
filtration and then join them, using at most \(N-1\) cones.
This gives the estimate
\[
 \Theta_X(G)\le N-1+\lev_G(U)+\lev_G(V).
\]
Our construction prescribes the two levels on the right and makes
this inequality an equality.

\Needspace{8\baselineskip}
Consider, for instance, maps \(x,c_1,c_2\colon U\to V\) and the two-term
complex
\[
 U^{\oplus3}\xrightarrow{\left(\begin{smallmatrix}
 x & c_1 & 0\\ 0 & x & c_2
 \end{smallmatrix}\right)}V^{\oplus2}.
\]
The first source column and the first target row form a subcomplex
\(B=[U\xrightarrow{x}V]\), with \(U\) in degree \(-1\) and \(V\) in
degree zero. The quotient is
\([U^{\oplus2}\xrightarrow{(x\ \ c_2)}V]\), which in turn contains
a copy of \(B\). If the original rectangle and \(B\) are summands of
\(G\), taking these two successive quotients gives \(U[1]\) in at
most two cones. The triangle defining \(B\) then gives \(V\) in at
most one further cone.

This is the principle behind the \emph{ladder complexes} of
Definition~\ref{def:ladder-generators}. Together with the retained
members of the collection and the basic block \(B\), a rectangle
with \(r\) rows forms a \emph{ladder generator} and gives bounds \((r,r+1)\) for the levels
of \(U,V\) by successive single deletions. To realize the other
parity of the excess \(t-(N-1)\), take a rectangle with \(2s-1\) rows, repeat a map in alternate
positions on the superdiagonal, and include the corresponding square
complex in the generator. One can then delete two rows and columns
in a single cone. After \(s-1\) such deletions, the last row allows
one to recover either member in one further cone, giving bounds
\((s,s)\).

Why can neither member be recovered more quickly? Under the
compatibility conditions of Section~\ref{subsec:tools:ladder-compatibility},
the ladder theorem (Theorem~\ref{thm:tools:ladder}) detects the sum of
the levels on a single object \(K\), called a \emph{witness}. Let
\(e_U,e_V\) be the bounds just obtained and put \(d=N-1+e_U+e_V\).
We construct an exact functor to the derived category of a linearly
oriented quiver and find \(d\) composable paths whose individual actions
vanish on the cohomology of the image of \(G\). Their product, however, acts
nontrivially on the cohomology of the image of \(K\). This forces
\(\lev_G(K)\ge d\), by the annihilator estimate of
Lemma~\ref{lem:tools:annihilator}.

There is also a geometric upper bound for the diagonal level.
The exceptional filtration of the diagonal gives a first factor
\(A\) depending only on the ordered collection, and combining the
estimates yields
\[
\begin{aligned}
 d\le \lev_G(K)\le \Theta_X(G)
     &\le \delta_X(G)\le \lev_{A\boxtimes G}(\OO_{\Delta_X})\\
     &\le N-1+\lev_G(U)+\lev_G(V)\le d .
\end{aligned}
\]
In particular both recovery levels are exact. Over a prescribed
finite range of generation times we can choose the collection,
the witness \(K\) and the first factor \(A\) once and for all, even
though the detecting functor may vary with the generator.

In the next statement \(Q^n\) denotes a smooth quadric of dimension
\(n\) and \(\FF_a\) the \(a\)-th Hirzebruch surface.

\Needspace{9\baselineskip}
\linkintroto{cor:fixed-range}
\begin{introtheorem}[A common collection and witness]\label{cor:fixed-range}
Let \(X=\PP^n\) with \(n\ge2\) or \(X=Q^n\) with \(n\ge3\), and
put \(N=n+1\). For \(X=\FF_a\) with \(a\ge0\), put \(N=4\).
For each integer \(t_0\ge N-1\) there are a full strong exceptional
collection of bundles grouped into \(N\) consecutive orthogonal blocks,
two consecutive singleton blocks with entries \(U,V\), a perfect witness
\(K\), and a vector bundle \(A\) constructed from the ordered
collection with the following property.

For every integer \(t\) with \(N-1\le t\le t_0\) there is a vector
bundle \(B_t\) containing the sum of the entries outside the pair
as a direct summand. For \(j=t-(N-1)\),
\[
 (\lev_{B_t}(U),\lev_{B_t}(V))
    =(\lfloor j/2\rfloor,\lceil j/2\rceil),\qquad
 \lev_{B_t}(K)=\Theta_X(B_t)=\delta_X(B_t)
    =\lev_{A\boxtimes B_t}(\OO_{\Delta_X})=t.
\]
At \(t=N-1\) we take \(B_{N-1}\) to be the sum of the whole collection.
\end{introtheorem}

For a finite list of generators, direct sums would already supply a
common witness and a common first factor. The point here is to use
one geometric witness and one diagonal filtration associated to a
single collection, while prescribing the two recovery levels
individually.

On projective spaces and quadrics the large Hom space required by
the ladder is obtained by mutating the exceptional collection.
We choose the differentials of the nonempty ladder complexes to be
fibrewise injective and take their locally free cokernels. On a
Hirzebruch surface an analogous construction uses a twist along
the ruling and additional rows and columns arising from the retained
line bundles. Here both kernels and cokernels are needed.
The upper endpoint \(t_0\) determines how many maps the construction
requires and thus how far one must mutate or twist.

\begin{center}
\small
\begin{tabular}{@{}llcll@{}}
\toprule
Variety & Collection & $N$ & Witness & Times with common witness\\
\midrule
$\PP^n$ ($n\ge2$) & \hyperref[cor:projective:bundle]{Mutated Beilinson} & $n+1$ & Koszul & $n\le t\le t_0$\\
$Q^n$ ($n\ge3$) & \hyperref[cor:quad:bundle]{Mutated Kapranov} & $n+1$ & Spinor & $n\le t\le t_0$\\
$\FF_a$ & \hyperref[thm:hirz:bundle-spectrum]{Ruling} & $4$ & Divisor & $3\le t\le t_0$\\
\bottomrule
\end{tabular}
\end{center}
The sum of the ruling collection has generation time three. For the time-two bundle
on a Hirzebruch surface, including the quadric surface
\(Q^2\simeq\FF_0\), we use the diagonal resolution underlying
Proposition~\ref{prop:hirz:two}.

\Needspace{8\baselineskip}
\subsection{Variation in families}
\label{sec:intro:variation}

Can generation time vary in a family of bundles of fixed rank and
\(K_0\)-class? In a ladder, changing one map can save a cone.

On \(\PP^2\), take the collection \((U,V,W)\) and fibrewise
independent maps \(x,u\colon U\to V\) of Section~\ref{sec:plane-extension}. Put
\[
 E=\coker(x),\qquad D=D_u=\coker(x\ \ u),\qquad B_5=W\oplus E\oplus D.
\]
The exact sequences
\[
 0\to U\to E\to D\to0,\qquad 0\to U\to V\to E\to0
\]
give recovery levels at most one for \(U\) and two for \(V\).
Joining the three exceptional factors costs two more cones, so the
generation time is at most \(1+2+2=5\). The witness proves equality.

Now fix \(B_5\) and let \(C_\eta\) be the middle term of
\(0\to E\to C_\eta\to E\to0\), with
\(\eta\in\Ext^1(E,E)\). Here \(\rk B_5=20\) and
\(\rk E=4\), so all \(B_5\oplus C_\eta\) have rank 28 and
class \([B_5]+2[E]\) in \(K_0(\PP^2)\).
For the split extension we add two copies of a summand we already
have, so the time remains five. But consider the extension whose
middle term is the cokernel of the square
\(
 \left(\begin{smallmatrix}x&u\\0&x\end{smallmatrix}\right).
\)
Projection onto the first target summand followed by \(V\to D\)
induces a new exact sequence
\[
 0\longrightarrow V\longrightarrow C_\eta\longrightarrow D\longrightarrow0 .
\]
Both \(U\) and \(V\) can now be recovered in one cone from the summands
of \(B_5\oplus C_\eta\). The new upper bound is \(1+1+2=4\),
and again the witness proves equality.

Which extensions give this saving? By Theorem~\ref{thm:self-extension-family},
exactly one point of \(\PP\Ext^1(E,E)\simeq\PP^{37}\) does so.
It is the projectivization of the kernel of
\(\Ext^1(E,E)\to\Ext^1(E,D)\) induced by the quotient \(E\to D\).
Equivalently, these are the middle terms admitting \(D\) as a
quotient with kernel \(V\). Generation time and diagonal level coincide throughout the family. The same description
holds on \(\PP^n\), \(n\ge2\), and \(Q^n\), \(n\ge3\), with times
\(n+2\) and \(n+3\).

In the affine extension space the locus of the smaller value is a
line with its origin removed. This set is neither open nor closed,
so both upper and lower semicontinuity fail for each invariant.
On the distinguished line the time rises at the origin. On an affine
line meeting the distinguished line only at a nonzero point, the time
drops at that point. Every other line through the origin has constant time.

In the plane the saving can be made arbitrarily large. Instead of
adjoining a single square, we adjoin two squares that recover the
omitted pair directly from a long rectangle on a special locus.

\linkintroto{thm:large-jumps}
\begin{introtheorem}[Arbitrarily large jumps on the plane]\label{thm:large-jumps}
For every integer \(r\ge1\) there is a vector bundle
\(\mathcal G\) on \(\PP^2\times\mathbf{A}^2\) whose restrictions to the
planes \(\PP^2\times\{(\lambda,\mu)\}\) are strong generators of constant
rank and \(K_0(\PP^2)\)-class. There is a perfect complex \(K\) on
\(\PP^2\), independent of the parameter \((\lambda,\mu)\), such that
\[
 \lev_{\mathcal G_{\lambda,\mu}}(K)
 =\Theta_{\PP^2}(\mathcal G_{\lambda,\mu})
 =\delta_{\PP^2}(\mathcal G_{\lambda,\mu})
 =\begin{cases}
 4,&\mu=0,\ \lambda\ne0,\\
 2r+3,&\text{otherwise}.
 \end{cases}
\]
\end{introtheorem}

Thus the jump \(2r-1\) is unbounded even on a fixed surface.
The rank of the bundles may depend on \(r\).

On Hirzebruch surfaces there are also pencils of bundles in which
both invariants drop by one at a single point
(Proposition~\ref{rem:hirz:time-specialization}).

\paragraph{Organization of the paper.}
Section~\ref{ch:general} gives the general estimates,
Section~\ref{sec:paper:ladders} the ladder theorem, and
Sections~\ref{ch:projective}--\ref{ch:hirzebruch} the geometric
constructions. Section~\ref{sec:diagonal-sharpness} completes the proofs
of Theorems~\ref{thm:paper:main} and~\ref{cor:fixed-range} and treats
exterior products. Section~\ref{sec:variation} studies variation in
families on projective spaces and quadrics, culminating in the proof
of Theorem~\ref{thm:large-jumps}. The appendices give the line-quiver
calculation and the verification of the compatibility conditions.

\paragraph{Conventions.}\label{sec:intro:conventions}
For smooth projective \(X\) over \(\kk\) we identify \(D^b(X)\)
with \(\operatorname{Perf}(X)\), the category of perfect complexes.
Tensor products, pullbacks and duals in derived categories are derived.
Complexes are cohomologically graded, with \([U\to V]\) in degrees
\((-1,0)\). We count cones from zero, as in~\cite[Definitions~2.1--2.2]{BFK}.
Our \(\gen Gd\) is Rouquier's \(\langle G\rangle_{d+1}\)
in~\cite[Section~3.1]{Rouquier}.

\section{Generation levels and exceptional filtrations}\label{ch:general}

The two ingredients of the ladder theorem are an upper bound from
the exceptional filtration and a lower bound detected by an exact
functor. We develop both estimates here and establish the corresponding
bound for the diagonal.

\subsection{Levels, ghosts and exact functors}\label{sec:tools:detectors}\label{sec:tools:ghosts}
\label{sec:tools:conventions}

Let $\mathcal T$ be a triangulated category. For a full subcategory $\mathcal A$, let $\add\mathcal A$ denote its closure under finite sums, isomorphisms and direct summands that exist in $\mathcal T$, and put $\gen{\mathcal A}0=\add\{A[j]:A\in\mathcal A,\ j\in\mathbf Z\}$. Write $\mathcal A*\mathcal B$ for the objects occurring in triangles $A\to Z\to B\to A[1]$, with $A\in\mathcal A$ and $B\in\mathcal B$, and set
\[
\mathcal A\diamond\mathcal B
=\bigl\langle\gen{\mathcal A}0*\gen{\mathcal B}0\bigr\rangle_0.
\]
For a single object $G$, this gives
\[
\gen G0=\add\{G[j]:j\in\mathbf Z\},\qquad
\gen G{d+1}=\gen Gd\diamond\gen G0.
\]
The index $d$ counts the number of cones, consistently with the introduction.

\begin{definition}[Levels and generation times]\label{def:levels}
The level \(\lev_G(Z)\) of \(Z\) with respect to \(G\) is the least \(d\ge 0\)
such that \(Z\in\gen Gd\), or \(\infty\) if no such \(d\) exists.
An object \(G\) is a classical generator if \(\thick(G)=\TT\).
It is a strong generator if there is a finite \(d\) such that \(\TT=\gen Gd\).
The least such \(d\) is its generation time \(\Theta_\TT(G)\), with
value \(\infty\) if no bound exists. The finite times form the Orlov
spectrum \(\OSpec(\TT)\). Its minimum is the Rouquier dimension
\(\Rdim(\TT)\), and its supremum is the ultimate dimension.
\end{definition}

Here \(\thick(G)\) is the smallest full triangulated subcategory containing
\(G\) and closed under direct summands. We omit the subscript in \(\Theta_\TT\)
when the category is fixed. For a smooth projective \(X\) we identify
\(D^b(X)=D^b(\operatorname{coh}X)\) with \(\operatorname{Perf}(X)\)
and use the subscript \(X\).
All categories considered here have strong generators. The level of a nonempty finite direct sum is the maximum of its summands' levels, and an exact equivalence preserves levels.

For the abstract exceptional-collection and spectrum arguments we work with $\kk$-linear, idempotent-complete, Ext-finite categories, so that $\Hom^*(A,B)=\bigoplus_j\Hom(A,B[j])$ is finite-dimensional for every $A,B$. For the tilting realization in Corollary~\ref{cor:tools:collection-realization} we use a dg enhancement. Derived categories of smooth projective varieties and their admissible subcategories satisfy these hypotheses. The auxiliary target algebra in Proposition~\ref{prop:tools:strict} need only be right noetherian.

Complexes are cohomologically graded, with $K[1]^j=K^{j+1}$ and $d_{K[1]}=-d_K$. We use the source-first cone convention
\[
\Cone(u)=K[1]\oplus L,\qquad
d_{\Cone(u)}=\begin{pmatrix}-d_K&0\\u&d_L\end{pmatrix}
\quad(u:K\to L).
\]
The associated distinguished triangle is $K\xrightarrow uL\to\Cone(u)\to K[1]$. In particular, the notation $[U\to V]$ means that $U$ is placed in degree $-1$ and $V$ in degree zero.

\subsubsection{Annihilator ideals and lower bounds}

A \(G\)-ghost is a morphism \(f\) with \(\Hom^*(G,f)=0\). A composite
of \(s+1\) \(G\)-ghosts out of an object of \(\gen Gs\) vanishes. In the
Ext-finite setting, if a nonzero object has level \(s\ge1\), there is a
nonzero composite of \(s\) \(G\)-ghosts out of it
\cite[Lemma~2.17]{BFK}. We will use this criterion for kernels and
products. For the ladder lower bound we will use the following
annihilator estimate on cohomology. See also~\cite{Christensen,ABIM}.

Let $\Gamma$ be an ordinary right noetherian algebra, and let $\operatorname{mod}\text{-}\Gamma$ denote its category of finitely generated right modules. For a two-sided ideal $J\subseteq\Gamma$, the notation $H^*(E)J=0$ means $H^i(E)J=0$ in every degree $i$. All powers below are products of two-sided ideals, with $J^0=\Gamma$.

Let $\Lambda$ be the path algebra of a linearly oriented type-$A$ quiver, with arrows towards increasing vertex labels. We multiply its paths in travel order. If $\alpha:i\to j$ and $\gamma:j\to k$, then $\alpha\gamma$ is the path $i\to j\to k$. Thus $e_i\alpha=\alpha=\alpha e_j$, and right multiplication by $\alpha$ on a module $\mathcal M$ gives $\mathcal M e_i\to\mathcal M e_j$. For morphisms of objects in a category we use the usual convention $gf=g\circ f$.

The interval module $[a,b]$ has a copy of $\kk$ at each vertex from $a$ to $b$, zero elsewhere, and identity maps within its support. Its nonzero submodules are the suffixes $[a',b]$, and its nonzero quotients are the prefixes $[a,b']$, up to isomorphism. Write $S_i=[i,i]$ for the simple at $i$. On a line ending at $M$, the projective right module $e_i\Lambda$ is $[i,M]$.

\begin{lemma}[Annihilator estimate]\label{lem:tools:annihilator}
Suppose $E\in D^b(\operatorname{mod}\text{-}\Gamma)$ and $H^*(E)J=0$. Then
\[
H^*(Z)J^{d+1}=0\qquad(Z\in\gen Ed).
\]
More generally, for nonnegative integers $a,b$, a distinguished triangle $A\to Z\to C\to A[1]$ with $H^*(A)J^a=0$ and $H^*(C)J^b=0$ satisfies $H^*(Z)J^{a+b}=0$.
\end{lemma}

\begin{proof}
In the long exact cohomology sequence, $H^i(Z)J^b$ maps to zero in $H^i(C)$, so it lies in the image of $H^i(A)$ and is killed by $J^a$. This proves the triangle assertion. Induction on $d$ gives the first assertion, since annihilation is preserved by sums, shifts, and summands.
\end{proof}

A path acts nontrivially on an interval precisely when both endpoints lie in its support. For example, the path across $[a,a+d]$ has $d$ arrows. If the arrow ideal annihilates the generator's cohomology, the lemma gives $[a,a+d]$ level at least $d$. An exact functor lets us use this calculation in the geometric category.

\subsubsection{Lower bounds from exact functors}

An exact functor $\Phi:\mathcal T\to\mathcal S$ preserves the sums, shifts, summands and triangles in a generation filtration. By the definition of $\gen Gd$,
\[
X\in\gen Gd\quad\Longrightarrow\quad\Phi X\in\gen{\Phi G}d.
\]
If the image $\Phi K_{\mathrm{wit}}$ requires at least $d$ cones from $\Phi G$, the original witness requires at least $d$ cones from $G$. We call a functor used in this way a detector.

\begin{corollary}[A lower bound from an exact functor]
\label{cor:tools:detector}
Let $\Gamma$ be a right noetherian algebra and $J\subset\Gamma$ a two-sided ideal. Suppose $\Phi:\mathcal T\to D^b(\operatorname{mod}\text{-}\Gamma)$ is exact and $H^*(\Phi G)J=0$. If $d\ge1$ and $H^i(\Phi K_{\mathrm{wit}})J^d\ne0$ for some $i$, then $\lev_G(K_{\mathrm{wit}})\ge d$.
\end{corollary}

\begin{proof}
If $K_{\mathrm{wit}}\in\gen G{d-1}$, exactness of $\Phi$ and Lemma~\ref{lem:tools:annihilator} would imply $H^*(\Phi K_{\mathrm{wit}})J^d=0$, contrary to the hypothesis.
\end{proof}

In the terminology of the co-ghost lemma~\cite[Lemma~2.13]{BFK}, a path $\gamma:i\to j$ annihilating $H^*(\Phi G)$ induces a $\Phi G$-co-ghost $e_j\Lambda\to e_i\Lambda$. Indeed, precomposition under $\Hom(e_i\Lambda,\Phi G[q])\simeq H^q(\Phi G)e_i$ acts by right multiplication by $\gamma$ and is zero in every degree.

On a line quiver, let $a_0<\cdots<a_d$ lie in one witness interval. Suppose that no interval in the cohomology of $\Phi G$ contains both endpoints of any path $a_i\to a_{i+1}$. These paths generate a two-sided ideal annihilating that cohomology. Their product survives on the witness interval, so Corollary~\ref{cor:tools:detector} gives level at least $d$, one cone for each connecting path.

\subsubsection{Constructing the exact functor}

\begin{proposition}[Totalization of an additive functor]
\label{prop:tools:strict}
Let $\mathcal C$ be an additive category and $\Gamma$ a right noetherian algebra. Let $F:\mathcal C\to C^b(\operatorname{mod}\text{-}\Gamma)$ be an additive functor, with chain maps as morphisms in the target. Applying $F$ termwise and totalizing gives the first functor in the exact composite
\[
K^b(\mathcal C)\xrightarrow{\operatorname{Tot}F} K^b(\operatorname{mod}\text{-}\Gamma)
\longrightarrow D^b(\operatorname{mod}\text{-}\Gamma).
\]
If each $F(C)$ has projective terms, the totalization functor takes values in $K^b(\operatorname{proj}\text{-}\Gamma)$.
\end{proposition}

\begin{proof}
Applying $F$ to a bounded complex in $\mathcal C$ gives a double complex. Its horizontal differential $d_h$ comes from the source and its vertical differential $d_v$ from the assigned complexes. Functoriality gives $d_h^2=0$, and the chain-map condition gives $d_hd_v=d_vd_h$. Hence
\[
d_{\mathrm{tot}}=d_h+(-1)^p d_v
\]
squares to zero on bidegree $(p,q)$. A horizontal homotopy $h$ consists of chain maps for $d_v$ and lowers $p$ by one. The vertical terms in $d_{\mathrm{tot}}h+hd_{\mathrm{tot}}$ are therefore $(-1)^{p-1}d_vh+(-1)^phd_v=0$. The same sign convention identifies the totalization of a horizontal cone with the cone of the totalized map, so the functor on the homotopy category is exact. If the assigned terms are projective, so are the total complexes.
\end{proof}

\begin{corollary}[Realization on a full strong exceptional collection]\label{cor:tools:collection-realization}
Let $\mathcal T$ be a dg-enhanced, idempotent-complete triangulated category with a full strong exceptional collection $(E_1,\ldots,E_N)$, and let $\mathcal E$ be the full $\kk$-linear subcategory on these objects. Let $\Gamma$ be a right noetherian $\kk$-algebra. A $\kk$-linear assignment $F:\mathcal E\to C^b(\operatorname{proj}\text{-}\Gamma)$ preserving identities and composition as chain maps induces an exact functor
\[
\mathcal T\simeq K^b(\add\mathcal E)
  \xrightarrow{\ \operatorname{Tot}F\ }D^b(\operatorname{mod}\text{-}\Gamma).
\]
\end{corollary}
\begin{proof}
Put $P=\bigoplus_i E_i$ and $\Gamma_P=\End(P)$. Fullness and strongness make $P$ a tilting generator. Its dg endomorphism algebra has cohomology concentrated in degree zero, so its nonpositive truncation is quasi-isomorphic both to that dg algebra and to $\Gamma_P$. Derived Morita theory identifies $\mathcal T$ with $K^b(\operatorname{proj}\text{-}\Gamma_P)$ by derived Hom from $P$~\cite[Sections~4.3 and~8.2]{KellerDeriving}\cite[Proposition~3.15 and the preceding construction]{Rouquier}. With $e_i$ the idempotent of $E_i$, this equivalence takes $E_i$ to $e_i\Gamma_P$ and identifies $\add\mathcal E$ with $\operatorname{proj}\text{-}\Gamma_P$.

Extend $F$ to finite sums by matrices and to summands by taking images of idempotent chain maps. These images are subcomplexes of projectives with projective terms. Proposition~\ref{prop:tools:strict} now applies. In module coordinates the functor is $-\otimes_{\Gamma_P}^{\mathbf L} F(P)$, since $F$ gives $F(P)$ a left $\Gamma_P$-action and $e_i\Gamma_P\otimes_{\Gamma_P} F(P)\simeq F(E_i)$.
\end{proof}

For a collection of bundles on a smooth projective variety, the inverse tilting equivalence is $-\otimes_{\Gamma_P}^{\mathbf L}P$, by Bondal's construction~\cite{Bondal} (see also~\cite[Proposition 2.24]{BallardFavero}). On $e_i\Gamma_P$ this is $E_i$, and on a bounded complex of such projectives it is the corresponding complex of bundles with its given differentials. We can therefore use the same row-deletion triangles in $K^b(\add\mathcal E)$ and in $D^b(X)$.

\subsection{Recovering the omitted terms of an exceptional collection}
\label{sec:tools:recovery-costs}\label{sec:tools:costs}\label{sec:tools:recovery}

The ladder arguments recover missing terms by triangles of two-term complexes. We use the following rule to combine the resulting filtrations.

A filtration of $Z$ with factors $F_1,\ldots,F_m$ means a sequence $0=Z_0\to Z_1\to\cdots\to Z_m=Z$ with triangles $Z_{i-1}\to Z_i\to F_i\to Z_{i-1}[1]$.

\begin{lemma}[Generation calculus]
\label{lem:tools:associativity}\label{prop:tools:cost}
The operation $\diamond$ is associative. For nonnegative integers $a,b$,
\[
\gen Ga\diamond\gen Gb\subseteq\gen G{a+b+1}.
\]
Consequently a filtration with $m\ge1$ factors of levels $e_1,\ldots,e_m$ satisfies
\begin{equation*}
\lev_G(Z)\le\sum_{i=1}^m e_i+m-1.
\end{equation*}
\end{lemma}

\begin{proof}
Associativity follows from the extension argument of Bondal and Van den Bergh~\cite[Lemma 2.2.1 and the ensuing discussion]{BvdB}. Thus the $a+1$ copies of $\gen G0$ in the first factor and the $b+1$ copies in the second can be grouped into $a+b+2$ successive factors. This gives the two-factor bound. Iterating it along the filtration adds $m-1$ cones to the sum of the $e_i$.
\end{proof}

A degreewise split short exact sequence of complexes gives a distinguished triangle in the homotopy category. In an abelian category every short exact sequence of complexes gives a triangle in the derived category~\cite[Tag 0152]{Stacks}. If one term of a triangle belongs to $\gen G0$ and a second has level at most $e$, the third has level at most $e+1$. Indeed, rotating the triangle puts the third term in the middle, and Lemma~\ref{lem:tools:associativity} applies since shifts preserve levels. This is the estimate we use at each row deletion.

\begin{definition}[Exceptional collections]\label{sec:tools:exceptional}
An object $E\in\mathcal T$ is \emph{exceptional} if $\Hom(E,E)=\kk$ and $\Hom(E,E[q])=0$ for every $q\ne0$. An ordered collection $(E_1,\ldots,E_N)$ is \emph{exceptional} if each $E_i$ is exceptional and $\Hom^*(E_j,E_i)=0$ for $j>i$. It is \emph{full} if $\thick(\bigoplus_iE_i)=\mathcal T$. It is \emph{strong} if $\Hom(E_i,E_j[q])=0$ for all $i,j$ and all $q\ne0$~\cite{Bondal}.
\end{definition}

A \emph{semiorthogonal decomposition} $\mathcal T=\langle\mathcal A_1,\ldots,\mathcal A_m\rangle$ consists of full triangulated subcategories such that $\Hom^*(A_j,A_i)=0$ for $A_j\in\mathcal A_j$, $A_i\in\mathcal A_i$, and $j>i$, and every object of $\mathcal T$ admits a filtration whose successive factors lie in $\mathcal A_m,\ldots,\mathcal A_1$, in that order. A subcategory is \emph{admissible} if its inclusion has both a left and a right adjoint~\cite[Definitions 3.1 and 3.5]{BFK}. In particular, a full exceptional collection gives
\[
\mathcal T=\langle\thick(E_1),\ldots,\thick(E_N)\rangle,
\qquad \thick(E_i)\simeq D^b(\operatorname{mod}\text{-}\kk).
\]

\begin{lemma}[Weighted exceptional filtration]\label{thm:tools:exceptional}\label{lem:weighted}
If $(E_1,\ldots,E_N)$ is a full exceptional collection of length $N\ge1$ and $E_i\in\gen G{e_i}$ for nonnegative integers $e_i$, then $G$ is a strong generator and
\[
\Theta(G)\le\sum_{i=1}^N e_i+N-1.
\]
\end{lemma}
\begin{proof}
The semiorthogonal filtration of any object has one factor in each $\thick(E_i)$, with zero factors allowed. Since $\thick(E_i)\simeq D^b(\operatorname{mod}\text{-}\kk)$, each factor is a finite sum of shifts of $E_i$ and has level at most $e_i$. Apply the filtration bound of Lemma~\ref{lem:tools:associativity}.
\end{proof}

Consecutive exceptional objects form an \emph{orthogonal block} if all graded Hom spaces between distinct members vanish in both directions. They may then be grouped into one filtration factor, a direct sum of shifts of the block objects. Its level is at most the largest of their levels.

\subsection{The diagonal spectrum and the optimal first factor}
\label{sec:diagonal-spectrum}

We can bound the generation time of \(G\) by building the kernel of the
identity functor. Fixing \(G\) as the second factor records how much
the diagonal construction costs for this particular generator.

\begin{definition}[Diagonal level and diagonal spectrum]\label{def:diagonal-spectrum}
Let \(X\) be a smooth projective variety over \(\kk\). Write \(\Delta_X\)
for its diagonal in \(X\times X\). The \emph{diagonal level} of \(G\in\operatorname{Perf}(X)\) is
\[
 \delta_X(G)=\min_{A\in\operatorname{Perf}(X)}
       \lev_{A\boxtimes G}(\OO_{\Delta_X}).
\]
The diagonal spectrum \(\operatorname{Spec}_\Delta(X)\) is the set of
\(\delta_X(G)\) for strong generators \(G\) of \(\operatorname{Perf}(X)\).
\end{definition}

We use derived tensor products and pullbacks. For any perfect \(M\)
on \(X\), the exact functor
\[
 K\longmapsto Rp_{2*}(p_1^*M\otimes K)
\]
sends \(\OO_{\Delta_X}\) to \(M\) and \(A\boxtimes G\) to
\(R\Gamma(X,M\otimes A)\otimes_\kk G\), a finite sum of shifts of \(G\).
Hence
\begin{equation}\label{eq:kernel-bound}
 \Theta_X(G)\le \delta_X(G),
\end{equation}
where we allow infinite time. In particular, a finite diagonal
presentation forces its second factor to be a strong generator.

For any strong \(G\), the level of the diagonal with respect to
\(G^\vee\boxtimes G\) is finite. To see this, choose an ample line bundle
\(L\) on \(X\). Each \((L\boxtimes L)^{-b}\) belongs to
\(\thick(G^\vee\boxtimes G)\), by generation on the two factors and
exactness of the exterior product in each variable. The negative powers
of \(L\boxtimes L\) classically generate \(\operatorname{Perf}(X\times X)\).
Indeed, successively resolve a vector bundle by sums of negative powers.
The kernels are vector bundles. A truncation of length \(\dim(X\times X)+1\)
presents the original bundle as a summand of the resulting complex
because the corresponding extension class vanishes by cohomological
dimension. Every perfect complex is built from vector bundles.
Together with~\eqref{eq:kernel-bound}, this also gives
\[
 \min\DSpec(X)=\Ddim(X),
\]
the geometric diagonal dimension of Ballard and Favero~\cite[Definition~2.15]{BallardFavero}. Elagin and Lunts identify it with the corresponding invariant of a dg enhancement~\cite[Section~4.1]{ElaginLunts}.

The left factor in Definition~\ref{def:diagonal-spectrum} can be
chosen from \(G\) itself. The following relative statement explains
the choice.

\begin{proposition}[Optimal first factor]\label{prop:optimal-factor}
Let \(X,Y\) be smooth projective varieties over \(\kk\) and
\(G\in\operatorname{Perf}(X)\). For a perfect kernel \(K\) on \(Y\times X\),
write \(p_Y,p_X\) for the projections and set
\[
 R_G K=Rp_{Y*}(K\otimes p_X^*G^\vee).
\]
Then
\[
 \min_{A\in\operatorname{Perf}(Y)}\lev_{A\boxtimes G}(K)
 =\lev_{R_G K\boxtimes G}(K).
\]
In particular,
\(\delta_X(G)=\lev_{G^\vee\boxtimes G}(\OO_{\Delta_X})\).
\end{proposition}

\begin{proof}
The functor \(L_G(A)=A\boxtimes G\) is left adjoint to \(R_G\).
Starting with \(K_0=K\), use the counit triangles
\[
 L_G R_G K_i \longrightarrow K_i \xrightarrow{u_i} K_{i+1}
      \longrightarrow L_G R_G K_i[1].
\]
After applying \(R_G\), the first map is split epic by the unit
identity. Thus \(R_G(u_i)=0\), so each \(u_i\) is an
\(A\boxtimes G\)-ghost for every \(A\).
Also \(R_G K_{i+1}\) is a summand of \(R_G L_G R_G K_i[1]\).
By the projection formula, \(R_G L_G(B)=B\otimes_\kk\RHom_X(G,G)\).
The second factor is a finite sum of shifts of \(\kk\), so every
\(R_G K_i\) belongs to \(\gen{R_G K}0\).

If \(\lev_{A\boxtimes G}(K)=s<\infty\), the composite
\(u_s\cdots u_0\) vanishes by the ghost lemma. By the octahedral
axiom its fibre is an iterated extension of the \(s+1\) objects
\(L_G R_G K_i\) for \(0\le i\le s\). This fibre has level at most
\(s\) for \(R_G K\boxtimes G\), and \(K\) is its direct summand.
This proves the asserted minimum. On the diagonal \(R_G K\simeq G^\vee\).
\end{proof}

\begin{lemma}[A fixed first factor for the diagonal]\label{lem:fixed-diagonal-filtration}\label{lem:diagupper}
Let $X$ be smooth projective over $\kk$ with a full exceptional collection
grouped into $N$ consecutive orthogonal blocks $\mathcal B_1,\dots,\mathcal B_N$.
There is a perfect complex $A$ on $X$, depending only on this ordered
collection, such that for every perfect $G$ giving each entry finite level,
\[
 \Theta_X(G)\ \le\ \delta_X(G)\
 \le\ \lev_{A\boxtimes G}(\OO_{\Delta_X})\
 \le\ N-1+\sum_{i=1}^N\max_{E\in\mathcal B_i}\lev_G(E).
\]
\end{lemma}

\begin{proof}
We use the exceptional-block filtration of the diagonal as in Elagin and Lunts~\cite[proof of Proposition~4.13]{ElaginLunts}. The evaluation construction gives a formula for the first factors. We then weight each block by its level with respect to $G$.

Let $p_1,p_2\colon X\times X\to X$ be the projections, and start with $K_N=\OO_{\Delta_X}$. For $i=N,\ldots,1$, put
\[
A_E=Rp_{1*}\bigl(K_i\otimes p_2^*E^\vee\bigr)\quad(E\in\mathcal B_i),
\qquad F_i=\bigoplus_{E\in\mathcal B_i}A_E\boxtimes E.
\]
Define $K_{i-1}$ as the cone of the evaluation $F_i\to K_i$ given by adjunction. The coefficients $A_E$ are perfect since $p_1$ is proper and $X$ is smooth.

Write $H_E(K)=Rp_{1*}(K\otimes p_2^*E^\vee)$. Exceptionality and orthogonality within $\mathcal B_i$ make the map $H_E(F_i)\to H_E(K_i)$ an isomorphism for each $E$ in that block. Thus $H_E(K_{i-1})=0$ for that block, and semiorthogonality preserves this vanishing for all later blocks. At the end, adjunction gives $\RHom(M\boxtimes E,K_0)=0$ for every perfect $M$ and every collection entry $E$. Fullness gives the same test with any perfect second factor. In particular all negative powers of an ample exterior line bundle test to zero. Serre vanishing on the product then gives $K_0=0$.

Set $A=\bigoplus_{i=1}^N\bigoplus_{E\in\mathcal B_i}A_E$. The exact functor
$A_E\boxtimes(-)$ carries a construction of $E$ from $G$ to one of
$A_E\boxtimes E$ from a summand of $A\boxtimes G$. Thus the level of
$F_i$ is bounded by the largest $\lev_G(E)$ in its block. The $N-1$
triangles joining these factors give the upper bound by
Lemma~\ref{lem:tools:associativity}.

The first inequality is~\eqref{eq:kernel-bound}.
\end{proof}

\section{The ladder theorem}
\label{sec:paper:ladders}\label{sec:tools:ladders}

The shape of the ladder matrices determines how many successive
quotients suffice to recover the two omitted exceptional objects.
We first derive the resulting upper bound. Under the compatibility
hypotheses, a witness proves its sharpness. Its image on a line
quiver has a cohomology interval on which a long product of paths
acts nontrivially, while each of those paths acts trivially on the
cohomology of the generator image.

\subsection{Ladder matrices and the two recovery sequences}
\label{subsec:tools:families}\label{subsec:tools:two-blocks}

Let $(P_1,\ldots,P_p,U,V,T)$ be a full strong exceptional collection in the dg-enhanced, idempotent-complete category $\TT$, with $N=p+3$. We work in $K^b$ of the additive hull of the collection under the equivalence of Corollary~\ref{cor:tools:collection-realization}. In particular, a degreewise split short exact sequence of complexes gives a triangle. The $P_i$ form the \emph{prefix}, which is empty when $p=0$, and $T$ is the last member of the collection. We replace $U,V$ by two-term complexes built from arrows $x,u:U\to V$ and further arrows $w_1,\ldots,w_\ell:U\to V$, called \emph{markers}. The following upper bounds depend on the shape of the matrices alone.

\begin{definition}[Ladder complexes and ladder generators]\label{def:ladder-generators}
For a word $\mathbf c=(c_1,\ldots,c_h)$ of morphisms $U\to V$, the rectangular ladder is
\[
D(\mathbf c)=D(c_1,\ldots,c_h)
=\left[U^{h+1}\xrightarrow{d_x(\mathbf c)}V^h\right],
\qquad
(d_x(\mathbf c))_{ij}=\begin{cases}
x,&j=i,\\
c_i,&j=i+1,\\
0,&\text{otherwise},
\end{cases}
\]
in degrees $(-1,0)$, with $1\le i\le h$ and $1\le j\le h+1$. In particular, $D(\varnothing)=U[1]$. Define the basic block $B$, the square block $C$, and the sum $A_0$ of the other collection objects by
\[
B=[U\xrightarrow{x}V],\qquad
C=\left[U^2\xrightarrow{\left(\begin{smallmatrix}x&u\\0&x\end{smallmatrix}\right)}V^2\right],
\qquad A_0=\bigoplus_{i=1}^pP_i\oplus T.
\]
The independent words are
\[
I_0=\varnothing,\quad I_r=(w_1,\ldots,w_{r-1},u)\quad(1\le r\le\ell+1),
\]
and the repeated words are
\[
R_1=(u),\qquad R_s=(u,w_1,u,\ldots,w_{s-1},u)\quad(2\le s\le\ell+1).
\]
The two families of \emph{ladder generators} are the full sums
\begin{equation}\label{eq:tools:families}
G_r=A_0\oplus B\oplus D(I_r),\qquad
H_s=A_0\oplus B\oplus C\oplus D(R_s).
\end{equation}
\end{definition}

The word $I_r$ ends in $u$ when $r>0$. In $R_s$, the occurrences of $u$ alternate with the markers, so the same square $C$ occurs at each two-row deletion. Thus $H_1=G_1\oplus C$. For $s>1$ the rectangle changes as well.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=9mm,y=9mm,font=\small]
\begin{scope}
\fill[accent!14](-.45,.45) rectangle (.45,-.45);
\draw[accent,thick](-.45,.45) rectangle (.45,-.45);
\foreach \i in {0,1,2,3}{\node at (\i,-\i){$x$};}
\foreach \i/\t in {0/1,1/2,2/3,3/4}{\node at ({\i+1},-\i){$c_{\t}$};}
\node at (4.1,-2){$0$};\node at (0,-2.5){$0$};
\draw[ink](-.6,.65)--(-.8,.65)--(-.8,-3.65)--(-.6,-3.65);
\draw[ink](4.6,.65)--(4.8,.65)--(4.8,-3.65)--(4.6,-3.65);
\node[align=center,text width=48mm] at (2,-4.6){The block $B$ deletes\\one row and one column.};
\end{scope}
\begin{scope}[xshift=70mm]
\fill[warm!14](-.45,.45) rectangle (1.45,-1.45);
\draw[warm,thick](-.45,.45) rectangle (1.45,-1.45);
\foreach \i in {0,1,2,3}{\node at (\i,-\i){$x$};}
\node at (1,0){$u$};\node at (2,-1){$w_1$};\node at (3,-2){$u$};\node at (4,-3){$w_2$};
\node at (0,-1){$0$};\node at (4,-2){$0$};\node at (0,-2.5){$0$};
\draw[ink](-.6,.65)--(-.8,.65)--(-.8,-3.65)--(-.6,-3.65);
\draw[ink](4.6,.65)--(4.8,.65)--(4.8,-3.65)--(4.6,-3.65);
\node[align=center,text width=48mm] at (2,-4.6){The block $C$ deletes\\two rows and two columns.};
\end{scope}
\end{tikzpicture}
\caption{The first source columns and target rows form the subcomplex $B$ (left) or $C$ (right). Passing to the quotient deletes those columns and rows, including the entries from the remaining source columns into the deleted target rows. The right panel shows the beginning of the repeated word.}
\label{fig:deletion}
\end{figure}

\Needspace{9\baselineskip}
\begin{proposition}[Formal upper bounds]\label{prop:tools:ladder-upper}
Under the preceding category and collection hypotheses, choose arbitrary morphisms $x,u,w_1,\ldots,w_\ell:U\to V$, where $p,\ell\ge0$ and $N=p+3$. For $0\le r\le\ell+1$ and $1\le s\le\ell+1$, the objects in~\eqref{eq:tools:families} are strong generators, with
\[
\begin{array}{c|cc|c}
 &\lev(U)&\lev(V)&\text{Generation time}\\ \hline
G_r&\le r&\le r+1&\Theta(G_r)\le2r+N\\
H_s&\le s&\le s&\Theta(H_s)\le2s+N-1,
\end{array}
\]
where each level is taken with respect to the generator in its row.
\end{proposition}
\begin{proof}
Each of the first $k$ source columns of $D(\mathbf c)$ has all its nonzero entries in the first $k$ target rows. These columns and rows therefore form a square subcomplex, as in Figure~\ref{fig:deletion}. In the quotient, the entries from the remaining columns into the first $k$ rows also disappear, leaving $D(c_{k+1},\ldots,c_h)$. The short exact sequence is split in each degree. Its subcomplex is $B$ for $k=1$ and $C$ for $k=2$ when $c_1=u$.

For $G_r$, delete one row and column at a time. Each quotient raises the upper bound on the level by at most one, since it is the cone of a map from $B$, a summand of $G_r$. After $r$ deletions, the empty word gives $U[1]$ at level at most $r$. The triangle defining $B$ then gives $V$ at level at most $r+1$.

For $H_s$, delete two rows and columns at a time, using $C$. The next word again starts with $u$, so after $s-1$ steps we reach $D(u)$ at level at most $s-1$. The two degreewise split sequences
\[
0\longrightarrow B\longrightarrow D(u)\longrightarrow U[1]\longrightarrow0,\qquad
0\longrightarrow V\longrightarrow C\longrightarrow D(u)\longrightarrow0.
\]
give both $U$ and $V$ at level at most $s$. The first sequence deletes the first row and column of $D(u)$. In the second, $V$ is the second target summand of $C$, so the quotient retains the two source columns and has differential $(x\ \ u)$. Rotating the triangle gives $V$ from $C$ and $D(u)$ in one more cone.

All other collection objects have level zero. The weighted exceptional filtration of Lemma~\ref{thm:tools:exceptional} therefore gives the bounds $r+(r+1)+N-1$ and $s+s+N-1$.
\end{proof}

\subsection{Compatible arrows and a common witness}
\label{subsec:tools:ladder-compatibility}

For $p,\ell\ge0$, let $Q_{p,\ell}$ be the quiver with vertices
\[
P_1,\ldots,P_p,U,V,T,\qquad N=p+3,
\]
prefix arrows $P_1\to\cdots\to P_p\xrightarrow{\delta}U$, central arrows
\[
\marr{x},\marr{u},\marr{w}_1,\ldots,\marr{w}_\ell,\marr{z}:U\longrightarrow V,
\]
and an outgoing arrow $\beta:V\to T$. Products of morphisms in this model are written in categorical order, so $\marr{x}\delta=\marr{x}\circ\delta$. Define $\Lcat_{p,\ell}$ to be the quotient of the free $\kk$-linear path category of $Q_{p,\ell}$ by the ideal generated by all length-two paths other than
\[
\marr{x}\delta,\qquad \marr{u}\delta,\qquad \beta\marr{x}
\]
and by all length-three paths. If $p=0$, only $\beta\marr{x}$ occurs. The arrows and the displayed composites give bases of the morphism spaces between distinct objects. The same three composites survive as chain maps in the realization of Lemma~\ref{lem:ladder:strict-realization}.

The arrow $\marr{z}$ is reserved for the witness. With $T$ in degree zero, the model chain is
\begin{equation}\label{eq:tools:model-witness}
K_{\Lcat}=[P_1\to\cdots\to P_p\to U\xrightarrow{\marr{z}}V\xrightarrow{\beta}T].
\end{equation}
Its consecutive products are zero.

Write $\add(\Lcat_{p,\ell})$ for the additive, idempotent-complete envelope of the model, allowing finite sums and direct summands.

\Needspace{9\baselineskip}
\begin{definition}[Compatible ladder data]\label{def:tools:ladder-data}
A compatible set of ladder data in $\TT$ consists of the following objects and maps.
\begin{enumerate}[label=(\roman*)]
\item A full strong exceptional collection $(P_1,\ldots,P_p,U,V,T)$ and an additive linear functor
\[
q:\add(P_1\oplus\cdots\oplus P_p\oplus U\oplus V\oplus T)
\longrightarrow\add(\Lcat_{p,\ell}),
\]
sending each source object to the correspondingly labelled model object and preserving identities and compositions as equalities in the target category.
\item Morphisms $x,u,z:U\to V$ and $\ell$ markers $w_1,\ldots,w_\ell:U\to V$ with
\[
q(x)=\marr{x},\qquad q(u)=\marr{u},\qquad
q(w_j)=\marr{w}_j,\qquad q(z)=\marr{z}.
\]
The bars distinguish the central model arrows from the chosen source morphisms.
\item A bounded complex $K_{\mathrm{wit}}$ in the additive hull of the source collection, called the \emph{witness}. Its consecutive differentials compose to zero in the source. Its termwise image $q(K_{\mathrm{wit}}):=K^b(q)(K_{\mathrm{wit}})$ contains $K_{\Lcat}$ as a direct summand in the homotopy category.
\end{enumerate}
\end{definition}

\paragraph{The composition conditions.}
In $\Lcat_{p,\ell}$ the only nonzero morphism spaces between nonconsecutive objects are
\begin{equation}\label{eq:tools:model-support}
\Hom(P_p,V)=\kk\marr{x}\delta\oplus\kk\marr{u}\delta,\qquad
\Hom(U,T)=\kk\beta\marr{x},
\end{equation}
where the first space is omitted for $p=0$.

Let $\mathcal E$ be a finite-dimensional directed $\kk$-linear category. Denote the ordered objects $P_1,\ldots,P_p,U,V,T$ by $E_1,\ldots,E_N$, respectively. Assume that $\Hom(E_j,E_i)=0$ for $j>i$ and $\End(E_i)=\kk$. Put
\[
\mathsf H=\Hom_{\mathcal E}(U,V),\qquad H_+=\Hom_{\mathcal E}(V,T).
\]
If $p>0$, also put $R=P_p$ and $H_-=\Hom_{\mathcal E}(R,U)$. The two multiplication maps are
\begin{align*}
\mu_- &: \mathsf H\otimes H_-\longrightarrow C_-:=\Hom_{\mathcal E}(R,V),
&s\otimes a&\longmapsto sa,\\
\mu_+ &: H_+\otimes \mathsf H\longrightarrow C_+:=\Hom_{\mathcal E}(U,T),
&b\otimes s&\longmapsto bs.
\end{align*}
The terms incoming and outgoing refer to the arrows $R\to U$ and $V\to T$ at the ends of the replaced pair. The incoming map and all incoming conditions are omitted if $p=0$.

Specify $q$ on neighbouring objects by the following choices.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A central assignment
\[
\pi:\mathsf H\longrightarrow\kk\marr{x}\oplus\kk\marr{u}
       \oplus\bigoplus_{j=1}^{\ell}\kk\marr{w}_j\oplus\kk\marr{z}.
\]
Write $\phi_x,\phi_u$ for its coefficients at $\marr{x},\marr{u}$.
\item Scalar functionals $\phi_\delta$ on $H_-$, when $p>0$, and $\phi_\beta$ on $H_+$. They send $a$ to $\phi_\delta(a)\delta$ and $b$ to $\phi_\beta(b)\beta$.
\item A scalar functional on each earlier adjacent prefix Hom space, giving the coefficient of the corresponding model arrow.
\end{enumerate}

\begin{proposition}[Three composition conditions]\label{uni:thm:extension}
The prescribed adjacent assignments extend to an identity-on-objects linear functor $q:\mathcal E\to\Lcat_{p,\ell}$ if and only if
\[
(\phi_x\otimes\phi_{\delta})(\ker\mu_-)=0,\qquad
(\phi_u\otimes\phi_{\delta})(\ker\mu_-)=0,\qquad
(\phi_{\beta}\otimes\phi_x)(\ker\mu_+)=0.
\]
When $p=0$, only the outgoing condition occurs.
\end{proposition}

\begin{proof}
In the target, the composites across $U$ have coefficients $\phi_x\otimes\phi_{\delta}$ and $\phi_u\otimes\phi_{\delta}$ in the basis $\marr{x}\delta,\marr{u}\delta$. Those across $V$ have coefficient $\phi_{\beta}\otimes\phi_x$ in the basis $\beta\marr{x}$. Any extension must therefore make these coefficients vanish on the corresponding composition kernels.

Conversely, the vanishing conditions define the three coefficient functionals on $\im\mu_-$ and $\im\mu_+$. Extend them linearly to $C_-$ and $C_+$, and use the indicated bases to define $q$ on these two Hom spaces. Send all other nonadjacent morphisms to zero. By~\eqref{eq:tools:model-support}, a composite across an intermediate object can have nonzero image only from $R$ to $V$ or from $U$ to $T$. The definitions on $C_-$ and $C_+$ give precisely the prescribed products there. If either morphism in a composable pair of nonidentity basis morphisms is nonadjacent, their endpoints are at least three steps apart in the collection. The target Hom space then vanishes, so $q(gf)=0=q(g)q(f)$ for such composable morphisms $f,g$. This defines $q$ on the directed category and extends to its additive hull by acting on matrices.
\end{proof}

The choice of functionals on the earlier prefix arrows is arbitrary. The conditions at $U$ and $V$ record precisely the products that remain when the two ends of the pair are joined to the witness.

In the projective and quadric applications, Lemma~\ref{lem:mutation:fibre-choice} uses fibre evaluation to choose the ladder arrows and verify these conditions.

\subsection{Exact levels of the two omitted terms}

\begin{theorem}[Ladder theorem]\label{thm:tools:ladder}
Let $\TT$ be dg-enhanced and idempotent-complete. Fix a full strong exceptional collection $(P_1,\ldots,P_p,U,V,T)$, with $N=p+3$ and $p,\ell\ge0$. Assume compatible data as in Definition~\ref{def:tools:ladder-data}. For $0\le r\le\ell+1$ and $1\le s\le\ell+1$, the generators in~\eqref{eq:tools:families} satisfy
\[
\begin{array}{c|cc|c}
 &\lev(U)&\lev(V)&\text{Generation time}\\ \hline
G_r&r&r+1&2r+N\\
H_s&s&s&2s+N-1,
\end{array}
\]
where each level is taken with respect to the generator in its row. For every $G\in\{G_r,H_s\}$ in these ranges,
\[
\Theta_{\TT}(G)=\lev_G(K_{\mathrm{wit}})
=\lev_G(U)+\lev_G(V)+N-1.
\]
For fixed compatible ladder data, the same source witness realizes the displayed level for every permitted $r$ and $s$. If $\TT=D^b(X)$ for a smooth projective variety $X$, the first factor $A$ of Lemma~\ref{lem:fixed-diagonal-filtration} satisfies $\lev_{A\boxtimes G}(\OO_{\Delta_X})=\Theta_X(G)$ for each of these generators.
\end{theorem}

\subsection{Proof of the lower bound on a line quiver}
\label{subsec:ladder:detector-times}\label{subsec:tools:plane-preview}

Form $\overline G_r,\overline H_s$ by using the model objects and barred arrows in~\eqref{eq:tools:families}. For either model generator $\overline G$, set
\[
(L,\rho)=
\begin{cases}(r+2,1),&\overline G=\overline G_r,\\
              (2s+2,2),&\overline G=\overline H_s,\end{cases}
\qquad M=2L+1,\qquad
v_0=\begin{cases}2,&p=0,\\3-\rho-p,&p\ge1.\end{cases}
\]
Each of the two main segments of the line has $L$ vertices. The bound $\rho$ on the size of a generator interval determines how many arrows are required inside a segment to annihilate it. The witness starts at $v_0$ and ends at $M$. With no prefix it starts
in the summand $[2,L]$ of the left segment. With a prefix it starts in
the first prefix interval.

On a segment with local vertices $1,\ldots,L$ put $\mathsf I_i=[i,L]$ and take
\[
 X=\bigoplus_{i=2}^L\mathsf I_i,\qquad
 Y=\bigoplus_{i=1}^L\mathsf I_i .
\]
Translate these sums to the left segment $[1,L]$ and the right segment $[L+1,2L]$, extending them by zero to the whole line. On the three final objects we prescribe
\begin{equation}\label{eq:ladder:object-assignments}
\Psi(U)=X_{\mathrm{left}}\oplus X_{\mathrm{right}}[1],\qquad
\Psi(V)=Y_{\mathrm{left}}\oplus Y_{\mathrm{right}}[1],\qquad
\Psi(T)=S_M[2].
\end{equation}
On each segment $\marr{x}$ includes $\mathsf I_i$ into $\mathsf I_{i-1}$, and $\marr{u}$ is the identity from $\mathsf I_i$ to the same summand of $Y$. Each marker acts by the identity from a prescribed index onward and by zero below it. This first index is its \emph{cutoff}. The cutoffs are set row by row so that the differential cancels in the high strands of the rectangle. In the low strands they control which arrows between the remaining basis vectors survive. Independent markers leave singletons, while the repeated word permits two-vertex intervals (Appendix~\ref{uni:subsec:blocks}).

The right-hand shift by one and the terminal shift by two allow $\marr{z}$ and $\beta$ to be successive adjacent-interval extensions
\[
 [2,L]\longrightarrow[L+1,2L][1]\longrightarrow S_M[2].
\]
These maps join precisely the three displayed summands in the witness. Any prefix continues the chain on the left. Appendix~\ref{app:detector-data} specifies its maps and the cutoffs.

\linkintroto{prop:ladder:detector}
\begin{introproposition}[The line-quiver detector]\label{prop:ladder:detector}\label{lem:ladder:detector-images}
Let $p,\ell\ge0$, and choose $\overline G_r$ for $0\le r\le\ell+1$ or $\overline H_s$ for $1\le s\le\ell+1$. With $L,\rho,M,v_0$ as above, let $\Lambda$ be the path algebra of the line from $\min(1,v_0)$ to $M$, oriented towards $M$. The assignments~\eqref{eq:ladder:object-assignments} extend to an exact functor
\[
\Psi:K^b(\add\Lcat_{p,\ell})\longrightarrow D^b(\operatorname{mod}\text{-}\Lambda)
\]
with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Psi(K_{\Lcat})$ contains the shifted interval $[v_0,M][2]$ as a direct summand.
\item The cohomology of $\Psi\overline G$ splits into intervals. Each ladder block contributes intervals of at most $\rho$ vertices contained in one of the segments $[1,L]$ and $[L+1,2L]$. The last member of the collection contributes $S_M$. If $p\ge1$, the first $p-1$ prefix objects contribute the singletons from $v_0$ through $1-\rho$, and the last contributes $[2-\rho,1]$.
\end{enumerate}
\end{introproposition}

The proof is given in Appendix~\ref{app:plane-detector}. If $G$ is one of the generators of Theorem~\ref{thm:tools:ladder}, compose with the functor from the geometric collection to the model to obtain
\[
\Phi_G:\TT\simeq K^b(\add\mathcal E)
 \xrightarrow{K^b(q)}K^b(\add\Lcat_{p,\ell})
 \xrightarrow{\Psi}D^b(\operatorname{mod}\text{-}\Lambda).
\]
Here $\mathcal E$ is the source collection and the first equivalence is that of Corollary~\ref{cor:tools:collection-realization}. By compatibility, $\Phi_GK_{\mathrm{wit}}$ has $[v_0,M][2]$ as a direct summand. The functor $q$ and the object $K_{\mathrm{wit}}$ are fixed, and the line and its realization vary with $G$.

\paragraph{The marked-vertices test.}
Suppose vertices \(a_0<\cdots<a_d\) are marked on a witness interval.
Restriction of representations to these vertices, with each new arrow
acting by the path between its endpoints, is exact because exactness
is tested vertexwise. If no generator cohomology interval contains
both endpoints of any marked path, the restricted generator has
semisimple cohomology. The arrow ideal then annihilates it, but its
\(d\)-th power acts nontrivially on the restricted witness interval.
Corollary~\ref{cor:tools:detector} gives a lower bound of \(d\).
Equivalently, one can use the ideal generated by the marked paths
in the original line.

\begin{proof}[Proof of Theorem~\ref{thm:tools:ladder}]
Let $(e_U,e_V)$ be the upper bounds from Proposition~\ref{prop:tools:ladder-upper}. Partition the witness interval $[v_0,M]$ as follows. Use each prefix interval as a piece. Divide $[2,L]$ and $[L+1,2L]$ separately into pieces of $\rho$ vertices, with a shorter final piece when needed. The terminal vertex is a piece by itself.

From the first vertex of each piece take the path to the start of the next piece. For $G_r$ these paths are the successive arrows from $v_0$ to $M$, and all the generator intervals are singletons. For $H_s$ a path with both endpoints in one of the two main segments spans three vertices. A path between two segments or into the terminal vertex has its endpoints in separate supports. Paths between prefix starts annihilate the generator intervals for the same reason. The last prefix interval, when present, is $[0,1]$ for $H_s$. Its path starts at $0$ and ends at $2$, so neither that interval nor an interval in $[1,L]$ contains both endpoints. Thus each path annihilates $H^*(\Phi_G G)$.

For instance, when $p=s=1$ the pieces are $[0,1]$, $[2,3]$, $\{4\}$, $[5,6]$, $[7,8]$, and $\{9\}$. The paths, with their lengths in arrows, are
\begin{equation}\label{eq:ladder:first-partition}
  0\xrightarrow{2}2\xrightarrow{2}4\xrightarrow{1}5
   \xrightarrow{2}7\xrightarrow{2}9.
\end{equation}
In general the two segments contribute $\lceil(L-1)/\rho\rceil=e_U+1$ and $\lceil L/\rho\rceil=e_V+1$ pieces, respectively. There are $p$ prefix pieces and one terminal piece. The number of paths is one less than the number of pieces, hence $d=e_U+e_V+N-1$.

The product of these paths is nonzero on $[v_0,M]$. Apply the marked-vertices test. The weighted exceptional filtration gives the upper bound, so
\[
d\le\lev_G(K_{\mathrm{wit}})\le\Theta(G)
 \le N-1+\lev_G(U)+\lev_G(V)\le d.
\]
Both individual levels equal their upper bounds. In the geometric case Lemma~\ref{lem:fixed-diagonal-filtration} gives the same upper bound for the diagonal with first factor $A$. The kernel lower bound $\Theta_X(G)\le\lev_{A\boxtimes G}(\OO_{\Delta_X})$ yields equality there as well.
\end{proof}

An initial block of mutually orthogonal objects counts as one filtration factor. The following form of the theorem applies to the two spinors on an even-dimensional quadric.

\begin{corollary}[An initial orthogonal block]\label{lem:quad:block}
Let $p,h\ge1$ and suppose
\[
(P_1^{(1)},\ldots,P_1^{(h)},P_2,\ldots,P_p,U,V,T)
\]
is a full strong exceptional collection whose first $h$ objects are mutually completely orthogonal. Suppose the subcollection $(P_1^{(1)},P_2,\ldots,P_p,U,V,T)$ has compatible ladder data for $p,\ell$ in the admissible subcategory it generates. Put
\[
A_0=\bigoplus_{j=1}^hP_1^{(j)}\oplus\bigoplus_{i=2}^pP_i\oplus T,
\]
and define $G_r,H_s$ by~\eqref{eq:tools:families}. For $0\le r\le\ell+1$ and $1\le s\le\ell+1$, these are strong generators of the whole category, and the table and source-witness equality in Theorem~\ref{thm:tools:ladder} hold with $N=p+3$.
\end{corollary}
\begin{proof}
Extend $q$ by sending $P_1^{(j)}$ to zero for $j\ge2$. Every morphism from the indicated subcollection to such an object vanishes, by orthogonality within the block and semiorthogonality elsewhere. Hence any composition between objects of the subcollection through an extra object vanishes. The extension preserves composition, and Corollary~\ref{cor:tools:collection-realization} applied to the full collection and the strict realization of the model gives the exact functor $\Phi$ on $\TT$.

All extra objects have zero image and the witness lies in the subcollection, so the same paths prove the lower bound. The row deletions of Proposition~\ref{prop:tools:ladder-upper} give the matching upper bound because the entire initial block is present in the generator and counts as one filtration factor. With the block filtration, the equality argument at the end of the proof of Theorem~\ref{thm:tools:ladder} gives the individual levels of $U$ and $V$ as well.
\end{proof}

\begin{corollary}[Intervals in the spectrum]\label{cor:tools:ladder-tail}
Suppose $\TT$ has compatible ladder data for $p,\ell$, and put $N=p+3$. Then
\[
\{N-1,N,\ldots,N+2\ell+2\}\subseteq\OSpec(\TT).
\]
If the same category has compatible ladder data with the same $N$ and arbitrarily large $\ell$, then
\[
\{N-1,N,N+1,\ldots\}\subseteq\OSpec(\TT).
\]
The presentations and their witnesses may change with $\ell$.
\end{corollary}
\begin{proof}
The independent family gives $N,N+2,\ldots,N+2\ell+2$, while the repeated family gives $N+1,N+3,\ldots,N+2\ell+1$, and Lemma~\ref{lem:collection-witness} below supplies the endpoint $N-1$. If compatible data exist for arbitrarily large $\ell$, these intervals exhaust the asserted tail.
\end{proof}

\begin{lemma}[The witness at the collection sum]\label{lem:collection-witness}
Assume compatible ladder data as in Theorem~\ref{thm:tools:ladder} or Corollary~\ref{lem:quad:block}, and write $P$ for the direct sum of the whole collection. Then
\[
\lev_P(K_{\mathrm{wit}})=\Theta(P)=N-1.
\]
\end{lemma}

\begin{proof}
Use the detector of Proposition~\ref{prop:ladder:detector} for
$H_1$, so that $L=4$, $M=9$. In its witness interval mark the prefix
starts, if any, and vertices $2,5,9$. The image of each of $U,V$
is supported on the two separate segments $[1,4]$ and $[5,8]$
as in~\eqref{eq:ladder:object-assignments}. The last prefix interval,
when present, is $[0,1]$; the earlier prefix intervals are singletons.
Thus no cohomology interval of the collection sum contains both
endpoints of a marked path. There are $p+2=N-1$ paths and their
product survives on the witness. The marked-vertices test gives
the lower bound, and the exceptional filtration gives the upper
bound. In the block case the extra objects have zero image as in
Corollary~\ref{lem:quad:block}.
\end{proof}

\subsubsection*{The plane at \(m=2\): ladder complexes}
Let $(U,V,W)$ be the mutated Beilinson triple with $U=\OO(-2)$ and $V=T_{\PP^2}(-1)$ (Proposition~\ref{prop:resolution}). Write $e_0,e_1,e_2$ for the Euler quotient sections of $V$. The universal map $(e_i)^t:\OO\to V^3$ has locally free cokernel $W$, with quotient map $b:V^3\to W$. For homogeneous coordinates $[z_0:z_1:z_2]$, take
\[
x=z_0^2e_1,\qquad u=z_0^2e_2,\qquad
K=\left[U\xrightarrow{z_0z_1(e_i)^t}V^3\xrightarrow{b}W\right].
\]
The complex is in degrees $(-2,-1,0)$. Exactness of the mutation sequence identifies $K$ with $\OO_Y[1]$, where $Y=(z_0z_1=0)$ is the union of two lines. The plane calculation in Appendix~\hyperlink{proof:plane-complexes}{\ref*{app:plane-detector}} verifies compatibility. The lower bound then uses the paths in the table.
\[
\begin{array}{c|c|c|c}
\text{Generator}&\text{Witness interval}&\text{Successive path endpoints}&\text{Time}\\\hline
G_0 &[2,5]&2,3,4,5&3\\
H_1 &[2,9]&2,4,5,7,9&4\\
G_1 &[2,7]&2,3,4,5,6,7&5
\end{array}
\]
The arrows $x,u$ vanish along $z_0=0$. For the bundle example in
Section~\ref{sec:plane-extension} we pass to the next mutation stage,
where we can choose \(x,u\) independent on every fibre.

\subsection{Ladder cokernels as successive nonsplit extensions}

If $U,V$ are bundles and $x,u$ are independent on every fibre, a deletion triangle gives a short exact sequence of bundles. The exact recovery level then tests whether this sequence splits.

\begin{corollary}[Successive extensions of bundles]\label{cor:ladder-extensions}
In Theorem~\ref{thm:tools:ladder} or Corollary~\ref{lem:quad:block}, suppose the collection consists of vector bundles on a smooth projective variety, $U$ is a line bundle and $x,u$ are independent on every fibre. Let $E,E'$ be the cokernels of the differentials of $B,C$, respectively. For a nonempty word $\mathbf c$ ending in $u$, let $D_{\mathbf c}$ be the cokernel of $d_x(\mathbf c)$ and put $D_u=D_{(u)}$.

The bundles $E,E',D_u$ fit in nonsplit exact sequences
\[
\begin{gathered}
 0\longrightarrow E\longrightarrow E'\longrightarrow E\longrightarrow0,\\
 0\longrightarrow U\longrightarrow E\longrightarrow D_u\longrightarrow0,
 \qquad
 0\longrightarrow V\longrightarrow E'\longrightarrow D_u\longrightarrow0.
\end{gathered}
\]
For $\mathbf c=I_r$ or $\mathbf c=R_s$ in the ranges $1\le r,s\le\ell+1$, the bundle $D_{\mathbf c}$ is obtained from $D_u$ by successive nonsplit extensions. More precisely, let $\mathbf c_i$ be the word remaining after $i$ deletions, as in Proposition~\ref{prop:tools:ladder-upper}, stopping at $(u)$. Then
\[
 0\longrightarrow L\longrightarrow D_{\mathbf c_i}
       \longrightarrow D_{\mathbf c_{i+1}}\longrightarrow0
\]
is nonsplit at every step, where $L=E$ for the independent word and $L=E'$ for the repeated word. Relative to the original generator $G_r$ or $H_s$ one has $\lev(D_{\mathbf c_i})=i$.

Moreover, $\End(E)=\kk$, $\End(E')\simeq\kk[\epsilon]/(\epsilon^2)$, and
$\End(D_{\mathbf c})=\kk$ for every nonempty word $I_r$ or $R_s$ in these ranges.
\end{corollary}

\begin{proof}
On a fibre a vector in the kernel of a rectangle of length $h$ satisfies $xv_h+uv_{h+1}=0$ in the last row. Thus $v_h=v_{h+1}=0$. Reading backwards shows that its kernel vanishes, since $x$ is nowhere zero. The squares are injective by triangularity. All these complexes are therefore represented by their locally free cokernels. The short exact sequences of complexes in the recovery argument give the stated sequences of bundles by taking cohomology. In the first sequence use the subcomplex $B\subset C$ given by the first column and first target, with quotient $B$.

If $E'$ split as $E^{\oplus2}$, then $H_1=G_1\oplus C$ would have the same level-zero subcategory as $G_1$. Theorem~\ref{thm:tools:ladder} gives different levels of $V$, namely one for $H_1$ and two for $G_1$. Splitting either sequence ending in $D_u$ would put $U$ or $V$ at level zero for $H_1$, again contradicting the theorem.

For the independent word put $k=r$ and for the repeated word put $k=s$. The deletions give $\lev(D_{\mathbf c_i})\le i$. Starting from $D_{\mathbf c_i}$, the remaining $k-1-i$ deletions and the sequence recovering $U$ give
\[
 k=\lev(U)\le\lev(D_{\mathbf c_i})+k-i .
\]
This proves equality. A splitting would make $D_{\mathbf c_{i+1}}$ a summand of $D_{\mathbf c_i}$, contrary to the strict increase in level.

For the endomorphism calculation, Corollary~\ref{cor:tools:collection-realization} identifies degree-zero morphisms between the presentations with chain maps modulo homotopy. The homotopies vanish since $\Hom(V,U)=0$.
A chain endomorphism of $B$ is a pair of scalars that agree since $x\ne0$.
Write the differential of the square $C$ as $xI+uJ$, where $J$ is
the nilpotent Jordan block of size two. Comparison of the two
coefficients shows that the source and target endomorphism matrices
coincide and commute with $J$. Its centralizer is
$\kk[J]\simeq\kk[\epsilon]/(\epsilon^2)$.
The same argument applies to any independent pair $x,y$.

For a rectangle write $P,Q$ for the matrices on the source and the target.
The model functor ensures that $x$ and the distinct superdiagonal entries
in the word are linearly independent. Comparing the coefficient of $x$
and summing the equations for the superdiagonal coefficients gives
\[
 Q[\,I_h\ 0\,]=[\,I_h\ 0\,]P,\qquad
 Q[\,0\ I_h\,]=[\,0\ I_h\,]P .
\]
The two equations identify the upper-left and lower-right $h\times h$
blocks of $P$ with $Q$. The last column above the bottom entry and the
first column below the top entry of $P$ are zero. Thus $P$ is constant
along each diagonal, with every off-diagonal zero, and $Q$ is the same scalar.
\end{proof}

\section{Projective spaces}
\label{ch:projective}

The Beilinson bundle has generation time $n$. To construct bundles
of larger time, we mutate the last pair of the collection. This
enlarges the space of maps available for our ladders while preserving
the first $n-1$ terms and hence the number of filtration factors.
The ideal of a line supplies a witness whose resolution meets
every factor.

\subsection{Mutations of the Beilinson collection}
\label{sec:minimum}\label{sec:mutation}\label{sec:ladders}

Beilinson's full strong exceptional collection on $\PP^n$ is
\[
(\OO(-n),\OO(-n+1),\ldots,\OO).
\]
Its direct sum $T_{\mathrm B}$ satisfies
\begin{equation}\label{eq:projective:minimum}
T_{\mathrm B}=\bigoplus_{j=0}^{n}\OO(-j),
\qquad \Theta(T_{\mathrm B})=\Rdim(\PP^n)=n.
\end{equation}
The upper bound follows from Beilinson's resolution of the diagonal~\cite{Beilinson}. The lower bound is Rouquier's dimension inequality~\cite[Example~7.7 and Proposition~7.16]{Rouquier}.

We describe the mutation bundles on projective spaces and quadrics together. Let $X$ be $\PP^n$ or a smooth quadric $Q^n$, with $n\ge2$. Put $V_0=\OO_X(-1)$, $V_1=\OO_X$, and $H_m=\Hom(V_{m-1},V_m)$. Starting from the strong exceptional pair $(V_0,V_1)$, define
\[
V_{m+1}=\Cone\bigl(V_{m-1}\xto{i_m} V_m\otimes H_m^*\bigr),
\]
where $i_m$ is the universal map. Write $h_X=h^0(\OO_X(1))$, which is $n+1$ on $\PP^n$ and $n+2$ on $Q^n$, and set
\[
a_0=0,\qquad a_1=1,\qquad a_{m+1}=h_Xa_m-a_{m-1}.
\]
On projective space the $V_m$ are Brambilla's Fibonacci bundles~\cite[Theorems~5.1--5.2]{Brambilla}.

\begin{proposition}[Universal mutation bundles]\label{prop:resolution}\label{app:projective-descent}
For each $m\ge1$, $\dim H_m=h_X$ and every nonzero map $V_{m-1}\to V_m$ is injective as a map of sheaves. For $m\ge3$ these maps are subbundle inclusions. After choosing a basis of $H_m$, the mutation triangle is represented by the exact sequence of bundles
\begin{equation}\label{eq:mutseq}
0\longrightarrow V_{m-1}\xto{i_m} V_m^{\oplus h_X}
\xto{b_m} V_{m+1}\longrightarrow0.
\end{equation}
The bundles $V_m$, $m\ge1$, are globally generated, with resolutions
\begin{equation}\label{eq:steiner-resolution}
0\longrightarrow\OO_X(-1)^{a_{m-1}}\longrightarrow\OO_X^{a_m}
\longrightarrow V_m\longrightarrow0 .
\end{equation}
Replacing $(V_0,V_1)$ at the end of a full strong exceptional collection of bundles by $(V_m,V_{m+1})$ preserves fullness and strongness.
\end{proposition}

\begin{proof}
Write $h=h_X$. Right mutation of a strong exceptional pair preserves the subcategory it generates and gives a strong exceptional pair~\cite{Bondal}. The triangle gives $H_{m+1}\simeq H_m^*$ by applying $\RHom(V_m,-)$. Thus each arrow space has dimension $h$.

The first universal map is the Euler map on $\PP^{h-1}$ restricted to $X$. Its cokernel $V_2$ is a globally generated bundle of rank $h-1$. As $V_1=\OO_X$, the next universal map is also injective on fibres, so its cokernel $V_3$ is a bundle. The nonzero arrows at stages one and two are sheaf injections because they are nonzero maps from a line bundle to a vector bundle on an integral variety.

For $m\ge3$ we prove by induction that every nonzero map
$V_{m-1}\to V_m$ is fibrewise injective and that the universal map
defining $V_{m+1}$ is fibrewise injective. The sequence defining $V_m$
is exact on fibres by the construction of $V_3$ when $m=3$, and by
the preceding induction step when $m>3$. At $o\in X$, the kernel of
$V_{m-1,o}\otimes H_m\to V_{m,o}$ is the image of $V_{m-2,o}$.
Under $H_m\simeq H_{m-1}^*$, the tensor corresponding to
$0\ne v\in V_{m-2,o}$ is the map $s\mapsto s(o)v$ on $H_{m-1}$.

For $m=3$, global generation of $V_2$ gives rank $h-1\ge2$ for this
map. For $m>3$, fibrewise injectivity of every nonzero arrow
$V_{m-2}\to V_{m-1}$ gives rank $h$. In either case the kernel
contains no nonzero decomposable tensor. Thus the restriction to
each $V_{m-1,o}\otimes j$ for $0\ne j\in H_m$ is injective.
The universal map defining $V_{m+1}$ is a column of such injections
and is therefore fibrewise injective. This completes the induction.

The sequences~\eqref{eq:mutseq} imply global generation and $H^{>0}(V_m)=0$ for $m\ge1$, starting with $V_1=\OO_X$ and using the acyclicity of $\OO_X(-1)$. The kernel of the evaluation $H^0(V_m)\otimes\OO_X\to V_m$ lies in $\langle\OO_X(-1),\OO_X\rangle$ and is right orthogonal to $\OO_X$. It is therefore a sum of shifts of $\OO_X(-1)$, all in degree zero because the kernel is a sheaf. The class recurrence from~\eqref{eq:mutseq} gives $[V_m]=a_m[\OO_X]-a_{m-1}[\OO_X(-1)]$, determining the multiplicities in~\eqref{eq:steiner-resolution}.

Fullness and semiorthogonality follow from right mutation. For an earlier collection object $P$, the sequences~\eqref{eq:mutseq} propagate $\Ext^{>0}(P,V_j)=0$ from $j=0,1$. Negative Ext groups vanish between bundles. This proves strongness.
\end{proof}

For $m\ge2$ write $F=V_{m-1}$, $V=V_m$, $W=V_{m+1}$ and $U=\OO_X(-2)$. If $0\ne f\in H^0(F)$, then $j\mapsto jf$ is injective on $H_m$ by Proposition~\ref{prop:resolution}. In particular the sections $j_i f$ attached to a mutation basis $(j_i)$ are independent. The ranks satisfy
\[
\rk V_m=a_m-a_{m-1},\qquad \rk V_m-\rk V_{m-1}=(h_X-2)a_{m-1}>0\quad(m\ge2).
\]

On $\PP^n$ we obtain the full strong collection
\begin{equation*}
\mathcal E_m=(\OO(-n),\ldots,\OO(-2),V_m,V_{m+1}).
\end{equation*}
Its first stage used below has $m=2$ and $V_2=T_{\PP^n}(-1)$. In the notation of~\eqref{eq:tools:families}, take $T=W$ and set $A_0=W\oplus\bigoplus_{j=3}^{n}\OO(-j)$. Denote the resulting two ladder families by $G_{n,r}$ and $H_{n,s}$. The central space of arrows has dimension
\[
d_m=\dim\Hom(U,V_m)=\binom{n+2}{2}a_m-(n+1)a_{m-1},
\]
by twisting~\eqref{eq:steiner-resolution} by two. Since $V_m(2)$ is globally generated and the ranks grow, $d_m$ tends to infinity.

\subsection{The Koszul witness and fibrewise injective ladders}
\label{sec:sharpness}\label{subsec:witness}\label{subsec:arrows}

The twisted Koszul resolution of the ideal of a line runs from $\OO(-n)$ to copies of $U$. To continue it through the last two positions of the collection we map this ideal to the mutation kernel $F$.

In coordinates $[z_0:\cdots:z_n]$, take $\lambda_a=z_{a-1}$ for $1\le a\le n-1$ and $\eta_H=z_{n-1}$. Let $L_{\mathrm K}$ be the line cut out by the $\lambda_a$, and $H$ the hyperplane $\eta_H=0$. For $0\ne f\in H^0(F)$, join the twisted Koszul resolution of $I_{L_{\mathrm K}}(-1)$ to~\eqref{eq:mutseq} by the map
\[
I_{L_{\mathrm K}}(-1)\xto{\eta_H}\OO\xto{f}F.
\]
More explicitly, let $E_{\mathrm K}=\kk^{n-1}$ with basis $\varepsilon_1,\ldots,\varepsilon_{n-1}$ and write $i_m=(j_i)^t$, $b_m=(b_i)$. The resulting complex $K_{\mathrm{wit}}$ has terms
\[
K_{\mathrm{wit}}^{-j}=\OO(-j)\otimes\bigwedge^{j-1}E_{\mathrm K}\quad(2\le j\le n),
\qquad K_{\mathrm{wit}}^{-1}=V^{\oplus(n+1)},\qquad K_{\mathrm{wit}}^0=W .
\]
Use the Koszul maps between line-bundle terms, the matrix with entries $\eta_H\lambda_a j_i f$ into $V^{\oplus(n+1)}$, and the row $b_m$ out of it. The map into $V^{\oplus(n+1)}$ factors through $I_{L_{\mathrm K}}(-1)$ and $\ker b_m$, so the two new consecutive compositions vanish.

Both factors $\eta_H$ and $f$ of the map $I_{L_{\mathrm K}}(-1)\to F$ are sheaf injections. Thus $K_{\mathrm{wit}}\simeq\coker(f\eta_H)[1]$. For $m=2$ take $F=\OO$ and $f=1$. In this case $K_{\mathrm{wit}}\simeq\OO_{H\cup L_{\mathrm K}}[1]$ because $\eta_H$ is a nonzerodivisor on the line and $I_HI_{L_{\mathrm K}}=I_H\cap I_{L_{\mathrm K}}$. On the plane the support is two lines.

All the central entries of the witness vanish at $o=[1:0:\cdots:0]$. This leaves two independent coefficients available for $x,u$ by evaluation at $o$. In the prefix, evaluate successive Koszul maps at coordinate points so that the top exterior basis vector contracts one factor at a time. Appendix~\ref{app:projective-choices} checks the composition conditions and shows that the resulting chain splits off in the image of $K_{\mathrm{wit}}$.

\begin{theorem}[Compatible projective ladders]\label{thm:projective:ladders}
On $\PP^n$ with $n\ge2$, take the collection $\mathcal E_m$ with $m\ge2$ and choose $\ell\ge0$ such that
\begin{equation}\label{eq:size}
d_m\ge n^2+\ell+1 .
\end{equation}
There are compatible arrows $x,u,w_1,\ldots,w_\ell:U\to V_m$ and a single model functor $q$ for the two ladder families. For all $0\le r\le\ell+1$ and $1\le s\le\ell+1$, the levels of $(U,V_m)$ are $(r,r+1)$ for $G_{n,r}$ and $(s,s)$ for $H_{n,s}$. The same witness satisfies
\[
\Theta(G_{n,r})=\lev_{G_{n,r}} K_{\mathrm{wit}}=n+2r+1,\qquad
\Theta(H_{n,s})=\lev_{H_{n,s}} K_{\mathrm{wit}}=n+2s.
\]
\end{theorem}

\begin{proof}
The $n^2-1$ central entries of $K_{\mathrm{wit}}$ are independent by Lemma~\ref{lem:projective:koszul-selection}. Together with the two evaluation coefficients they leave room for $\ell$ markers by~\eqref{eq:size}. That lemma gives compatible data. The ladder theorem, Theorem~\ref{thm:tools:ladder}, adds $n$ cones to the two exact recovery costs.
\end{proof}

We will realize the ladder complexes by their cokernels. It suffices to impose fibrewise independence on $x,u$, since every nonempty rectangular ladder ends in the row $(x\ \ u)$. We must do this with the evaluations fixed at $o$.

\begin{lemma}[Fibrewise independent arrows]\label{lem:mutation:fibre-independence}
Let $X$ be $\PP^n$ or a smooth quadric $Q^n$, with $V=V_m$ as in Proposition~\ref{prop:resolution}. If $\rk V>n+1$, then any two independent vectors in $V(2)_o$ at a point $o\in X$ extend to sections of $V(2)$ independent on every fibre.
\end{lemma}

\begin{proof}
The pairs with those values form a nonempty affine space $\mathcal P$. At each $y\ne o$ their evaluation map is surjective. Indeed, multiplying sections of the globally generated bundle $V(1)$ by a linear form vanishing at $o$ and nonzero at $y$ gives all variations at $y$. The locus of dependent pairs in $V(2)_y^{\oplus2}$ has codimension $\rk V-1>n$. The incidence of dependent pairs over $X\setminus\{o\}$ has dimension less than $\dim\mathcal P$. A pair outside its image is independent everywhere, including at $o$.
\end{proof}

\subsection{Vector bundles of every generation time}
\label{sec:assembly}

\begin{corollary}[Projective ladder bundles]\label{cor:projective:bundle}
On $\PP^n$ with $n\ge2$, fix $\ell$ and $m$ as in Theorem~\ref{thm:projective:ladders} with $\rk V_m>n+1$. The arrows can be chosen so that the basic square, the repeated square and the nonempty rectangles have locally free cokernels. Write $E$, $E'$ and $D_{\mathbf c}$ for these cokernels. The following bundles have the indicated levels and times, all witnessed by $K_{\mathrm{wit}}$.
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Bundle & Range & Levels of $(U,V_m)$ & Time\\
\midrule
$A_0\oplus E\oplus U$ & $r=0$ & $(0,1)$ & $n+1$\\
$A_0\oplus E\oplus D_{I_r}$ & $1\le r\le\ell+1$ & $(r,r+1)$ & $n+2r+1$\\
$A_0\oplus E\oplus E'\oplus D_{R_s}$ & $1\le s\le\ell+1$ & $(s,s)$ & $n+2s$\\
\bottomrule
\end{tabular}
\end{center}
\end{corollary}

\begin{proof}
Prescribe independent values at $o$ satisfying~\eqref{eq:xu-evaluation}. Lemma~\ref{lem:mutation:fibre-independence} gives a fibrewise independent pair, which Lemma~\ref{lem:projective:koszul-selection} completes to compatible data. Corollary~\ref{cor:ladder-extensions} identifies the nonempty ladder complexes with their locally free cokernels. Shifting the empty rectangle $U[1]$ to $U$ leaves the zeroth layer unchanged, so all levels in Theorem~\ref{thm:projective:ladders} carry over.
\end{proof}

\begin{corollary}[The projective-space spectrum]\label{thm:spectrum}
For $n\ge2$, every $t\ge n$ is attained by a vector bundle, and $\OSpec(\PP^n)=\{n,n+1,n+2,\ldots\}$.
\end{corollary}

\begin{proof}
Increasing $m$ gives simultaneous bounds on the rank and the dimension of the arrow space for any $\ell$. The two rows of positive ladder lengths in Corollary~\ref{cor:projective:bundle} give the even and odd differences from $n$, together with the row at $r=0$. The Beilinson bundle attains $n$, which is also the dimension lower bound.
\end{proof}

\begin{remark}[The smaller mutation stage on the plane]\label{subsubsec:plane-fifteen-arrows}
At $m=2$ on $\PP^2$ the Euler sequence gives $d_2=15$, so \eqref{eq:size} allows $\ell=10$. Theorem~\ref{thm:projective:ladders} realizes times $3$ through $25$ by complexes with the common witness $\OO_{\{z_0z_1=0\}}[1]$. At this stage $c_2(V_2(2))=7c_1(\OO(1))^2$. Every section of $V_2(2)$ has a zero, so the injective bundle ladders used below require a larger stage.
\end{remark}

\subsection{From five cones to four on the plane}
\label{sec:plane-extension}\label{subsubsec:plane-bundle-table}

Both ladder families use the one-row rectangle \(D(u)\). The generators \(G_1\) and \(H_1\) differ only by the square
\(C\). On \(\PP^2\) we can see directly how this square shortens the
recovery of \(V\).

Take \(m=3\), so the mutated Beilinson collection is \((U,V,W)\)
with \(U=\OO(-2)\), \(V=V_3\) and \(W=V_4\). The recurrence gives $a_3=8$, $a_4=21$, hence $\rk V=5$, $\rk W=13$ and $d_3=39$. Fix a fibrewise independent compatible pair $x,u:U\to V$. Put
\begin{equation}\label{plane:bundle-five}
E=\coker(x),\qquad D=D_u=\coker(x\ \ u),\qquad
B_5=W\oplus E\oplus D.
\end{equation}
The ranks of \(W,E,D\) are \(13,4,3\), so \(B_5\) has rank twenty.
Consider the two exact sequences
\begin{equation}\label{plane:recovery-first}
0\longrightarrow U\xto{u} E\longrightarrow D\longrightarrow0,\qquad
0\longrightarrow U\xto{x} V\longrightarrow E\longrightarrow0,
\end{equation}
where the first arrow is induced by \(u\). The first sequence recovers
\(U\) in one cone from \(E,D\), and the second recovers \(V\) in one
further cone. Joining the three exceptional factors gives the bound
\(1+2+2=5\). To see why it is sharp, take \(p=0\) and \(r=1\) in
Proposition~\ref{prop:ladder:detector}. The image of the Koszul witness
contains \([2,7][2]\). Each of the five arrows from \(2\) to \(7\)
annihilates the cohomology of the image of \(B_5\), and their product
acts nontrivially on this interval. Thus \(\Theta(B_5)=5\) and the
levels of \(U,V\) are \(1,2\), as in Corollary~\ref{cor:projective:bundle}.

\Needspace{7\baselineskip}
We now identify the square \(C\) with its locally free cokernel
\(E'=C_u\), written here as
\[
 C=\coker\begin{pmatrix}x&u\\0&x\end{pmatrix}.
\]
The first source and target summands give $0\to E\to C\to E\to0$. Under $\Ext^1(E,E)\simeq\Hom(U,V)/\kk x$ this extension is represented, up to sign, by $u$. The strong pair gives $\Ext^1(V,E)=0$ and $\Hom(V,E)=\kk$ generated by the quotient. Thus applying $\Hom(-,E)$ to the second sequence of~\eqref{plane:recovery-first} identifies $\Ext^1(E,E)$ with $\Hom(U,E)$. The first cokernel identifies $\Hom(U,E)$ with $\Hom(U,V)/\kk x$, and lifting $V\to E$ to the second target copy in $C$ reads the off-diagonal entry $u$ as the extension class.

The second target summand gives another exact sequence
\begin{equation}\label{plane:recovery-second}
0\longrightarrow V\longrightarrow C\longrightarrow D\longrightarrow0.
\end{equation}
Here injectivity follows from that of the first row $(x\ \ u)$. This sequence recovers $V$ from $C,D$ in one cone. With $B_5\oplus C$ both $U$ and $V$ therefore have level at most one. The witness gives equality by the row $s=1$ of Corollary~\ref{cor:projective:bundle}. Thus $B_5\oplus C$ has time four, whereas $B_5\oplus E^{\oplus2}$ has time five since $E$ already occurs in $B_5$. The two bundles have rank \(28\) and the same \(K_0\)-class.

Here \(\dim\Ext^1(E,E)=d_3-1=38\). For which self-extensions of \(E\)
can we recover \(V\) in one cone? Theorem~\ref{thm:self-extension-family}
shows that the line spanned by \(u\bmod\kk x\) is the unique point of
\(\PP\Ext^1(E,E)\simeq\PP^{37}\) with this property.

\section{Smooth quadrics}
\label{ch:quadrics}

The mutations of the last pair of the Beilinson collection have
an analogue in Kapranov's collection on a quadric. Here we use a
spinor resolution to construct the witness. By alternating two
evaluations of the Clifford matrix we select one copy of each block
in the image of this resolution.
\subsection{The quadric surface and Kapranov's collection}
\label{sec:quad:statement}

The Segre embedding identifies the smooth quadric surface with $\PP^1\times\PP^1=\FF_0$, which is covered by Section~\ref{ch:hirzebruch}. Let $Q=Q^n\subset\PP^{n+1}$ be a smooth quadric with $n\ge3$.

Kapranov's resolution of the diagonal has length $n$ in cones~\cite[Example~7.8]{Rouquier}. The witness will use a component of the spinor inclusion whose image is the twisted ideal of a maximal isotropic subspace. Its kernel survives as another cohomology sheaf of the witness. To make that component explicit we use split coordinates. Put $\kappa=\lfloor(n+2)/2\rfloor$ and let $E=\kk^\kappa$ have basis $e_1,\ldots,e_\kappa$. Write $Q=\{\varphi=0\}$. In split coordinates $\varphi=\sum_{i=1}^\kappa x_i y_i$ in even dimension and $\varphi=\sum_{i=1}^\kappa x_i y_i+x_0^2$ in odd dimension.

On $\bigwedge^*E$, let $C_i$ be exterior multiplication by $e_i$, let $A_i$ be contraction by $e_i^*$, and let $\epsilon$ act by $(-1)^j$ in exterior degree $j$. Clifford multiplication by the tautological vector is
\[
\mathcal D=
\begin{cases}
\sum_{i=1}^\kappa(x_i C_i+y_i A_i), & n\ \text{even},\\
\sum_{i=1}^\kappa(x_i C_i+y_i A_i)+x_0\epsilon, & n\ \text{odd}.
\end{cases}
\]
The exterior-algebra identities give $\mathcal D^2=\varphi\,\id$. In odd dimension put $\Sigma_j=\bigwedge^*E$ for every $j$. In even dimension take $\Sigma_j$ to be the even or odd exterior part according to the parity of $j$. Our chosen spinor is
\[
S_a=\ker\bigl(\mathcal D:\Sigma_0\otimes\OO_Q\longrightarrow\Sigma_1\otimes\OO_Q(1)\bigr).
\]
There is one spinor in odd dimension. In even dimension the opposite parity gives the other half-spinor. Write $\mathcal J$ for the index set of all the spinors. These Clifford kernels identify with Kapranov's globally generated spinors twisted by $-1$, up to interchanging the two half-spinors~\cite[Section~4.3 and Proposition~4.4, pp.~498--499]{Kapranov}. We follow the conventions of~\cite[Section~2.2 and Lemma~2.4]{KuznetsovPerry}. In even dimension the two half-spinors are incomparable in Kapranov's partial order, and all their mutual Ext groups vanish~\cite[Section~4.8 and Proposition~4.9]{Kapranov}. We therefore count them as one block. Kapranov's full strong exceptional collection takes the form
\begin{equation}\label{eq:quad:kap}
\bigl(\{S_a(1-n):a\in\mathcal J\},\OO(1-n),\ldots,\OO(-2),\OO(-1),\OO\bigr).
\end{equation}
Fullness and strongness follow from~\cite[Proposition~4.9 and Theorem~4.10]{Kapranov}.

The last three line-bundle terms are $\OO(-2),\OO(-1),\OO$. We mutate the last pair and keep $\OO(-2)$ as the source of the ladder maps.

In this normalization, the Kapranov generator attaining Rouquier's minimum is
\begin{equation}\label{eq:quad:minimum-generator}
T_{\mathrm K}=
\bigoplus_{a\in\mathcal J}S_a(1-n)\oplus\bigoplus_{j=0}^{n-1}\OO(-j).
\end{equation}
The $n+1$ filtration factors of~\eqref{eq:quad:kap} give generation time at most $n$ by Lemma~\ref{thm:tools:exceptional}. Rouquier's dimension lower bound gives equality~\cite[Proposition 7.16]{Rouquier}.
\begin{equation}\label{eq:quad:minimum}
\Theta(T_{\mathrm K})=\Rdim(Q)=n.
\end{equation}

\subsection{Mutation of the last pair and the spinor witness}
\label{sec:quad:mutations}

Apply the mutation construction of Proposition~\ref{prop:resolution} to the last pair $(\OO_Q(-1),\OO_Q)$, with $h_Q=h^0(\OO_Q(1))=n+2$. Each mutation replaces the earlier bundle by the cokernel of its universal map to copies of the later one. The first such map is the restricted Euler map on $\PP^{n+1}$, giving $V_2=T_{\PP^{n+1}}(-1)|_Q$. For $m\ge2$ put
\[
U=\OO(-2),\qquad F=V_{m-1},\qquad V=V_m,\qquad W=V_{m+1}.
\]
Write $(j_i)^t$ and $(b_i)$ for the maps $F\to V^{\oplus h_Q}\to W$ in~\eqref{eq:mutseq}. The $j_i$ form a basis of $\Hom(F,V)$, the $b_i$ form its dual basis in $\Hom(V,W)$, and $\sum_i b_i j_i=0$. The mutated collection is full and strong. Both $F$ and $V$ are globally generated, with $\rk V>\rk F$ and $\rk V\ge\rk V_2=n+1$.

Mutation keeps $\dim\Hom(V,W)=h_Q$. The space $\Hom(U,V_m)$ grows with the rank. Since $h^0(\OO_Q(2))=\binom{n+3}{2}-1$ and $H^1(\OO_Q(1))=0$, twisting~\eqref{eq:steiner-resolution} by two gives
\begin{equation}\label{eq:quad:arrows}
 d_m=\dim\Hom(U,V)=\left(\binom{n+3}{2}-1\right)a_m-h_Qa_{m-1}.
\end{equation}
In particular $d_m=h^0(V_m(2))\ge\rk V_m\to\infty$ by Proposition~\ref{prop:resolution}.

\paragraph{The spinor resolution.}
\label{sec:quad:spinor}

Use the chosen spinor $S_a$ of Section~\ref{sec:quad:statement} and fix $0\ne f\in H^0(F)$. Let $\eta_H=x_1$ be the split coordinate defining the hyperplane section $H$ of $Q$. Our witness is the two-term complex $[S_a(-1)\to F]$ in degrees $(-2,-1)$. Its map is the composite
\[
S_a(-1)\longrightarrow\OO(-1)\xrightarrow{\eta_H}\OO_Q\xrightarrow{f}F.
\]
The first map is the exterior-degree-zero component of the spinor
inclusion discussed above.

The spinor sequences of Ottaviani~\cite[Theorem~2.8]{Ottaviani}, in the normalization of Section~\ref{sec:quad:statement}, have the form
\begin{equation}\label{eq:quad:spinor-sequence}
0\longrightarrow S_a\longrightarrow\Sigma_0\otimes\OO
\longrightarrow S_b(1)\longrightarrow0.
\end{equation}
Here $S_b=S_a$ in odd dimension and $S_b$ is the other half-spinor in even dimension. Splicing $n-2$ successive sequences, starting with twist $1-n$, gives
\begin{equation}\label{eq:quad:prefix}
 0\to S_a(1-n)\longrightarrow
 \Sigma_0\otimes\OO(1-n)\xrightarrow{\mathcal D}\cdots\xrightarrow{\mathcal D}
 \Sigma_{n-3}\otimes\OO(-2)\longrightarrow S_a(-1)\to0.
\end{equation}

The spaces $\Sigma_j$ are the coefficient spaces in the successive sequences. In even dimension their parities alternate, and after $n-2$ steps the spinor type returns to $a$. In odd dimension there is only one spinor type throughout. The $n-2$ line-bundle terms use each twist from $1-n$ through $-2$. When $n=3$ there is just one such term and no Clifford matrix between line-bundle terms.

The final quotient $S_a(-1)$ embeds in $\Sigma_{n-2}\otimes\OO(-1)$. Project onto the coefficient of the exterior basis vector $1$, called the vacuum. In even dimension $\Sigma_{n-3}$ is odd and $\Sigma_{n-2}$ is even, so the target contains the vacuum. On the preceding term $\Sigma_{n-3}\otimes\OO(-2)$ the resulting map is the row $\operatorname{vac}\mathcal D$. Write $\lambda_\gamma$, $\gamma\in\mathcal I$, for its nonzero entries. Contraction sends $e_i$ to the vacuum with coefficient $y_i$. In odd dimension $x_0\epsilon$ also contributes $x_0$ on the vacuum itself. These give all the entries of~\eqref{eq:quad:row}. They are independent and cut out a maximal isotropic linear subspace $L_{\mathrm{iso}}\subset Q$. Since the map to $S_a(-1)$ is surjective, the chosen component $S_a(-1)\to\OO(-1)$ has image $I_{L_{\mathrm{iso}}}(-1)$.

Take $o_+$ to be the coordinate point with $x_1=1$ and all other coordinates zero. Every $\lambda_\gamma$ vanishes there, and the hyperplane factor satisfies $\eta_H(o_+)=1$ in these coordinates.

At $m=2$, take $F=\OO_Q$ and $f=1$. Multiplication by $\eta_H$ takes the image ideal to the product $I_H I_{L_{\mathrm{iso}}}$. This equals $I_H\cap I_{L_{\mathrm{iso}}}$ because $\eta_H$ restricts to a nonzero linear form on $L_{\mathrm{iso}}$. The degree $-1$ cohomology is therefore $\OO_{L_{\mathrm{iso}}\cup H}$, giving the union of a hyperplane section and a linear subspace as in the projective example. The degree $-2$ cohomology is the kernel of the chosen component $S_a(-1)\to\OO(-1)$.

\paragraph{The witness in the mutated collection.}
\label{sec:quad:witness}

Resolve the two-term witness using the spinor prefix~\eqref{eq:quad:prefix} and the mutation sequence for $F$. The resulting complex $K_{\mathrm{wit}}$ has terms
\[\begin{aligned}
 K_{\mathrm{wit}}^{-n}&=S_a(1-n),\\
 K_{\mathrm{wit}}^{-(n-1)+j}&=\Sigma_j\otimes\OO(1-n+j)
       &&(0\le j\le n-3),\\
 K_{\mathrm{wit}}^{-1}&=V^{\oplus h_Q},& K_{\mathrm{wit}}^0&=W.
\end{aligned}\]
The initial differential is the spinor inclusion, followed by the $n-3$ Clifford matrices $\mathcal D$ between line-bundle terms. The penultimate differential, on coefficient column $\gamma\in\mathcal I$ and row $1\le i\le h_Q$, is
\begin{equation}\label{eq:quad:centralwitness}
 \eta_H\lambda_\gamma j_i f:U\longrightarrow V
\end{equation}
and it is zero on columns outside $\mathcal I$. The last map is $(b_1,\ldots,b_{h_Q})$, and all unlisted terms are zero.

The penultimate map descends to $S_a(-1)$, the final quotient of the spinor prefix. It then factors through the mutation inclusion $F\to V^{\oplus h_Q}$. These two facts give the two zero products involving this differential, also when $n=3$. Taking the final quotient of the spinor resolution gives a quasi-isomorphism from $K_{\mathrm{wit}}$ to $[S_a(-1)\to V^{\oplus h_Q}\to W]$. The map from the two-term complex $[S_a(-1)\to F]$ into this three-term complex is the mutation inclusion in degree $-1$ and the identity in degree $-2$. It is a quasi-isomorphism by exactness of~\eqref{eq:mutseq}. Thus $K_{\mathrm{wit}}$ represents the original two-term witness.

\paragraph{Selecting a summand.}
\label{sec:quad:arrows}

Let $\mathcal E_m^a$ be the collection with the chosen spinor,
\[
\mathcal E_m^a=(S_a(1-n),\OO(1-n),\ldots,\OO(-2),V_m,V_{m+1}).
\]
It is full in $\mathcal A_m^a=\thick(\mathcal E_m^a)$, which is all of $D^b(Q)$ in odd dimension. The detector in $\mathcal A_m^a$ uses one copy of each term in the image of $K_{\mathrm{wit}}$.

Let $o_-$ be the point with $y_1=1$ and all other coordinates zero. At $o_+$ the Clifford map is exterior multiplication by $e_1$, and at $o_-$ it is contraction by $e_1^*$. Both preserve $\langle 1,e_1\rangle$ and the span of the other basis wedges. A wedge involving some $e_j$ with $j>1$ still involves it if its image is nonzero.

On $Q^4$, contraction kills the vacuum $1$ at $o_-$. By fibre exactness the vacuum lifts to the spinor fibre there. Evaluation on this lift selects the vacuum component of the initial spinor inclusion. Evaluate the next Clifford matrix at $o_+$, where $1$ maps to $e_1$. The central functional reads $\eta_Hy_1j_1f$ and the outgoing functional reads $b_1$. The resulting summand is
\begin{equation}\label{eq:quad:fourfold-path}
 q(S_a(-3))\longrightarrow
 \underbrace{q(\OO(-3))}_{1}\xrightarrow{\delta}
 \underbrace{q(U)}_{e_1}\xrightarrow{\marr{z}}
 \underbrace{q(V)}_{i=1}\xrightarrow{\beta}q(W).
\end{equation}
On a longer spinor resolution, the internal Clifford matrices are evaluated alternately at $o_+$ and $o_-$. Lemma~\ref{lem:quad:path} verifies that the selected copies split off as a complex in every dimension, including $n=3$, where the initial inclusion goes straight to the copies of $U$.

\subsection{From ladder complexes to vector bundles}
\label{sec:quad:assembly}

For $U=\OO(-2)$ and $V=V_m$, use the two families of~\eqref{eq:tools:families}. The generator $G_{n,r}$ includes the basic block and the rectangle for the independent word of length $r$. The generator $H_{n,s}$ also includes the square block, and its rectangle uses the repeated word of length $2s-1$. In both cases the untouched objects include every spinor in the initial block, so their sum is
\[
A_0=\bigoplus_{a\in\mathcal J}S_a(1-n)
\ \oplus\!\bigoplus_{j=3}^{n-1}\OO(-j)\ \oplus W.
\]
The middle sum is empty for $n=3$. In even dimension $A_0$ contains both half-spinors, while the spinor witness constructed above uses the chosen one.

\Needspace{9\baselineskip}
\begin{proposition}[Ladder generators and their common witness]\label{thm:quad:main}
Let $Q=Q^n$ with $n\ge3$. At a mutation stage $m\ge2$ suppose that, for an integer $\ell\ge0$,
\begin{equation}\label{eq:quad:size}
 d_m=\dim\Hom(\OO(-2),V_m)\ge(n+2)\left\lfloor\frac{n+3}{2}\right\rfloor+\ell+2.
\end{equation}
There is a choice of ladder arrows for which the witness $K_{\mathrm{wit}}$ of Section~\ref{sec:quad:witness} satisfies
\[
\begin{aligned}
\Theta(G_{n,r})=\lev_{G_{n,r}}K_{\mathrm{wit}}&=2r+n+1
 &&(0\le r\le\ell+1),\\
\Theta(H_{n,s})=\lev_{H_{n,s}}K_{\mathrm{wit}}&=2s+n
 &&(1\le s\le\ell+1).
\end{aligned}
\]
The levels of $U,V$ are $r,r+1$ for $G_{n,r}$ and $s,s$ for $H_{n,s}$.
\end{proposition}
\begin{proof}
The vacuum row has $|\mathcal I|=\lfloor(n+3)/2\rfloor$ nonzero entries, one for each contributing exterior basis vector. Condition~\eqref{eq:quad:size} leaves room for $\ell$ markers after the $|\mathcal I|h_Q$ independent witness entries and the two evaluation functionals. Lemma~\ref{lem:quad:path} gives compatible data in $\mathcal A_m^a$. In odd dimension Theorem~\ref{thm:tools:ladder} applies directly. In even dimension Corollary~\ref{lem:quad:block} restores the second half-spinor, counting the initial orthogonal pair as one filtration factor. Thus $N=n+1$ in both cases, giving the stated levels and times in $D^b(Q)$.
\end{proof}

\begin{theorem}[Bundle generators on a quadric]\label{cor:quad:bundle}
Let $Q^n$ be smooth with $n\ge3$. Fix $\ell\ge0$ and a mutation stage satisfying~\eqref{eq:quad:size} and $\rk V_m>n+1$. There is a choice of compatible arrows with $x,u$ independent on every fibre. Write $E,E',D_{\mathbf c}$ for the cokernels of Corollary~\ref{cor:ladder-extensions}. For $A_0$ as above, the bundles have the following middle levels and generation times.
\[
\begin{array}{lccc}
G & \text{Range} & (\lev_G(U),\lev_G(V)) & \Theta(G)\\ \hline
 A_0\oplus E\oplus U & r=0 & (0,1) & n+1\\
 A_0\oplus E\oplus D_{I_r} & 1\le r\le\ell+1 & (r,r+1) & 2r+n+1\\
 A_0\oplus E\oplus E'\oplus D_{R_s} & 1\le s\le\ell+1 & (s,s) & 2s+n
\end{array}
\]
The common witness of Proposition~\ref{thm:quad:main} attains the listed time for every bundle in the table. As the mutation stage varies, these bundles attain every time greater than $n$. The Kapranov bundle attains $n$.
\end{theorem}
\begin{proof}
Choose $x,u$ with independent fibre values at $o_+$ satisfying~\eqref{eq:xu-evaluation}. Lemma~\ref{lem:mutation:fibre-independence} gives global sections with these values that are independent on every fibre. Lemma~\ref{lem:quad:path} completes them to compatible data. The bundles have the same level-zero subcategories as the corresponding ladder generators. Proposition~\ref{thm:quad:main} gives the exact levels, times and common witness.

The rank and the dimension in~\eqref{eq:quad:arrows} grow with $m$, so we can choose a stage for any prescribed $\ell$. The two families then give all times greater than $n$. Equation~\eqref{eq:quad:minimum} gives time $n$ for the Kapranov bundle.
\end{proof}

\section{Hirzebruch surfaces}\label{ch:hirzebruch}

The ruling gives a collection of four line bundles. The two end
terms play a double role. The Euler sequences of the base give a
resolution of the witness, and copies of the end terms can be
added to the ladder matrices to obtain locally free kernels and
cokernels. The resulting bundles still have the two prescribed
recovery levels.

\subsection{The ruling collection and its divisor witness}
\label{sec:hirz:collection}\label{sec:hirz:sections}

Let $\pi:X=\FF_a\to\PP^1$ be the ruling, with $a\ge0$. Write $S$ for a section of self-intersection $-a$ and $f$ for the fibre class. For $a=0$, take $S$ to be a fibre of the other ruling. Fix $b\ge\max\{a,3\}$ and put
\[
 R=\OO_X(-f),\qquad U=\OO_X,\qquad
 V=\OO_X(S+bf),\qquad T=V(f).
\]
The pair $(R,U)$ is pulled back from the base, and $(V,T)$ is its
twist by $\OO_X(S+(b+1)f)$. Increasing $b$ increases the number
of maps $U\to V$ and preserves the morphism spaces within the two pairs.

\begin{lemma}[The ruling collection]\label{lem:hirz:collection}
The collection $(R,U,V,T)$ is full and strong. Its sum
\begin{equation}\label{eq:hirz:tilting-generator}
\mathcal T_{a,b}=R\oplus U\oplus V\oplus T
\end{equation}
is a tilting bundle.
\end{lemma}

\begin{proof}
The pairs generate the two components of Orlov's projective-bundle decomposition~\cite[Theorem~2.6]{OrlovBlowup}. For differences within a pair, cohomology is computed on the base. Across the pairs in the forward direction use
\begin{equation}\label{eq:hirz:push}
 \pi_*\OO_X(S+nf)=\OO_{\PP^1}(n)\oplus\OO_{\PP^1}(n-a),
 \qquad R^1\pi_*\OO_X(S+nf)=0 .
\end{equation}
Here $n=b,b+1,b+2$, so higher cohomology vanishes. In the reverse direction the differences have degree $-1$ on each ruling fibre and have zero derived pushforward. Each line bundle is exceptional because $R\pi_*\OO_X=\OO_{\PP^1}$.
\end{proof}

Use Cox coordinates $s_0,s_1$ of degree $f$, and fibre coordinates $\sigma,t$ of degrees $S,S+af$. Write $F_0=(s_1=0)$ and $F_\infty=(s_0=0)$ for the indicated fibres. The monomials
\[
 \sigma s_0^{b-i}s_1^i\quad(0\le i\le b),\qquad
 t s_0^{b-a-i}s_1^i\quad(0\le i\le b-a)
\]
form a basis of $H^0(V)$, of dimension $\nu=2b-a+2$. Choose
\begin{equation}\label{eq:hirz:normalized}
 x=x_0=\sigma s_0^b,\qquad u=ts_0^{b-a}.
\end{equation}
Their restrictions form a basis on $F_0$, where all other basis monomials vanish. Write $D_x=(x=0)$. Reserve $z_i=\sigma s_0^{b-i}s_1^i$ for $i=1,2,3$, and denote the remaining $\nu-5$ monomials by $w_1,\ldots,w_{\nu-5}$.

The two Euler sequences of the ruling are
\[
\begin{aligned}
 0&\longrightarrow R\xrightarrow{\binom{-s_1}{s_0}}U^2
       \xrightarrow{(s_0\ \ s_1)}\OO_X(f)\longrightarrow0,\\
 0&\longrightarrow V(-f)\xrightarrow{\binom{-s_1}{s_0}}V^2
       \xrightarrow{(s_0\ \ s_1)}T\longrightarrow0 .
\end{aligned}
\]
Join the quotient of the first sequence to the kernel of the second by multiplication with $\zeta=\sigma s_0^{b-3}s_1\in H^0(X,V(-2f))$. The result is the complex in degrees $-3,-2,-1,0$
\begin{equation}\label{eq:hirz:ruling-complex}
 K_{\mathrm{wit}}=\left[R\xrightarrow{\binom{-s_1}{s_0}} U^2
 \xrightarrow{M_{\mathrm{wit}}}V^2\xrightarrow{(s_0\ \ s_1)}T\right],
 \qquad
 M_{\mathrm{wit}}=\begin{pmatrix}-z_2&-z_3\\ z_1&z_2\end{pmatrix}.
\end{equation}
Indeed, the middle differential is $\zeta\binom{-s_1}{s_0}(s_0\ \ s_1)$. Exactness of the two sequences identifies the cohomology with the cokernel of $\zeta:\OO_X(f)\to V(-f)$ in degree $-1$. Thus
\begin{equation}\label{eq:hirz:Z-sheaf}
 K_{\mathrm{wit}}\simeq \OO_{D_\zeta}(S+(b-1)f)[1],
 \qquad D_\zeta=S+(b-3)F_\infty+F_0 .
\end{equation}
The lower bound $b\ge3$ ensures that $\zeta$ is a section with the specified divisor.

\subsection{Exact recovery of the middle pair}
\label{sec:hirz:sharpness}\label{sec:hirz:spectrum}\label{sec:hirz:even}\label{sec:hirz:odd}

Take the two ladder families of~\eqref{eq:tools:families} for the pair $(U,V)$, with $R\oplus T$ retained. A word $I_r$ of positive length uses $r-1$ markers and a word $R_s$ uses $s-1$. The available ranges are
\begin{equation}\label{eq:hirz:parameter-range}
 0\le r\le\nu-4,\qquad 1\le s\le\nu-4.
\end{equation}

\begin{theorem}[The ruling ladders]\label{thm:hirz:ladder-times}
The collection $(R,U,V,T)$, the sections $x,u,w_j,z=z_3$, and the complex $K_{\mathrm{wit}}$ form compatible ladder data with $p=1$ and $\ell=\nu-5$. In the ranges~\eqref{eq:hirz:parameter-range} one has
\[
\begin{array}{c|c|c}
G & (\lev_G(U),\lev_G(V)) & \Theta(G)=\lev_G(K_{\mathrm{wit}})\\ \hline
 G_r & (r,r+1) & 2r+4\\
 H_s & (s,s)   & 2s+3 .
\end{array}
\]
\end{theorem}

\begin{proof}
At either end of the collection take the coefficient of $s_0$. On $\Hom(U,V)$ send $x,u,w_j,z_3$ to $\marr{x},\marr{u},\marr{w}_j,\marr{z}$ and send $z_1,z_2$ to zero. Trivialize powers of the base line bundle along $F_0$ using $s_0$. If $v\in H^0(V)$ restricts to $\alpha x+\gamma u$ and $g=g_0s_0+g_1s_1$, then the restriction of $gv$ has coefficients $g_0\alpha,g_0\gamma$. Reading both coefficients for incoming products and the first for outgoing products gives the three composition conditions of Proposition~\ref{uni:thm:extension}. This defines the model functor
\[
 q:\add(R\oplus U\oplus V\oplus T)\longrightarrow\add(\Lcat_{1,\nu-5}).
\]
In particular $q$ kills $s_1H^0(V)\subset\Hom(R,V)$.

The images of the three differentials of $K_{\mathrm{wit}}$ are
\[
 \binom0\delta,\qquad
 \begin{pmatrix}0&-\marr{z}\\0&0\end{pmatrix},\qquad (\beta\ \ 0).
\]
The second copy of $q(U)$ and the first copy of $q(V)$ belong to the model chain. The other two copies have zero differentials. Rescaling to remove the sign gives the required model chain as a direct summand. Theorem~\ref{thm:tools:ladder} with $N=4$ gives the table.
\end{proof}

\begin{proposition}[The time of the ruling sum]\label{prop:hirz:three}
The bundle $\mathcal T_{a,b}$ has generation time three, attained by the same witness $K_{\mathrm{wit}}$.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:collection-witness} to the compatible data of Theorem~\ref{thm:hirz:ladder-times}.
\end{proof}

For instance, the empty word gives $R\oplus T\oplus U[1]\oplus B$, with
\begin{equation}\label{eq:hirz:G0}
 B=[U\xrightarrow{x}V]\simeq\OO_{D_x}(S+bf).
\end{equation}
The witness has level four for this generator. The remaining two families interleave through $2\nu-4$. The next construction gives vector bundles while keeping the witness and the exact recovery of $U,V$.

\subsection{Enlarging the matrices to obtain vector bundles}\label{sec:hirz:bundles}

The two middle terms are line bundles. The diagonal section of a square vanishes along $D_x$, and the markers in the rectangles all vanish along $F_0$. To keep the recovery sequences and obtain locally free objects, we add target rows to the squares and source columns to the rectangles. The extra terms use only $R,T$, which are already summands of the generator. Their effect on detector cohomology is controlled in Appendix~\ref{app:hirz:bundle-detector}.

\subsubsection{The enlarged maps.}
The line bundles $V$ and $T$ are globally generated by~\eqref{eq:hirz:push} and relative evaluation along the ruling. Put $e=h^0(T)$ and let $\boldsymbol\tau:U\to T^{\oplus e}$ be the column of a basis of $H^0(T)$. Give each source column its own copy of the added target block.
\[
 \widehat B=\left[U\xrightarrow{\binom{x}{\boldsymbol\tau}}V\oplus T^{\oplus e}\right],
 \qquad
 \widehat C=\left[U^2\xrightarrow{\left(\begin{smallmatrix}
 x&u\\0&x\\\boldsymbol\tau&0\\0&\boldsymbol\tau
 \end{smallmatrix}\right)}V^2\oplus T^{\oplus 2e}\right].
\]
Both differentials are fibrewise injective, since $\boldsymbol\tau$ is nowhere zero and the added target blocks are disjoint.

For the rectangles, the extra columns will vanish on $F_0$. To obtain full rank there we require that every superdiagonal entry restrict to $u$. Fix $1\le s\le\nu-5$, use markers $w_1,\ldots,w_{s-1}$, and relabel one other marker $w_0$. Put $m_j=u+w_j$ and $v=u+w_0$, and take the words
\begin{equation}\label{eq:hirz:enlarged-words}
 \mathbf c_{\mathrm{odd}}=(u,m_1,u,\ldots,m_{s-1},u),\qquad
 \mathbf c_{\mathrm{even}}=(u,m_1,u,\ldots,m_{s-1},v).
\end{equation}
The subscripts refer to the parity of the resulting generation
time, not to word length. Both words have length $h=2s-1$. At $s=1$ the words are $(u)$ and $(v)$. For a basis $\lambda_1,\ldots,\lambda_\nu$ of $H^0(V)$, set
\[
 \boldsymbol\eta=(s_1\lambda_1,\ldots,s_1\lambda_\nu):R^{\oplus\nu}\to V,\qquad
 \eta_h=\operatorname{diag}(\boldsymbol\eta,\ldots,\boldsymbol\eta).
\]
For either word $\mathbf c$ we use
\[
 \widehat D(\mathbf c)=
 \left[U^{h+1}\oplus R^{\oplus h\nu}
       \xrightarrow{(d_x(\mathbf c)\ \eta_h)} V^h\right].
\]

\begin{lemma}[Ranks of the enlarged maps]\label{lem:hirz:enlarged-ranks}
The differentials of $\widehat B,\widehat C$ have locally free cokernels. The differential of $\widehat D(\mathbf c)$ is fibrewise surjective and has locally free kernel.
\end{lemma}

\begin{proof}
The square cokernels are locally free by the fibrewise injectivity just proved. Away from $F_0$, the added columns of $\widehat D(\mathbf c)$ span each target row, since $V$ is globally generated. On $F_0$ the added columns vanish. The first and last $h$ columns of $d_x(\mathbf c)$ give triangular minors with determinants $x^h$ and $u^h$, respectively. One of them is nonzero at each point of $F_0$.
\end{proof}

Write $E_B,E_C$ for the square cokernels and $K_{\mathbf c}$ for a rectangular kernel. Thus $\widehat B\simeq E_B$, $\widehat C\simeq E_C$, and $\widehat D(\mathbf c)\simeq K_{\mathbf c}[1]$. We may work with the complexes to compute levels, since shifting an individual summand preserves the level-zero closure.

\begin{theorem}[Bundle generators on a Hirzebruch surface]\label{thm:hirz:bundle-spectrum}
For fixed $b\ge\max\{a,3\}$ the following bundles have the indicated exact levels and generation times. The last two rows have the common range $1\le s\le\nu-5$, which
is empty when $a=b=3$. In every row $K_{\mathrm{wit}}$ attains the time.
\[
\begin{array}{lcc}
 G & (\lev_G(U),\lev_G(V)) & \Theta(G)\\ \hline
 \mathcal T_{a,b}=R\oplus U\oplus V\oplus T &(0,0)&3\\
 \widehat G_0=R\oplus U\oplus T\oplus E_B &(0,1)&4\\
 \widehat H_s^{\mathrm{odd}}=R\oplus T\oplus E_B\oplus E_C\oplus K_{\mathbf c_{\mathrm{odd}}}
      &(s,s)&2s+3\\
 \widehat H_s^{\mathrm{even}}=R\oplus T\oplus E_B\oplus E_C\oplus K_{\mathbf c_{\mathrm{even}}}
      &(s,s+1)&2s+4 .
\end{array}
\]
In particular the generator of any time $t\ge3$ can be so chosen by increasing $b$.
\end{theorem}

\subsubsection{Recovery by cancellation.}
We first prove the upper bounds. For $\widehat G_0$, the triangle defining $\widehat B$ gives $V\oplus T^{\oplus e}$ from $U$ and $E_B$ in one cone. For the longer words we use the following elementary calculation.

\begin{lemma}[Cancellation of common terms]\label{lem:hirz:common-cancellation}
Consider a map of complexes in degrees $-1,0$
\[
 \left[M_0\xrightarrow{\binom{\alpha}{\epsilon}}N_0\oplus N_2\right]
 \longrightarrow
 \left[M_0\oplus M_1\xrightarrow{\left(\begin{smallmatrix}\alpha&\kappa\\0&\gamma\end{smallmatrix}\right)}
 N_0\oplus N_1\right]
\]
given by inclusion on $M_0$ and projection onto the common summand $N_0$ in degree zero. Its cone is homotopy equivalent to $[M_1\xrightarrow{\gamma}N_1]\oplus N_2[1]$.
\end{lemma}

\begin{proof}
Cancel the identity between the two copies of $M_0$ in the cone. The remaining differential, with columns $N_0,N_2,M_1$ and rows $N_0,N_1$, is
$\left(\begin{smallmatrix}1&0&\kappa\\0&0&\gamma\end{smallmatrix}\right)$.
Cancelling the identity on $N_0$ gives the claimed complex.
\end{proof}

When $h>1$, the first two source columns and the first two target rows give a map $\widehat C\to\widehat D(\mathbf c)$ as in the lemma. The first $2\nu$ extra copies of $R$ map only to the first two target rows. Writing $\mathbf c'=(c_3,\ldots,c_h)$ for the shortened word, the lemma gives
\[
 \Cone(\widehat C\to\widehat D(\mathbf c))
 \simeq \widehat D(\mathbf c')\oplus R^{\oplus 2\nu}[1]\oplus T^{\oplus 2e}[1].
\]
Iterating $s-1$ times gives the one-row rectangle $\widehat D(c)$ at level at most $s-1$, with $c=u$ in the odd word and $c=v$ in the even word. At this last row, the same cancellations give
\[
\begin{aligned}
 \Cone(\widehat B\to\widehat D(c))
    &\simeq U[1]\oplus R^{\oplus\nu}[1]\oplus T^{\oplus e}[1]
      &&(c=u,v),\\
 \Cone(\widehat C\to\widehat D(u))
    &\simeq V[1]\oplus R^{\oplus\nu}[1]\oplus T^{\oplus 2e}[1].
\end{aligned}
\]
The first map identifies the column $x$. The second identifies the two columns $(x\ \ u)$ and projects onto the first $V$-row of $\widehat C$ in degree zero. Hence $U$ has level at most $s$ in both cases and $V$ has level at most $s$ in the odd word. In the even word the triangle of $\widehat B$ recovers $V$ from $U$ in one more cone. Since $R,T$ have level zero, Lemma~\ref{thm:tools:exceptional} gives the time bounds in the table.

\subsubsection{Detection of the exact levels.}
The realization of the model functor for the enlarged rectangles must distinguish their last entries. Its effect is to allow one additional cut in the witness interval for $\widehat H_s^{\mathrm{even}}$.

\linkintroto{prop:hirz:bundle-detector}
\begin{introproposition}[Paths for the enlarged ladders]\label{prop:hirz:bundle-detector}
For $\widehat G_0$ an exact detector gives the witness summand $[1,5][2]$, and every arrow kills generator cohomology. For either $\widehat H_s$, put $L'=2s+2$ and $M=2L'+1$. An exact detector gives the witness summand $[0,M][2]$. For each row in the table, every path between successive displayed vertices kills generator cohomology.
\[
\begin{array}{c|c|c|c|c}
 G & \text{prefix} & \text{left segment} & \text{right segment} & \text{end}\\ \hline
 \widehat H_s^{\mathrm{odd}} &0&2,4,\ldots,L'&L'+1,L'+3,\ldots,2L'-1&M\\
 \widehat H_s^{\mathrm{even}}&0&2,4,\ldots,L'&L'+1,L'+2,L'+4,\ldots,2L'&M .
\end{array}
\]
For $s=1$, the two partitions of the same witness interval are
given by the successive marks
\[
0\to2\to4\to5\to7\to9,\qquad
0\to2\to4\to5\to6\to8\to9.
\]
In the second partition the first arrow of the right segment may
be used alone.
\end{introproposition}

\begin{proof}
See Appendix~\ref{app:hirz:bundle-detector}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hirz:bundle-spectrum}]
Proposition~\ref{prop:hirz:three} handles the ruling sum. For $\widehat G_0$ the four arrows multiply to the path from $1$ to $5$. For the longer ladders the two rows give $2s+3$ and $2s+4$ factors, respectively, with nonzero product on the witness interval. Corollary~\ref{cor:tools:detector} gives the corresponding lower bounds on the witness level. They match the recovery upper bounds. If either middle level were smaller than its upper bound, the weighted exceptional filtration would give a smaller generation time.
\end{proof}

\subsection{Generation in two cones from the toric diagonal}
\label{proof:hirz:bundle-spectrum}

The ladder construction starts at the time of the ruling sum, which is three. The diagonal resolution of Hanlon, Hicks and Lazarev gives a bundle of time two, through the Thomsen collection~\cite[Corollary~B and Remark~1.3]{HHL}.

\begin{proposition}[The time-two bundle]\label{prop:hirz:two}
Put
\begin{equation}\label{eq:hirz:thomsen-sum}
 B_2=\OO_X\oplus\OO_X(-f)\oplus\bigoplus_{k\in J_a}\OO_X(-S-kf),
 \qquad
 J_a=
 \begin{cases}
 \{0,1\},&a=0,\\
 \{1,\ldots,a+1\},&a>0.
 \end{cases}
\end{equation}
Then $\Theta_X(B_2)=\lev_{B_2\boxtimes B_2}(\OO_{\Delta_X})=2$.
\end{proposition}

\begin{proof}
The four rays of the fan are $(1,0),(0,1),(-1,a),(0,-1)$. Their divisor classes are $f,S,f,S+af$, respectively. At $(\rho,\tau)\in[0,1)^2$ the floor of each ray pairing contributes the associated divisor class with that integer coefficient. The resulting class is
\[
 \lfloor a\tau-\rho\rfloor f+\lfloor-\tau\rfloor(S+af).
\]
These represent the Thomsen collection~\cite[Section~2.3]{HHL}.
The floor convention there uses the negative ray pairings.
Inversion on the character torus gives the same collection of line
bundle classes, since changing a lift adds a principal divisor. At $\tau=0$ they give $0,-f$. At $\tau>0$ they give the classes $-S-kf$ for $k\in J_a$. The length-two resolution in~\cite[Corollary~B and Remark~1.3]{HHL}
has terms which are direct sums of exterior products of these line bundles, so the diagonal level with respect to $B_2\boxtimes B_2$ is at most two. The kernel inequality~\eqref{eq:kernel-bound} gives the same upper bound on $\Theta_X(B_2)$, and Rouquier's dimension bound gives the reverse inequality.
\end{proof}

The minimum $\Rdim(\FF_a)=2$ was obtained by Ballard and Favero~\cite[Proposition~3.37]{BallardFavero}. Their standard tilting bundle has time two for $a\le2$ and time three for $a\ge3$. For $a\ge4$ they show that every tilting bundle has time three~\cite[Remark~3.30 and Proposition~3.33]{BallardFavero}. The bundle $B_2$ has positive self-Ext for every $a\ge2$. Indeed, two of its summands give
\[
\Ext^1_X\bigl(\OO_X(-S-f),\OO_X(-S-(a+1)f)\bigr)
   \simeq H^1\bigl(\PP^1,\OO_{\PP^1}(-a)\bigr)\ne0 .
\]

\subsection{A pencil of bundles with two generation times}
\label{sec:variation-hirz}

The last superdiagonal entry of the rectangle controls whether the last recovery of $V$ takes one more cone. Keeping the rest of the matrices fixed gives examples with constant rank and $K_0$-class in a single family.

\begin{proposition}[Varying the final entry]\label{rem:hirz:time-specialization}
Fix $1\le s\le\nu-5$. In the enlarged rectangle of~\eqref{eq:hirz:enlarged-words}, use the terminal entry $u+\lambda w_0$ over $\mathbf{A}^1$. Its kernel and the fixed summands $R,T,E_B,E_C$ form a family of bundles $\mathcal G_{s,\lambda}$ of constant $K_0(X)$-class. The levels and time are
\[
\begin{array}{c|c|c}
 & (\lev_{\mathcal G_{s,\lambda}}(U),\lev_{\mathcal G_{s,\lambda}}(V))
   & \Theta_X(\mathcal G_{s,\lambda})=\lev_{\mathcal G_{s,\lambda}}(K_{\mathrm{wit}})\\ \hline
 \lambda=0 & (s,s) & 2s+3\\
 \lambda\ne0 & (s,s+1)&2s+4 .
\end{array}
\]
\end{proposition}

\begin{proof}
The added columns give full rank off $F_0$. On $F_0$ the extreme minors remain $x^h,u^h$. The enlarged map is therefore surjective over $X\times\mathbf{A}^1$, and its kernel has constant fibre class. At $\lambda=0$ use the odd word calculation. At $\lambda\ne0$ use the even calculation with $\lambda w_0$ as the spare marker. This rescaling preserves the composition conditions and leaves the image of the witness fixed.
\end{proof}

Lemma~\ref{lem:fixed-diagonal-filtration} for the four ruling objects
gives the same upper bounds for the diagonal level. Thus the three
equal functions (the witness level, the generation time and the
diagonal level) are lower semicontinuous and fail upper semicontinuity.
Indeed, the locus of time $2s+3$ is $\{0\}$ in $\mathbf{A}^1$. This
occurs on every $\FF_a$ for $b$ sufficiently large. For $a=2$, $b=3$ and $s=1$, one obtains time five at zero and time six elsewhere. The square and divisor data in this example use $x=\sigma s_0^3$ and $\zeta=\sigma s_1$, with spare marker $w_0=ts_1$.

\subsection{Moving the divisor away from prescribed points}
\label{sec:hirz:moving-diagonal}

The square blocks $B,C$ have determinants $x,x^2$. Their cohomology
is supported on $D_x$. If $D_x$ avoids the images of the centres of a
sequence of point blowups, the pullbacks of both square complexes are
acyclic near the exceptional locus. A change of basis on $F_0$ lets us
vary $D_x$ while keeping $K_{\mathrm{wit}}$ and all the recovery levels fixed. The fixed fibre component, when present, does not move with
$\theta$. To avoid a prescribed finite set we first choose the base
coordinates so that $F_\infty$ misses that set.

\begin{proposition}[Changing the diagonal section]\label{prop:hirz:pencil}
For $\theta\in\kk$, set
\begin{equation}\label{eq:hirz:pencil}
 x_\theta=x_0+\theta u=s_0^{b-a}(\sigma s_0^a+\theta t).
\end{equation}
Replacing $x_0$ by $x_\theta$ throughout the ladders preserves the witness, the exact levels of $U,V$ and the times of Theorems~\ref{thm:hirz:ladder-times} and~\ref{thm:hirz:bundle-spectrum}.
\end{proposition}

\begin{proof}
The sections $x_\theta,u$ give a basis on $F_0$. Define $q_\theta$ using this basis in the coefficient calculation of Theorem~\ref{thm:hirz:ladder-times}. Then $q_\theta(x_\theta)=\marr{x}$ and $q_\theta(x_0)=\marr{x}-\theta\marr{u}$. The images of the other ladder entries are unchanged. Both coefficients on $\Hom(R,V)$ are read on $F_0$, so $q_\theta$ kills the extra columns $s_1H^0(V)\subseteq\Hom(R,V)$. The image of $K_{\mathrm{wit}}$ retains the same model chain. For the enlarged rectangles, the minors on $F_0$ are now $x_\theta^h,u^h$. Away from $F_0$ the extra columns still give full rank, and the extra rows still give fibrewise injectivity in the squares. The cancellations use the common diagonal entry $x_\theta$, and the model maps agree with those used to prove the lower bounds.
\end{proof}

\begin{lemma}[Avoiding finitely many points]\label{lem:hirz:avoid}
For any finite set $\mathcal P\subset X$, one can choose base coordinates and $\theta\in\kk^\times$ such that the divisor of $x_\theta$ avoids $\mathcal P$. In a point-blowup tower with centres mapping to $\mathcal P$, all successive pullbacks of that divisor miss the centres.
\end{lemma}

\begin{proof}
Before fixing the ruling data, choose the base coordinates so that
$F_\infty$ is disjoint from $\mathcal P$. On each fibre outside $F_\infty$, the sections $x_0,u$ have no common zero. A point of $\mathcal P$ at which $u$ is nonzero excludes one value of $\theta$. If $u$ vanishes at the point, $x_0$ is already nonzero there. Choose $\theta\ne0$ outside this finite exclusion set. Near each point of $\mathcal P$ a local equation of the divisor is a unit, hence it pulls back to a unit at each centre over the point.
\end{proof}

\begin{corollary}[Ruling data for point blowups]\label{cor:hirz:blowup-input}
For each fixed $b\ge\max\{a,3\}$ and each finite set $\mathcal P$, the bundles in Theorem~\ref{thm:hirz:bundle-spectrum} and the ordinary ladders in Theorem~\ref{thm:hirz:ladder-times} can be chosen with $D_x$ disjoint from $\mathcal P$. They retain $R\oplus T$ and satisfy
\[
 e_U=\lev_G(U)\le e_V=\lev_G(V),\qquad
 \Theta_X(G)=3+e_U+e_V .
\]
In particular every time at least three is realized by such a bundle upon enlarging $b$.
\end{corollary}

\begin{proof}
Choose $x=x_\theta$ as in Lemma~\ref{lem:hirz:avoid} and apply Proposition~\ref{prop:hirz:pencil} to the two tables.
\end{proof}

\begin{remark}[A movable divisor summand]\label{cor:hirz:sheaf-form}
The transpose of a nonempty ordinary rectangular ladder is injective as a map of sheaves, since the leading square has determinant a power of $x$. Taking derived duals and shifting the dual ladder summands by one therefore gives a coherent sheaf with the same level-zero closure as the dual generator. It contains $B^\vee[1]\simeq\OO_{D_x}$, and its time is attained by $K_{\mathrm{wit}}^\vee[2]\simeq\OO_{D_\zeta}(-f)$. Here we use duality as an exact anti-equivalence and~\eqref{eq:hirz:Z-sheaf} for the dual of the witness.
\end{remark}

\section{The diagonal spectrum and exterior products}
\label{sec:diagonal-sharpness}

Recovering the two omitted terms bounds the level of the diagonal with the ladder generator on the second factor. The lower bound from the witness makes the estimate exact. Exterior products then give exact levels on product varieties.

\subsection{A common witness and diagonal filtration over a finite range}
\label{sec:fixed-range-proof}\label{app:ladder:diagonal}

\begin{corollary}[A first factor for the ladder generators]\label{cor:ladder-diagonal}
Let $X$ be smooth projective over $\kk$ with compatible ladder data as in Theorem~\ref{thm:tools:ladder} or its orthogonal-block version, Corollary~\ref{lem:quad:block}. Write $N$ for the number of blocks. There is a perfect complex $A$ depending only on the ordered collection such that
\[
\begin{aligned}
 \delta_X(G_r)&=\lev_{A\boxtimes G_r}(\OO_{\Delta_X})=2r+N
    &&(0\le r\le \ell+1),\\
 \delta_X(H_s)&=\lev_{A\boxtimes H_s}(\OO_{\Delta_X})=2s+N-1
    &&(1\le s\le \ell+1).
\end{aligned}
\]
\end{corollary}

\begin{proof}
Take $A$ from Lemma~\ref{lem:fixed-diagonal-filtration}. All entries outside the pair $U,V$ have level zero. For either ladder generator $G$ the upper bound $N-1+\lev_G(U)+\lev_G(V)$ is its generation time, by the ladder theorem. The kernel inequality gives the reverse bound.
\end{proof}

\begin{mainproof}{Theorem}{cor:fixed-range}
Fix the upper time $t_0$ and write $j=t-(N-1)$. On $\PP^n$ for $n\ge2$ and on $Q^n$ for $n\ge3$, take one mutation stage with enough arrows for all the required lengths and with $\rk V>n+1$. Fix the witness $K_{\mathrm{wit}}$, the maps $x,u$ and a marker list by the bundle constructions in Sections~\ref{ch:projective} and~\ref{ch:quadrics}. For $j=2r+1$ use the bundle representing $G_{n,r}$ up to shifts of summands. For $j=2s>0$ use the one representing $H_{n,s}$. The shorter words use initial segments of the fixed marker list. These bundles have the same zeroth layers as the corresponding ladder generators, so the ladder times and the levels of $U,V,K_{\mathrm{wit}}$ carry over to the bundles.

On $\FF_a$ choose the ruling twist $b$ large enough for the words of Theorem~\ref{thm:hirz:bundle-spectrum} up to $t_0$. Take $\widehat G_0$ for $j=1$. For $s\ge1$ take $\widehat H_s^{\mathrm{odd}}$ when $j=2s$ and $\widehat H_s^{\mathrm{even}}$ when $j=2s+1$. Use one spare marker $w_0$ for all the even words and the same initial marker segments for the other positions. The ruling witness~\eqref{eq:hirz:Z-sheaf} gives the required level for each bundle. The two recovery levels are $(0,1)$ for $\widehat G_0$, $(s,s)$ for $\widehat H_s^{\mathrm{odd}}$ and $(s,s+1)$ for $\widehat H_s^{\mathrm{even}}$, as required. The quadric surface is included through $\FF_0$.

For $j=0$ take the sum of all objects of the chosen collection. Both omitted terms now have level zero. Lemma~\ref{lem:collection-witness} gives $\lev_{B_{N-1}}(K_{\mathrm{wit}})=N-1$ for the same witness.

It remains to choose a common first factor which is a vector bundle.
Write $E_i$ for the collection entries, including the entries in
the initial orthogonal block when present, and $A_i$ for their
coefficients in the evaluation tower of
Lemma~\ref{lem:fixed-diagonal-filtration}. Applying the kernel
transforms to $E_j$ shows that
\[
 R\Gamma(X,A_i\otimes E_j)\simeq
 \begin{cases}\kk[0],&i=j,\\0,&i\ne j.\end{cases}
\]
Indeed, the evaluations at later blocks vanish by semiorthogonality,
the evaluation at the block containing $E_j$ is an isomorphism
onto $E_j$, and its cone is zero. Orthogonality within a block
separates its entries. Equivalently, under the tilting equivalence
for $\bigoplus_j E_j^\vee$, each $A_i$ corresponds to the simple
module at the $i$th vertex. Hence these tests identify the coefficients
uniquely.

In the initial projective-space collection the coefficient paired
with $\OO(-j)$ is $\Omega^j(j)[j]$ by Beilinson's
calculation~\cite{Beilinson}. For the initial quadric collection,
Kapranov's paired bundles satisfy these tests after shifting each by the
degree of its unique nonzero paired cohomology group~\cite[Proposition~4.11]{Kapranov}.
Earlier coefficients are unchanged when the last pair is mutated,
since they annihilate the subcategory generated by that pair.
For the new last pair $(V_m,V_{m+1})$ the coefficients are
$V_{m+2}^\vee[1]$ and $V_{m+1}^\vee$, respectively. The mutation
sequence~\eqref{eq:mutseq} and strong semiorthogonality verify the
two tests for the pair, and all tests against earlier entries vanish
by semiorthogonality.

On the ruling the four coefficients for $(R,U,V,T)$ are
\[
 \omega_\pi(-f)[2],\qquad \omega_\pi[1],\qquad
 V^\vee(-2f)[1],\qquad T^\vee,
\]
where $\omega_\pi$ denotes the relative canonical bundle. These
pairings follow from relative degree $-1$ acyclicity,
$R\pi_*\omega_\pi=\OO_{\PP^1}[-1]$, and the cohomology of line
bundles on $\PP^1$.

Thus in each collection the coefficients are shifts of vector
bundles. Take $A$ to be the sum of those bundles without their
shifts. Removing individual shifts preserves the level-zero
closure, also after exterior product with $B_t$. For every $j$ the
bounds are
\[
\begin{aligned}
 t=\lev_{B_t}(K_{\mathrm{wit}})
 &\le \Theta_X(B_t)\le \delta_X(B_t)
 \le \lev_{A\boxtimes B_t}(\OO_{\Delta_X})\\
 &\le N-1+\lfloor j/2\rfloor+\lceil j/2\rceil=t .
\end{aligned}
\]
This proves all the equalities with $A$ and $K_{\mathrm{wit}}$ fixed.
\end{mainproof}

Thus a single collection and its associated diagonal filtration work
throughout the chosen range. The individual levels of the omitted
members are controlled as well as the level of the diagonal.

\subsection{Simultaneous realization on a single factor}

\begin{mainproof}{Theorem}{thm:paper:main}
Theorem~\ref{cor:fixed-range} covers all $t\ge n$ on $\PP^n$ for $n\ge2$ and $Q^n$ for $n\ge3$, and all $t\ge3$ on $\FF_a$. For time two on a Hirzebruch surface, take the bundle $B_2$ of Proposition~\ref{prop:hirz:two} and set $A_2=B_2$. This also covers the quadric surface $Q^2\simeq\FF_0$. Rouquier's dimension lower bound~\cite[Proposition~7.16]{Rouquier} gives $\Theta_X(G)\ge\dim X$ for every strong generator $G$. Since $\delta_X(G)\ge\Theta_X(G)$, both spectra start at $\dim X$. Proposition~\ref{prop:optimal-factor} gives the equality with first factor \(B_t^\vee\).
The product assertion follows from Corollary~\ref{cor:bundle-products} below.
\end{mainproof}

For $\PP^n$ with $n\ge2$ and $Q^n$ with $n\ge3$, the left endpoint
also follows directly from Lemma~\ref{lem:fixed-diagonal-filtration}:
the full strong collection has $n+1$ orthogonal blocks and all its
entries have level zero with respect to their sum.
This gives $\Ddim(X)\le n$, with equality by Rouquier's lower bound.
The classical diagonal resolutions are due to
Beilinson~\cite{Beilinson} and Kapranov~\cite[Propositions~4.6--4.7]{Kapranov}.
For Hirzebruch surfaces, including $Q^2\simeq\FF_0$, a diagonal
resolution of length two is given by Brown and
Sayrafi~\cite[Example~3.9]{BrownSayrafi}. The particular time-two
bundle in Proposition~\ref{prop:hirz:two} uses the Thomsen collection
of Hanlon, Hicks and Lazarev~\cite{HHL}.
The ladder construction realizes the higher ordinary and diagonal
levels with the same bundles.

\subsection{Additivity of diagonal levels under exterior products}
\label{app:ladder:products}

\begin{lemma}[Levels of exterior products]\label{lem:exterior-product-level}
Let $X,Y$ be smooth projective varieties over $\kk$. Let $M\in D^b(X)$ and $N\in D^b(Y)$ be nonzero objects. If their levels with respect to $G\in D^b(X)$ and $H\in D^b(Y)$ are finite, then
\[
 \lev_{G\boxtimes H}(M\boxtimes N)=\lev_G(M)+\lev_H(N).
\]
\end{lemma}

\begin{proof}
Write $a=\lev_G(M)$ and $b=\lev_H(N)$. For the upper bound, take filtrations exhibiting $M$ and $N$ as summands of objects built in $a$ and $b$ cones. In the tensor filtration of their exterior product, the layer of index $k$ is the sum of the products of layers with indices adding to $k$. There are $a+b+1$ layers, each built by sums, shifts and summands of $G\boxtimes H$. This is the tensor filtration of Elagin and Lunts~\cite[Lemma~4.9 and the proof of Lemma~4.5]{ElaginLunts}. It gives the upper bound since $M\boxtimes N$ is a summand of the product.

The categories involved have finite total graded Hom, so the ghost lemma and its converse~\cite[Lemma~2.17]{BFK} give a chain of $a$ $G$-ghosts out of $M$ and a chain of $b$ $H$-ghosts out of $N$ with nonzero composites $f\colon M\to M'$ and $g\colon N\to N'$. At level zero use the identity as the empty composite. Tensor the first chain with the identity of $N$ and the second with the identity of $M'$. By the graded Künneth isomorphism for Hom, every map in the concatenated chain is a $(G\boxtimes H)$-ghost and the composite $f\boxtimes g$ is nonzero. This proves the lower bound.
\end{proof}

\begin{proposition}[Additivity of diagonal levels]\label{prop:bundle-product}
Let $G,H$ be strong generators on smooth projective varieties $X,Y$ over $\kk$. Then $G\boxtimes H$ is a strong generator on $X\times Y$, and
\[
 \delta_{X\times Y}(G\boxtimes H)=\delta_X(G)+\delta_Y(H).
\]
Moreover
\[
 \Theta_X(G)+\Theta_Y(H)
 \le \Theta_{X\times Y}(G\boxtimes H)
 \le \delta_X(G)+\delta_Y(H).
\]
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:exterior-product-level} to the two diagonals with generators $G^\vee\boxtimes G$ and $H^\vee\boxtimes H$. Permuting the middle factors sends their product diagonal to $\OO_{\Delta_{X\times Y}}$ and the product of the generators to $(G\boxtimes H)^\vee\boxtimes(G\boxtimes H)$. Thus the latter generates the diagonal in $\delta_X(G)+\delta_Y(H)$ cones by Proposition~\ref{prop:optimal-factor}. The kernel inequality shows that $G\boxtimes H$ is strong, and its optimal first factor is $(G\boxtimes H)^\vee$. This gives the asserted diagonal equality and the upper bound for the ordinary time. For the lower bound, take objects attaining the generation times of $G$ and $H$. Their exterior product has level $\Theta_X(G)+\Theta_Y(H)$ by Lemma~\ref{lem:exterior-product-level}.
\end{proof}

\subsection{The two spectra of products}

\begin{corollary}[Vector bundle generators on products]\label{cor:bundle-products}
Let $X=X_1\times\cdots\times X_m$, where $m\ge1$ and $d=\dim X\ge2$.
Suppose that each $X_i$ is a positive-dimensional projective space,
a smooth quadric of dimension at least two, or a Hirzebruch surface.
For every $t\ge d$ there is a vector bundle $B_t$ with
$\Theta_X(B_t)=\delta_X(B_t)=t$. Thus
\[
 \OSpec(X)=\DSpec(X)=\{\,t\in\mathbf Z:t\ge d\,\}.
\]
\end{corollary}

\begin{proof}
On $\PP^1$, the diagonal is a divisor of bidegree $(1,1)$. Its defining sequence puts its structure sheaf in one cone from $C\boxtimes C$ for $C=\OO(-1)\oplus\OO$. The kernel inequality and the dimension lower bound give $\Theta_{\PP^1}(C)=\delta_{\PP^1}(C)=1$.

If all factors are lines, group two of them as $\PP^1\times\PP^1\simeq\FF_0$. Choose a factor $X_i$ of dimension at least two. The single-variety case of Theorem~\ref{thm:paper:main}, proved above, gives a bundle of time $\dim X_i+(t-d)$ on that factor. Use minimum-time bundles on the other factors, including the bundle $C$ on the lines. The exterior product has both times equal to $t$ by Proposition~\ref{prop:bundle-product}. The dimension lower bound applied on $X$ excludes smaller values in either spectrum.
\end{proof}

\section{Variation in families}
\label{sec:variation}

The examples in Sections~\ref{sec:plane-extension} and~\ref{sec:variation-hirz}
show how a change in the differential can lower the generation time
without changing the rank or the class in \(K_0(X)\). We now describe
the self-extension locus on projective spaces and quadrics, and then
construct arbitrarily large jumps on the plane.

\subsection{Self-extensions on projective spaces and quadrics}
\label{sec:self-extensions}

The reduction from five cones to four in Section~\ref{sec:plane-extension} uses the same entry \(u\) in the rectangle and in the square. We now fix the rectangle and determine which self-extensions give the shorter recovery. The exceptional pair calculates the extension space, and the detector tests the resulting middle terms.

Let \(X=\PP^n\), \(n\ge2\), or \(X=Q^n\), \(n\ge3\). Take a mutation stage \(m\ge3\) satisfying the arrow bound \eqref{eq:size} or \eqref{eq:quad:size} for \(\ell=0\) and with \(\rk V_m>n+1\). Put
\[
 U=\OO_X(-2),\qquad F=V_{m-1},\qquad V=V_m,\qquad
 W=V_{m+1},\qquad \mathsf H=\Hom(U,V).
\]
Let \(A_0\) be the sum of the retained collection entries. Fix \(x,u\in \mathsf H\) independent on every fibre, and let \(L=\kk x\) and \(S=\langle x,u\rangle\). Evaluation realizes \(U\otimes L\subset U\otimes S\) as subbundles of \(V\). Define
\[
 \begin{gathered}
 E=V/(U\otimes L),\qquad D_u=V/(U\otimes S),\\
 C_y=\coker\begin{pmatrix}x&y\\0&x\end{pmatrix},\qquad
 \mathcal G_y=A_0\oplus E\oplus D_u\oplus C_y\quad(y\in \mathsf H).
 \end{gathered}
\]
The square is fibrewise injective. Taking cohomology of the short exact sequence of complexes defined by the first row and column gives a self-extension of \(E\) with middle term \(C_y\). Let \(p:E\to D_u\) be the quotient.

\Needspace{14\baselineskip}
\begin{theorem}[Generation times in the self-extension family]\label{thm:self-extension-family}
The self-extension of middle term \(C_y\) corresponds to \(y\bmod L\) under the identification \(\Ext^1(E,E)\simeq \mathsf H/L\) given by \(x\). There is a perfect witness $K$ and a perfect first factor $A$,
both independent of $y$, with $A$ determined by the ordered collection.
The following equalities hold.
\[
\begin{array}{c|cc|c}
y & \lev_{\mathcal G_y}(U) & \lev_{\mathcal G_y}(V) &
       \lev_{\mathcal G_y}(K)=\Theta_X(\mathcal G_y)=\delta_X(\mathcal G_y)\\ \hline
 y\in S\setminus L & 1 & 1 & n+2\\
 y\in L\ \text{or}\ y\notin S & 1 & 2 & n+3
\end{array}
\]
Moreover, $\lev_{A\boxtimes\mathcal G_y}(\OO_{\Delta_X})=
\Theta_X(\mathcal G_y)$ for all $y$.
Thus exactly one projective extension class saves a cone. It is
\[
 \PP(S/L)=\PP\ker\bigl(p_*:\Ext^1(E,E)\longrightarrow\Ext^1(E,D_u)\bigr).
\]
Equivalently, \(\Theta_X(\mathcal G_y)=n+2\) if and only if there
exists a short exact sequence \(0\to V\to C_y\to D_u\to0\).
The Hom space \(\Hom(C_y,D_u)\) has dimension \(2\) at this point and
at the split class, and dimension \(1\) at every other nonsplit class.
The bundles \(\mathcal G_y\) have constant rank and \(K_0\)-class.
Distinct nonzero projective extension classes yield nonisomorphic
bundles \(\mathcal G_y\).
\end{theorem}

\begin{proof}
Apply \(\Hom(U,-)\) and \(\Hom(V,-)\) to the two quotient sequences defining \(E\) and \(D_u\). The strongness of \((U,V)\) gives \(\Hom(U,E)=\mathsf H/L\) and \(\Hom(U,D_u)=\mathsf H/S\). The spaces \(\Hom(V,E)\) and \(\Hom(V,D_u)\) are spanned by the quotient maps, with higher Ext groups zero. These maps restrict to zero on \(U\otimes L\). Applying \(\Hom(-,E)\) and \(\Hom(-,D_u)\) to \(0\to U\otimes L\to V\to E\to0\) therefore gives
\[
 \Ext^1(E,E)=(\mathsf H/L)\otimes L^\vee,\qquad
 \Ext^1(E,D_u)=(\mathsf H/S)\otimes L^\vee,\qquad
 \Hom(E,D_u)=\kk p.
\]
Choosing \(x\) identifies the class of the square with \(y\bmod L\), with the sign convention for which its off-diagonal entry represents the extension class. The map \(p_*\) is the projection on the first factor. If \(\eta\) is the class of \(C_y\), the exact sequence
\[
 0\longrightarrow\kk p\longrightarrow\Hom(C_y,D_u)
 \longrightarrow\kk p\xrightarrow{p\mapsto p_*\eta}\Ext^1(E,D_u)
\]
gives the asserted dimensions. The self-extension sequence gives \([C_y]=2[E]\) in \(K_0(X)\) and constant rank.

For \(y\notin S\), every nonzero map \(C_y\to D_u\) factors through
the quotient to \(E\) followed by \(p\). Its kernel is an extension of
\(U\) by \(E\), hence is \(E\oplus U\) since \(\Ext^1(U,E)=0\).
For the split class, a change of basis in \(E^{\oplus2}\) gives
the same kernel, using \(\Hom(E,D_u)=\kk p\). Neither kernel is
isomorphic to the exceptional, indecomposable bundle \(V\).

When the class \(\eta\) is nonzero, the connecting map
\(\End(E)\to\Ext^1(E,E)\) sends the identity to \(\eta\).
Since \(\End(E)=\kk\) by Corollary~\ref{cor:ladder-extensions},
it follows that \(\Hom(E,C_y)=\kk\), generated by the extension
inclusion. Therefore an isomorphism of two nonsplit middle terms
must identify the inclusions and the quotients up to scalar. It
identifies their projective extension classes, and conversely
proportional nonzero classes have isomorphic middle terms.
Krull--Schmidt cancellation of the fixed summands proves the
corresponding assertion for \(\mathcal G_y\).

The column and row inclusions give the sequences
\[
 0\to U\to E\to D_u\to0,\qquad
 0\to U\to V\to E\to0,\qquad
 0\to V\to C_u\to D_u\to0.
\]
The first two give level bounds \(1,2\) for \(U,V\). If \(y=a x+b u\)
with \(b\ne0\), subtract \(a\) times the second row from the first, divide
the second column by \(b\), and multiply the second row by \(b\). The
resulting square has cokernel \(C_u\), so the last sequence recovers \(V\)
in one cone and supplies the required exact sequence. Together with
the preceding kernel argument this proves the intrinsic criterion
for the distinguished class. Lemma~\ref{lem:fixed-diagonal-filtration} gives the common
first factor \(A\) and diagonal upper bound
\(n+\lev_{\mathcal G_y}(U)+\lev_{\mathcal G_y}(V)\).

We choose the witnesses before varying $y$. The quotient
$\mathcal Q=V(2)/(\OO_X\otimes S)$ is a vector bundle because $x,u$
are independent on every fibre. Since $H^0(X,\OO_X)=\kk$, the
natural map $\mathsf H/S\to H^0(X,\mathcal Q)$ is injective. Choose
finitely many points $o_i$ such that
\[
 \mathsf H/S\longrightarrow\bigoplus_i\mathcal Q_{o_i}
 \quad\text{is injective}.
\]
A section outside the global span of \(x,u\) can still lie in
their pointwise span at a particular point. These finitely many
tests detect every nonzero class modulo the global span. They exist
by successively evaluating a nonzero section in the remaining
kernel, reducing its dimension at each step.

At each $o_i$ fix adapted Koszul coordinates on projective space,
or split coordinates on the quadric with $o_i=o_+$. Choose the
mutation basis using Lemma~\ref{lem:mutation:arrow-at-point}, so that
$j_1(F_{o_i})\cap\langle x(o_i),u(o_i)\rangle=0$. Fix a nonzero
section of $F$ and the resulting Koszul or spinor witness $K_i$.
All these choices are independent of $y$. Put $K=\bigoplus_i K_i$.

The witness $K$ stays fixed; the summand and the detector used in
the lower bound may depend on $y$. For $y\in S$ use any of the chosen points. For $y\notin S$, select
one at which the image of $y$ in $\mathcal Q_{o_i}$ is nonzero.
Writing $o=o_i$, choose $\xi$ annihilating $j_1(F_o)$ and $u(o)$
with $\xi(x(o))=1$, and choose $\upsilon$ with values $0,1$ on
$x(o),u(o)$. When $y\notin S$, require also $\upsilon(y(o))=0$,
which is possible because the three values are independent.
Then $x,u$ satisfy~\eqref{eq:xu-evaluation}, so
Lemma~\ref{lem:projective:koszul-selection} or Lemma~\ref{lem:quad:path}
supplies compatible data for $K_i$ with $\ell=0$. On an even
quadric use Corollary~\ref{lem:quad:block} for the initial block.

For \(y\in L\), \(C_y\simeq E^{\oplus2}\), so \(\mathcal G_y\) has the same level-zero subcategory as \(G_1\). For \(y\in S\setminus L\) it has the level-zero subcategory of \(H_1\). The ladder theorem gives $\lev_{\mathcal G_y}(K_i)\ge n+3$ and
$\lev_{\mathcal G_y}(K_i)\ge n+2$, respectively.

For \(y\notin S\), subtract \(\xi(y(o))\) times the second row from
the first. The new off-diagonal entry is \(y'=y-\xi(y(o))x\), and
\(C_y\simeq C_{y'}\). Both evaluation functionals vanish on \(y'\),
and \(y'(o)\ne0\). The span \(Z\) of the central witness entries is contained in \(\ker\operatorname{ev}_o\). Thus \(y'\notin Z\), and in the basis extension of Lemma~\ref{lem:mutation:fibre-choice} we may send \(y'\) to zero while preserving the assignments on \(Z\) and the two evaluation coefficients. The model summand of the witness is preserved. The model image of the added square is then two copies of \(B\). For the detector of \(G_1\), adjoining these copies adds no new cohomology intervals. Every factor in the path product for \(G_1\) still annihilates generator cohomology, and the product acts nontrivially on the witness. Corollary~\ref{cor:tools:detector} gives $\lev_{\mathcal G_y}(K_i)\ge n+3$.

In each case the lower bound for one summand of $K$ matches the
diagonal upper bound. Hence the fixed sum $K$ attains
$\Theta_X(\mathcal G_y)$ for every $y$. A decrease in either individual
recovery level would lower the diagonal upper bound below this value,
so both recovery levels are exact.
\end{proof}

The upper-right entry of the square may vary in a complement to \(L\) in \(\mathsf H\), giving an algebraic family of bundles. Its time drops to \(n+2\) along the line of \(u\bmod L\) away from the origin, with time \(n+3\) at the split extension and off the line.
The locus of time $n+2$ in $\mathsf H/L$ is a punctured line.
It is neither open nor closed. Consequently the three equal
functions $\lev_{\mathcal G_y}(K)$, $\Theta_X(\mathcal G_y)$ and
$\delta_X(\mathcal G_y)$ are neither upper nor lower semicontinuous
in the Zariski topology.

Over \(\PP(\mathsf H/L)\) the square is defined on \(U\boxtimes(\OO\oplus\mathcal L)\) with values in \(V\boxtimes(\OO\oplus\mathcal L)\), where \(\mathcal L=\OO_{\PP(\mathsf H/L)}(-1)\) and the chosen complement lifts the universal line. There the smaller value occurs at the single closed point
\(\PP(S/L)\), so these functions are lower semicontinuous and fail
upper semicontinuity.

\subsection{Arbitrarily large jumps on the plane}

In the preceding family the distinguished class replaces the two-cone
recovery of $V$ by a one-cone recovery. A long independent rectangle
can be shortened in the same way if we adjoin two appropriate
square ladders.

\begin{mainproof}{Theorem}{thm:large-jumps}
Fix $r\ge1$. Choose a sufficiently large mutation stage of the
Beilinson triple $(U,V,W)$ and fix compatible data as in
Corollary~\ref{cor:projective:bundle}, with $\ell\ge2r-1$ markers and
$x,u$ fibrewise independent. Write
\[
 \mathbf c=(c_1,\ldots,c_r)=(w_1,\ldots,w_{r-1},u),
 \qquad d_i=w_{r-1+i}\quad(1\le i\le r).
\]
For $h=r,r+1$, let $S_h(\lambda,\mu)$ be the cokernel of the square
map $U^h\to V^h$ with diagonal $x$, superdiagonal
$\lambda c_i+\mu d_i$ for $1\le i<h$, and all other entries zero.
Set
\[
 \mathcal G_{\lambda,\mu}
 =W\oplus E\oplus D_{\mathbf c}\oplus S_r(\lambda,\mu)
             \oplus S_{r+1}(\lambda,\mu).
\]
The two square maps over $\PP^2\times\mathbf{A}^2$ are injective on
every fibre by triangularity and the fact that $x$ is nowhere zero.
Their cokernels are vector bundles of classes $h([V]-[U])$ on
each plane. The rectangle is fibrewise injective by
Corollary~\ref{cor:ladder-extensions}. In particular the formula
defines a family of bundles of constant rank and $K_0$-class.

Take $K=K_{\mathrm{wit}}$ for the chosen data and let $A$ be the first
factor from Lemma~\ref{lem:fixed-diagonal-filtration}. Each family
member contains the bundle representing $G_r$, so the common diagonal
bound is $2r+3$. At the origin the two squares split into copies of
$E$, giving equality on the same witness.

If $\mu\ne0$, postcompose $q$ with the identity-on-objects
endomorphism of the plane model sending
\[
 \overline d_i\longmapsto-(\lambda/\mu)\overline c_i
\]
and fixing all other arrows. This respects the relations because
the sole surviving length-two product in the plane model is
$\beta\marr{x}$, and $\beta\overline c_i=\beta\overline d_i=0$.
The model image of the witness still contains the model chain;
the rectangle is unchanged, and the two squares now become sums
of basic blocks. The detector for $G_r$ therefore gives
$\lev_{\mathcal G_{\lambda,\mu}}(K)\ge2r+3$.

It remains to consider $\mu=0$, $\lambda\ne0$. Rescaling the source
and target summands of each square by successive powers of $\lambda$
removes the common coefficient $\lambda$ on the superdiagonal.
The first $r$ source columns and target rows of the rectangle form
the smaller square, with quotient $U[1]$. The larger square has
the rectangle as its quotient by the last target summand $V$.
These two exact sequences of complexes give both $U,V$ at level
at most one. The diagonal filtration now gives the upper bound
$1+1+2=4$.

For sharpness, compose $q$ with the projection to the model with
$\ell=0$ that kills all markers but fixes $\marr{x},\marr{u},\marr{z},\beta$.
In this model the rectangle splits as $D(u)$ and $r-1$ copies of $B$.
The smaller square is a sum of $r$ copies of $B$, and the larger
one is $C\oplus B^{\oplus(r-1)}$. Thus the image has the same
level-zero closure as $H_1$ in the smaller model, and the witness
still contains its model chain. The $H_1$ detector gives the lower
bound four. In every case the witness lower bound matches the
diagonal upper bound with the same $A$, proving the theorem.
\end{mainproof}

The parameter locus of time four is a punctured line. Its failure
to be open or closed gives both failures of semicontinuity, now
with a difference of $2r-1$ between the two values. The argument
uses the absence of an incoming prefix in the plane model.

\appendix

\section{The line-quiver calculation}
\label{sec:tools:ladder-proof}

The construction of Proposition~\ref{prop:ladder:detector} uses two types of maps. The maps between the segment modules control the cohomology of the ladders. The extension maps between consecutive intervals join the witness. We verify the relations on projective resolutions before computing their effects on cohomology.

\subsection{The detector on projective resolutions}
\label{app:detector-data}\label{subsec:tools:ladder-proof}\label{subsec:tools:strict-models}

In the line algebra paths are written in travel order, as in
Section~\ref{sec:tools:detectors}. Model morphisms and their chain-map
realizations are composed in categorical order, for example
$\marr{x}\delta=\marr{x}\circ\delta$.

\paragraph{Maps on one segment.}
Use the segment modules $X=\bigoplus_{i=2}^L\mathsf I_i$ and $Y=\bigoplus_{i=1}^L\mathsf I_i$ of~\eqref{eq:ladder:object-assignments}, where $\mathsf I_i=[i,L]$ in local vertex coordinates. The map $\iota:X\to Y$ includes $\mathsf I_i$ into $\mathsf I_{i-1}$. For each cutoff $t$, let $c_{\ge t}:X\to Y$ send $\mathsf I_i$ identically to the summand with the same index for $i\ge t$, and to zero for $i<t$. Thus $c_{\ge2}$ is the full diagonal map.

On both segments $\marr{x}$ acts by $\iota$ and $\marr{u}$ by $c_{\ge2}$. The images of the markers used in the word are
\[
\marr{w}_j\longmapsto
\begin{cases}
 c_{\ge L-j},&L=r+2,\quad 1\le j<r\qquad\text{(independent family)},\\
 c_{\ge L-1-2j},&L=2s+2,\quad 1\le j<s\qquad\text{(repeated family)}.
\end{cases}
\]
All unused markers map to zero.

\paragraph{Joining the segments.}
The line runs from $\min(1,v_0)$ to $M=2L+1$, with $v_0$ and $\rho$ as in Proposition~\ref{prop:ladder:detector}. A local interval $\mathsf I_i$ gives $[i,L]$ on the left and $[L+i,2L]$ on the right, extended by zero. It is projective on its own segment and has a two-term projective resolution on the whole line.

For consecutive intervals, the short exact sequence
\[
0\longrightarrow[b+1,c]\longrightarrow[a,c]\longrightarrow[a,b]\longrightarrow0
\]
defines an extension $[a,b]\to[b+1,c][1]$. Take $\marr{z}$ to be this extension from $[2,L]$ in $X_{\mathrm{left}}$ to $[L+1,2L][1]$ in $Y_{\mathrm{right}}[1]$. Take $\beta$ to be the next extension from the latter summand to $S_M[2]$. All other components of $\marr{z}$ and $\beta$ are zero.

When $p\ge1$, prescribe
\[
\Psi(P_p)=[2-\rho,1][-1],\qquad
\Psi(P_i)=S_{2-\rho-(p-i)}[-1-(p-i)]\quad(i<p),
\]
with adjacent extensions on the prefix, the final one entering the summand $[2,L]$ of $X_{\mathrm{left}}$. For $\rho=2$ the last prefix interval is $[0,1]$, as in~\eqref{eq:ladder:first-partition}.

\begin{lemma}[Strict realization]\label{lem:ladder:strict-realization}
The preceding object and arrow assignments lift to an additive functor $\add(\Lcat_{p,\ell})\to C^b(\operatorname{proj}\text{-}\Lambda)$. Termwise application and totalization give an exact functor
\[
\Psi:K^b(\add(\Lcat_{p,\ell}))\longrightarrow D^b(\operatorname{mod}\text{-}\Lambda).
\]
\end{lemma}
\begin{proof}
For an interval ending before $M$, put $\Pi_j=[j,M]$ and use
\[
[\Pi_{b+1}\xrightarrow{(-1)^t\iota}\Pi_a]
\quad\text{in internal degrees }-1-t,-t,
\]
where $\iota$ is the inclusion. If $b=M$, use the one-term projective $\Pi_a$ in degree $-t$. This complex represents $[a,b][t]$, with the differential sign $(-1)^t$ of the cohomological shift. We use these representatives for every interval in the detector.

The predecessor map on a segment $[i,L]\to[i-1,L]$ lifts to the inclusion on the interval-start projectives and the identity on their common boundary projective $\Pi_{L+1}$. Each identity component of a diagonal map lifts to the identity on both terms of the corresponding resolution, and each zero component lifts to zero. Use the translated representatives on the right segment, shifted by one. These are chain maps because their inclusion squares commute.

For an adjacent extension $[a,b][t]\to[b+1,c][t+1]$, use the identity from the source boundary projective $\Pi_{b+1}$ to the target start projective $\Pi_{b+1}$, both in degree $-1-t$. All other components are zero. The target differential vanishes on its start term, and the map vanishes on the image of the source differential, so this is a chain map. The next adjacent extension acts in degree $-2-t$. Thus the composite of consecutive extensions is already zero as a chain map. In particular, $\delta,\marr{z},\beta$ have their nonzero components in internal degrees $0,-1,-2$, respectively. Earlier prefix extensions also act in distinct successive degrees.

Write $a_i:P_i\to P_{i+1}$ for a prefix arrow occurring before $\delta$. The table lists the composites when the indicated arrows exist. The representative of $\marr{x}\delta$ is needed even for $\rho=1$, when its derived class is zero.
\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.20\textwidth}>{\raggedright\arraybackslash}p{.12\textwidth}>{\raggedright\arraybackslash}p{.61\textwidth}@{}}
\toprule
Path & Image & Verification\\
\midrule
$a_{i+1}a_i$, $\delta a_{p-1}$ & $0$ & The adjacent-extension representatives have nonzero components in different internal degrees.\\[3pt]
$\marr{x}\delta$, $\marr{u}\delta$ & nonzero & The incoming map reaches the index-two summand of $X_{\mathrm{left}}$, on which both the predecessor map and the full diagonal are nonzero.\\[3pt]
$\marr{w}_j\delta$ & $0$ & Every $\marr{w}_j$ used in the word has cutoff at least three and hence is zero on that index-two summand. Unused $\marr{w}_j$ are zero.\\[3pt]
$\marr{z}\delta$ & $0$ & The nonzero components of $\delta$ and $\marr{z}$ have internal degrees $0$ and $-1$.\\[3pt]
$\beta\marr{x}$ & nonzero & On the right segment the predecessor map sends index two to index one, the summand read by $\beta$.\\[3pt]
$\beta\marr{u}$, $\beta\marr{w}_j$ & $0$ & Diagonal maps start at indices at least two and do not reach the index-one summand read by $\beta$.\\[3pt]
$\beta\marr{z}$ & $0$ & The nonzero components of $\marr{z}$ and $\beta$ have internal degrees $-1$ and $-2$.\\
\bottomrule
\end{tabular}
\end{center}
The three nonzero composites, or just $\beta\marr{x}$ when $p=0$, define the images of the corresponding basis morphisms between nonconsecutive objects. For $p>0$, composing $\beta$ with the two incoming composites gives $\beta\marr{x}\delta$ and $\beta\marr{u}\delta$. Both vanish because the incoming composites land in the left segment and $\beta$ reads only the right segment. Every other length-three path contains a zero pair, and every longer path contains a length-three path. Together with identities and linearity, this verifies composition in $\Lcat_{p,\ell}$ as an equality of chain maps.

Extending the assignments to matrices and splitting idempotents gives the additive functor. Proposition~\ref{prop:tools:strict} gives its exact extension $\Psi$.
\end{proof}

\paragraph{A strict composite and its derived class.}
When $p>0$, the chosen chain map for $\marr{x}\delta$ is the nonzero inclusion $\Pi_2\hookrightarrow\Pi_1$ in internal degree zero. Its class in $\Ext^1_\Lambda([2-\rho,1],[1,L])$ is represented by the induced map $\Pi_2\to[1,L]$, modulo maps extending over $\Pi_{2-\rho}$. For $\rho=1$ the map extends over $\Pi_1$, so the derived class vanishes. For $\rho=2$ we have $\Hom(\Pi_0,[1,L])=0$, so the class is nonzero.

\subsection{Cohomology intervals of the ladder blocks}
\label{uni:subsec:blocks}

On one segment the diagonal entry $\iota$ of the ladder is an inclusion with
\begin{equation}\label{uni:eq:a-coker}
\coker\iota=\bigoplus_{i=1}^L S_i .
\end{equation}
Consider a rectangular ladder $D=[X^{h+1}\xrightarrow{d}Y^h]$ with $h\ge0$ and $L\ge h+2$. Its superdiagonal in row $j$ is a diagonal map with scalar $\epsilon_j(i)$ on the summand $\mathsf I_i$. Thus the two components in row $j$ are
\begin{equation}\label{uni:eq:block-diff}
d_{j,j}|_{\mathsf I_i}:\mathsf I_i\hookrightarrow\mathsf I_{i-1},
\qquad
d_{j,j+1}|_{\mathsf I_i}=\epsilon_j(i)\id_{\mathsf I_i}
\quad(2\le i\le L).
\end{equation}
Give the source copy of $\mathsf I_i$ in column $j$ the index $g=i+j-1$ and the target copy in row $j$ the index $g=i+j$. Both components preserve $g$, so the differential splits into strands. Figure~\ref{fig:ladder:low-strand} shows the low strand $g=5$. The inclusion terms leave one cokernel vector at each vertex. Its outgoing coefficient is the negative of the remaining dashed coefficient, as in~\eqref{uni:eq:block-relations}. For $g\ge h+2$ the matching entries are invertible and cancel all the targets.

\begin{lemma}[The rectangular strands]\label{uni:lem:path-block}
Suppose $\epsilon_j(i)\ne0$ whenever $i+j\ge h+2$. A strand with $g\ge h+2$ is homotopy equivalent to $\mathsf I_g[1]$ if $g\le L$, and to zero otherwise. A strand with $2\le g\le h+1$ has injective differential. Its cokernel $M_g$ has one-dimensional spaces at vertices $1,\ldots,g-1$, and zero elsewhere. For suitable basis vectors $y_v$ the arrow $\alpha_v:v\to v+1$ acts by
\begin{equation}\label{uni:eq:block-relations}
 y_v\alpha_v=-\epsilon_{g-v-1}(v+1)y_{v+1}\qquad (1\le v\le g-2).
\end{equation}
Thus $M_g$ is a sum of the intervals obtained by cutting $[1,g-1]$ at each zero coefficient, and
\[
\ker d\simeq\bigoplus_{g=h+2}^L\mathsf I_g,\qquad
\coker d\simeq\bigoplus_{g=2}^{h+1}M_g.
\]
\end{lemma}
\begin{proof}
For $g\ge h+2$, each target in row $j$ has a matching source $\mathsf I_{g-j}$ in column $j+1$, with invertible scalar $\epsilon_j(g-j)$. They form an invertible triangular block. Cancelling them leaves only the source in column one, $\mathsf I_g$, when $g\le L$. This includes $h=0$, where all strands are single source summands and the cokernel is zero.

For $2\le g\le h+1$ the sources are $\mathsf I_2,\ldots,\mathsf I_g$ and the targets are $\mathsf I_1,\ldots,\mathsf I_{g-1}$. The inclusions $\mathsf I_{v+1}\hookrightarrow\mathsf I_v$ form the diagonal of a triangular map, so it is injective. At vertex $v<g$, projection onto the first $v-1$ target summands gives a triangular isomorphism from the source. The class $y_v$ from the remaining target $\mathsf I_v$ therefore spans the cokernel. At each vertex $v\ge g$ the dimensions agree. The source $\mathsf I_{v+1}$ imposes~\eqref{uni:eq:block-relations}, by its two components in~\eqref{uni:eq:block-diff}. Nonzero arrows between one-dimensional spaces can be rescaled to identities on each interval.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzcd}[row sep=2.1em,column sep=3.2em]
\mathsf I_2 \arrow[d,hook] \arrow[dr,dashed,"\epsilon_3(2)"] &
\mathsf I_3 \arrow[d,hook] \arrow[dr,dashed,"\epsilon_2(3)"] &
\mathsf I_4 \arrow[d,hook] \arrow[dr,dashed,"\epsilon_1(4)"] &
\mathsf I_5 \arrow[d,hook] \\
\mathsf I_1 & \mathsf I_2 & \mathsf I_3 & \mathsf I_4
\end{tikzcd}
\caption{The strand $g=5$ for $h\ge4$. The solid arrows are inclusions. The negatives of the dashed coefficients give the arrows of the cokernel on vertices $1,2,3,4$. For example, $y_1\alpha_1=-\epsilon_3(2)y_2$.}
\label{fig:ladder:low-strand}
\end{figure}

The only coefficients in~\eqref{uni:eq:block-relations} have $i+j=g\le h+1$. If all coefficients below $h+2$ vanish, $M_g$ is the sum of the simples at $1,\ldots,g-1$. If only odd rows can contribute there, two successive arrows involve consecutive row indices, so their product is zero. These are the two cases used for the ordinary ladders.

\Needspace{9\baselineskip}
\begin{lemma}[Independent-word calculation]\label{uni:lem:ind-block}
For $r\ge0$, take $L=r+2$. In the rectangular complex of length $r$, let the diagonal be $\iota$ and the superdiagonal in row $j$ be $c_{\ge L-j}$. Then
\begin{equation*}
\ker d=S_L,\qquad
\coker d=\bigoplus_{i=1}^{r}S_i^{\oplus(r+1-i)}.
\end{equation*}
This includes $r=0$, when the complex is $X[1]=S_2[1]$.
\end{lemma}
\begin{proof}
The coefficient in row $j$ on $\mathsf I_i$ is one exactly when $i+j\ge r+2$. For $r>0$ the last entry is the full diagonal $c_{\ge2}$. All coefficients below the threshold vanish, so Lemma~\ref{uni:lem:path-block} gives a simple at each vertex $1,\ldots,g-1$ of each low strand $2\le g\le r+1$. Vertex $i$ therefore occurs $r+1-i$ times. The kernel has the sole summand $\mathsf I_L=S_L$.
\end{proof}

\begin{lemma}[Repeated-word calculation]\label{uni:lem:rep-block}
For $s\ge1$, take $h=2s-1$, $L=2s+2$, and a rectangular complex $D$ of length $h$ with diagonal $\iota$. Its odd rows have superdiagonal $c_{\ge2}$, and row $2j$ has superdiagonal $c_{\ge L-1-2j}$ for $1\le j<s$. Write $d_D$ for its differential and $d_C$ for the differential of the square $C=[X^2\to Y^2]$ with matrix $\left(\begin{smallmatrix}\iota&c_{\ge2}\\0&\iota\end{smallmatrix}\right)$. The cohomology of $B=[X\xrightarrow{\iota}Y]$, $C$, and $D$ is killed by every internal path of two arrows. More precisely,
\[
\ker d_C=0,\qquad
\coker d_C=S_1\oplus S_L\oplus\bigoplus_{i=1}^{L-1}[i,i+1],\qquad
\ker d_D=\mathsf I_{L-1}\oplus \mathsf I_L.
\]
\end{lemma}
\begin{proof}
In $D$, every odd row has coefficient one on each source summand. Row $2j$ has coefficient one exactly when $i+2j\ge L-1=h+2$. Thus only odd rows have nonzero coefficients below the threshold, and Lemma~\ref{uni:lem:path-block} applies. It gives $\ker d_D=\mathsf I_{L-1}\oplus\mathsf I_L$ and annihilation of the cokernel by every path of two arrows. The kernel consists of the intervals $[L-1,L]$ and $[L,L]$, so the same annihilation holds for it.

For $B$ use~\eqref{uni:eq:a-coker}. In the square $C$, allow an arbitrary diagonal superdiagonal map with coefficients $\epsilon(i)$. The two copies of $\iota$ are injective, so $\ker d_C=0$ and the cokernel fits into an exact sequence
\[
0\longrightarrow\coker\iota\longrightarrow\coker d_C
\longrightarrow\coker\iota\longrightarrow0.
\]
At vertex $v$, let $y_{1,v},y_{2,v}$ be the classes of the two target generators starting there. They form a basis, one in the submodule and one lifting the quotient. The two columns give
\[
 y_{1,v}\alpha_v=0,\qquad y_{2,v}\alpha_v=-\epsilon(v+1)y_{1,v+1}.
\]
Every two-arrow path therefore acts by zero. For the repeated word all the coefficients are one. The pairs $y_{2,v},-y_{1,v+1}$ for $1\le v<L$ give the intervals $[v,v+1]$. The remaining vectors $y_{1,1}$ and $y_{2,L}$ give the two endpoint simples.
\end{proof}

\subsection{The nonzero path product on the witness}\label{app:plane-detector}\label{app:ladder:shortened}

\begin{lemma}[A consecutive interval chain]\label{lem:tools:interval-cancellation}
Let $J_1,\ldots,J_N$ be consecutive nonempty intervals partitioning
$[a,M]$. Place $J_i[i-N+2]$ in outer degree $i-N$ and join consecutive
terms by their adjacent-interval extension maps. The outer degree records the position in this chain and the internal degree the position in the projective resolution of an interval. Use the projective resolutions of Lemma~\ref{lem:ladder:strict-realization}. The totalization is $[a,M][2]$.
\end{lemma}

\begin{proof}
Write $J_i=[a_{i-1},a_i-1]$ for $i<N$, $J_N=[a_{N-1},M]$, and $\Pi_b=[b,M]$, with $a_0=a$. Resolve $J_i$ by $[\Pi_{a_i}\to\Pi_{a_{i-1}}]$ for $i<N$. In total degree $-3$ the boundary projectives form $B=\bigoplus_{i=1}^{N-1}\Pi_{a_i}$. In degree $-2$ the start projectives form $\Pi_a\oplus B$. Project the differential onto $B$. Each adjacent extension identifies its boundary projective with the next start by $\pm\id$, and each internal differential lands in the preceding start. The projected matrix is triangular with invertible diagonal. The two-term complex therefore splits as $\Pi_a[2]$ and a contractible complex.
\end{proof}

\begin{mainproof}{Proposition}{prop:ladder:detector}
Lemma~\ref{lem:ladder:strict-realization} gives the exact functor $\Psi$. In the model chain, the maps $\marr{z},\beta$ and, when present, $\delta$ join only the selected interval summands. Their projective resolutions have no horizontal maps to or from the other summands, so this chain splits off. Its intervals are $[2,L]$, $[L+1,2L]$, and $[M,M]$, preceded by the prescribed prefix intervals if $p>0$. They partition $[v_0,M]$ with exactly the shifts of Lemma~\ref{lem:tools:interval-cancellation}. Cancellation gives $[v_0,M][2]$.

In each ladder block the maps $\marr{x},\marr{u},\marr{w}_j$ preserve both segments. The projective lifts commute with the augmentations to the interval modules, so totalization computes the corresponding two-term complexes on the two segments, with the right one shifted by one. Formula~\eqref{uni:eq:a-coker} gives the basic block. Lemmas~\ref{uni:lem:path-block}--\ref{uni:lem:rep-block} give the interval decompositions of the rectangles and the square. Their intervals have at most one vertex for $\overline G_r$ and at most two for $\overline H_s$. The prefix and final collection summands have the prescribed images by construction.
\end{mainproof}

\hypertarget{proof:plane-complexes}{}\subsubsection*{The detector on the plane}

On the plane let $U=\OO(-2)$ and $V=T_{\PP^2}(-1)$, with $e_i$ the Euler quotient sections. The mutation sequence $0\to\OO\xrightarrow{(e_i)^t}V^3\xrightarrow{b}W\to0$ gives $\sum_{i=0}^2 b_i e_i=0$ and makes the $b_i$ a basis of $\Hom(V,W)$. For the plane example of Section~\ref{subsec:ladder:detector-times}, take $x=z_0^2e_1$ and $u=z_0^2e_2$. Put $\mathsf H=\Hom(U,V)=H^0(V(2))$ and denote the three witness entries by $Z_i=z_0z_1e_i$.

At $o=[1:0:0]$, the sections $e_1,e_2$ form a basis of $V_o$ and $e_0(o)=0$. Trivialize the twist by $z_0(o)=1$, and let $\phi_x,\phi_u$ be the two coordinate functionals of evaluation $\mathsf H\to V(2)_o$. Then
\[
(\phi_x(x),\phi_u(x))=(1,0),\qquad
(\phi_x(u),\phi_u(u))=(0,1),\qquad
\phi_x(Z_i)=\phi_u(Z_i)=0.
\]
The $Z_i$ are independent by Lemma~\ref{lem:sections} with $L_0=\kk z_0$, followed by multiplication by $z_1$. Evaluation at $o$ then separates $x,u$ from their span. Choose $\tau\in \mathsf H^*$ taking value one on $Z_0$ and zero on $x,u,Z_1,Z_2$.

Define a functor to the three-object model $\Lcat_{0,0}$ on adjacent morphisms by
\[
q(a)=\phi_x(a)\marr{x}+\phi_u(a)\marr{u}+\tau(a)\marr{z},\qquad
q(b_i)=\delta_{i0}\beta.
\]
For $q$ to preserve composition, its formula on the tensor product of the adjacent morphism spaces must descend along
\[
\mu:\Hom(V,W)\otimes \mathsf H\longrightarrow\Hom(U,W).
\]
Using the basis $(b_i)$ identifies the domain of $\mu$ with $\mathsf H^3$. Applying $\Hom(U,-)$ to the mutation sequence identifies the kernel with the columns $(e_i f)_i$, for $f\in H^0(\OO(2))$. On such a column the coefficient of the sole nonzero length-two composite $\beta\marr{x}$ is $\phi_x(e_0f)=0$, since $e_0(o)=0$. Thus the formula descends to $\im\mu$. Extend it linearly to $\Hom(U,W)$. This defines a linear functor on the full collection.

The two witness differentials map under $q$ to $(\marr{z},0,0)^t$ and $(\beta,0,0)$. Hence $q(K)$ splits as the model chain $[U\xrightarrow{\marr{z}}V\xrightarrow{\beta}T]$ and two copies of $V[1]$. The three realizations use this same $q$ and this same splitting. In Proposition~\ref{prop:ladder:detector} take $p=0$ and successively $r=0$, $r=1$, and $s=1$. The corresponding lines have five, seven, and nine vertices.

\begin{remark}[Shorter collections]\label{rem:tools:tail-hypotheses}
For a full strong collection $(P_1,\ldots,P_p,U,V)$, omit $T$ from the model and from $A_0$. Assume the resulting data satisfy Definition~\ref{def:tools:ladder-data} with the chain ending at $V$ as a homotopy direct summand of $q(K_{\mathrm{wit}})$. Then Theorem~\ref{thm:tools:ladder} holds with $N=p+2$. Indeed, restrict the detector to the remaining objects and restrict its representations to the line ending at $2L$. The terms indexed by the remaining collection entries give the same module intervals. The resolutions of intervals ending at $2L$ become one-term projectives. Lemma~\ref{lem:tools:interval-cancellation}, with the overall shift adjusted if $V$ is put in degree zero, gives the witness summand supported on $[v_0,2L]$. Omit the last path from the product. The path count and the number of filtration factors both decrease by one.

For $G_0$ one may also delete $\marr{u}$ and all $\marr{w}_j$ from the model, since they occur in neither the generator nor the witness. On $\PP^1$ take independent sections $x,z$ of $\OO(1)$ with zeros $y,y'$. For the pair $(\OO(-1),\OO)$ this gives $G_0=\OO(-1)[1]\oplus\OO_y$. The two arrows $2\to3\to4$ detect $\lev_{G_0}(\OO_{y'})=\Theta(G_0)=2$, the larger time in Orlov's computation~\cite[Proposition~15]{Orlov}.
\end{remark}

\section{Geometric verification of the detector}\label{app:geometric}

\subsection{Fibre evaluation for mutation pairs}
\label{app:mutation-boundary}

The projective and quadric constructions use the same fibre criterion. Two covectors at a point prescribe the coefficients of $\marr{x},\marr{u}$. The witness entries vanish at that point, so a separate functional on their span can select the coefficient of $\marr{z}$.

\Needspace{8\baselineskip}
\begin{lemma}[Choosing arrows by fibre evaluation]\label{lem:mutation:fibre-choice}
Let $U$ be a line bundle on a smooth projective variety, and suppose there is an exact sequence of vector bundles
\[
 0\longrightarrow F\xrightarrow{(j_i)}V^{\oplus d}
 \xrightarrow{(b_i)}W\longrightarrow0
\]
with $d\ge1$ and with the $b_i$ forming a basis of $\Hom(V,W)$. Fix a point $o$ and an identification $U_o=\kk$. Set $\mathsf H=\Hom(U,V)$. Assume that $\operatorname{ev}_o:\mathsf H\to V_o$ is surjective, that $\rk V>\rk F$ and $\rk V\ge2$, and that $Z\subset\ker\operatorname{ev}_o$ satisfies $\dim \mathsf H\ge\dim Z+\ell+2$ for some integer $\ell\ge0$.
There exist independent covectors $\xi,\upsilon\in V_o^*$ with $\xi(j_1(F_o))=0$. Fix any such pair and put $\phi_x=\xi\circ\operatorname{ev}_o$, $\phi_u=\upsilon\circ\operatorname{ev}_o$. The normalization
\begin{equation}\label{eq:xu-evaluation}
 (\phi_x(x),\phi_u(x))=(1,0),\qquad
 (\phi_x(u),\phi_u(u))=(0,1)
\end{equation}
has solutions $x,u\in \mathsf H$. For every pair of sections satisfying~\eqref{eq:xu-evaluation}, the following conclusions hold.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item There are markers $w_1,\ldots,w_\ell\in\ker\phi_x\cap\ker\phi_u$ whose classes modulo $Z$ are independent.
\item For any linear functional $\tau:Z\to\kk$, there is a central assignment $\pi$ with $\pi(x)=\marr{x}$, $\pi(u)=\marr{u}$, $\pi(w_j)=\marr{w}_j$ and $\pi(z')=\tau(z')\marr{z}$ for $z'\in Z$. The coefficients of $\marr{x},\marr{u}$ in $\pi$ are $\phi_x,\phi_u$, respectively. When $\ell=0$, we may also prescribe $\pi(y')=0$ for any $y'\in(\ker\phi_x\cap\ker\phi_u)\setminus Z$.
\item Take $T=W$ and set $\phi_\beta(b_i)=\delta_{i1}$. For an incoming bundle $R$, choose $r_0\in R_o$ and set $\phi_\delta(a)=a(o)(r_0)$ for $a:R\to U$. These functionals satisfy the three composition conditions of Proposition~\ref{uni:thm:extension}. When the collection starts at $U$, only the outgoing condition occurs.
\end{enumerate}
\end{lemma}
\begin{proof}
The image of $j_1:F_o\to V_o$ has dimension at most $\rk F<\rk V$, so there is a nonzero covector $\xi$ annihilating that image. Since $\rk V\ge2$, choose $\upsilon$ linearly independent of $\xi$. Surjectivity of evaluation makes $\phi_x,\phi_u$ independent on $\mathsf H$, and both vanish on $Z$. Thus~\eqref{eq:xu-evaluation} has solutions. For any such $x,u$, their classes in $\mathsf H/(\ker\phi_x\cap\ker\phi_u)$ give a basis dual to the two covectors.

The quotient $(\ker\phi_x\cap\ker\phi_u)/Z$ has dimension $\dim \mathsf H-2-\dim Z$, so it contains $\ell$ independent marker classes. Choose representatives and complete them together with a basis of $Z$ to a basis of the common kernel. Adjoin $x,u$ to get a basis of $\mathsf H$. Send $x,u$ and the markers to the corresponding model arrows, send $Z$ to $\kk\marr{z}$ by $\tau$, and send the unused basis vectors to zero. This defines $\pi$ with the required coefficients. For the additional prescription when $\ell=0$, include $y'$ among the complementary basis vectors.

For $s:U\to V$ and $a:R\to U$, the identity
\[
\phi_x(s)\phi_\delta(a)=\xi((sa)(o)(r_0))
\]
shows that the incoming coefficient depends on the composite $sa$. The same identity holds with $\phi_u,\upsilon$. Both tensors therefore factor through $\mu_-$ of Section~\ref{subsec:tools:ladder-compatibility}.

For the outgoing condition, use the basis $(b_i)$ to write the source of $\mu_+$ as tuples $(s_i)_i$ with $s_i:U\to V$. The map $\mu_+$ is the composition by $(b_i)$, so left exactness of $\Hom(U,-)$ identifies its kernel with the tuples $(j_i v)_i$ for $v:U\to F$. Since $\phi_\beta$ reads the first component, $\phi_\beta\otimes\phi_x$ takes such a tuple to $\xi(j_1(v(o)))=0$. This gives the remaining condition of Proposition~\ref{uni:thm:extension}.
\end{proof}

We can also arrange the outgoing condition with prescribed $x,u$ independent at $o$. For this we first choose the mutation basis.

\begin{lemma}[Mutation arrows at a prescribed point]\label{lem:mutation:arrow-at-point}
Let $X=\PP^n$ or $Q^n$ as in Proposition~\ref{prop:resolution}, let $m\ge3$, and put $F=V_{m-1}$ and $V=V_m$. For every point $o$ and every two-dimensional subspace $S_o\subset V_o$, some $j_1\in\Hom(F,V)\setminus\{0\}$ satisfies $j_1(F_o)\cap S_o=0$.
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:resolution}, the map
\[
 \PP(F_o)\times\PP(\Hom(F,V))\longrightarrow\PP(V_o),\qquad
 ([v],[j])\longmapsto[j(o)v]
\]
is defined everywhere and pulls back $\OO(1)$ to $\OO(1,1)$. Its fibres are finite because this line bundle is ample. The inverse image of the line $\PP(S_o)$ has dimension at most one. Its projection to $\PP(\Hom(F,V))$, of dimension $h_X-1\ge2$, therefore misses some $[j_1]$, as required.
\end{proof}

\subsection{The Koszul calculation}
\label{app:projective-choices}\label{app:projective-checks}

\begin{lemma}[Multiplication by forms with a common zero]\label{lem:sections}
Let $X=\PP^n$ or $Q^n$ be as in Proposition~\ref{prop:resolution} and $V=V_m$, $m\ge1$. If $L_0\subset H^0(\OO_X(1))$ has a common zero, the multiplication map
\[
L_0\otimes H^0(V)\longrightarrow H^0(V(1))
\]
is injective.
\end{lemma}

\begin{proof}
By~\eqref{eq:steiner-resolution} and the acyclicity of $\OO_X(-1)$, we have $H^0(V)=\kk^{a_m}$. After twisting~\eqref{eq:steiner-resolution} by one, the kernel of the full multiplication map consists of the images of constant vectors in $\kk^{a_{m-1}}$ under the matrix of linear forms in the resolution. If such an image lies in $L_0\otimes\kk^{a_m}$, evaluating at a common zero of $L_0$ makes it zero. The matrix is injective on that fibre because $V$ is locally free, hence the constant vector was zero.
\end{proof}

\begin{lemma}[The Koszul summand]\label{lem:projective:koszul-selection}
In the projective-space witness of Section~\ref{subsec:witness}, the $n^2-1$ central entries
\[
Z_{i,a}=\eta_H\lambda_a j_i f\qquad(1\le i\le n+1,\ 1\le a\le n-1)
\]
are independent and vanish at $o=[1:0:\cdots:0]$. Suppose~\eqref{eq:size} holds. For any pair $x,u$ satisfying~\eqref{eq:xu-evaluation} for the covectors of Lemma~\ref{lem:mutation:fibre-choice} at $o$, one can choose $\ell$ markers and a functor
\[
q:\add(\mathcal E_m)\longrightarrow\add(\Lcat_{n-2,\ell})
\]
giving compatible ladder data. The central assignment selects $z=Z_{1,n-1}$.
\end{lemma}

\begin{proof}
The sections $j_i f$ are independent by Proposition~\ref{prop:resolution}. The forms $\lambda_a$ have a common zero on the line $L_{\mathrm K}$. Apply Lemma~\ref{lem:sections} to their span, then multiply by the nonzero form $\eta_H$, to obtain independence of all $Z_{i,a}$. They vanish at $o$ since $\eta_H(o)=0$.

Let $Z$ be their span. The evaluation at $o$ is surjective by global generation of $V(2)$, and $\rk F<\rk V$. Trivialize the twists by $z_0$ at $o$. In Lemma~\ref{lem:mutation:fibre-choice}, use the functional on $Z$ reading the entry $Z_{1,n-1}$ and killing all other entries. The size bound~\eqref{eq:size} gives at least $\ell$ independent markers. The functional on the outgoing morphisms reads $b_1$ and the incoming functional, when $n>2$, evaluates linear forms at $o$. The lemma verifies all three composition conditions.

For the prefix, write $\delta_j$ for the model arrow from the term labelled by $\OO(-j)$ to the term labelled by $\OO(1-j)$. For $3\le j\le n$ prescribe
\begin{equation}\label{eq:prefix-evaluation}
\lambda\longmapsto \lambda(o_j)\delta_j,\qquad o_j=[0:\cdots:1:\cdots:0],
\quad z_{j-3}(o_j)=1 .
\end{equation}
The last prefix functional at $j=3$ is the specified incoming functional at $o$. The earlier ones are unrestricted, so Proposition~\ref{uni:thm:extension} gives $q$.

At $o_j$ the only nonzero Koszul form is $\lambda_{j-2}$. The differential on the wedge indices in the image is contraction by $\varepsilon_{j-2}^*$. In the basis of wedges it removes that factor, with a sign, or gives zero. Its nonzero values on distinct basis wedges are distinct up to sign. Starting at $\varepsilon_1\wedge\cdots\wedge\varepsilon_{n-1}$ and applying these contractions in order removes $\varepsilon_{n-2},\ldots,\varepsilon_1$, leaving $\varepsilon_{n-1}$. This copy of $U$ maps to the copy of $V$ indexed by $1$ via the entry $Z_{1,n-1}$. That copy of $V$ maps to $W$ via $b_1$. At every step the selected column maps only to the selected row, and the other columns have zero coefficient in that row. The selected terms therefore give a direct summand of $q(K_{\mathrm{wit}})$ as a complex. Normalizing the signs identifies it with the model chain. In dimension two the summand begins with $U$.
\end{proof}

For $\ell=0$ one can also prescribe $q(y')=0$ for a section $y'\in(\ker\phi_x\cap\ker\phi_u)\setminus Z$. Include $y'$ in the basis completion of the common kernel in Lemma~\ref{lem:mutation:fibre-choice}. This keeps the assignments on $Z$ and the composition conditions.

\subsection{The Clifford calculation}
\label{app:quad-coordinates}

We use the spaces \(\Sigma_j\) and the Clifford matrix \(\mathcal D\) of Section~\ref{sec:quad:statement}. At the coordinate points \(o_+\) and \(o_-\) the operators are \(\mathcal D(o_+)=C_1\) and \(\mathcal D(o_-)=A_1\), respectively. We trivialize twists at these points by \(x_1\) and \(y_1\).

\paragraph{Exactness and ranks.}
\label{app:spinor-rank}

Polarize $\varphi$ by
\[
\mathfrak b(v,v')=\varphi(v+v')-\varphi(v)-\varphi(v').
\]
As $v'$ ranges over a basis of the ambient quadratic space, nondegeneracy ensures that the open sets $\mathfrak b(v,v')\ne0$ cover $Q$. On each such open set, trivialize the twists and put $D=\mathcal D(v)$ and $D'=\mathcal D(v')/\mathfrak b(v,v')$. The Clifford identities give
\[
D^2=0,\qquad DD'+D'D=\id.
\]
The operator $DD'$ restricts to the identity on $\ker D$, so $\ker D=\im D$. Thus $DD'$ is an idempotent with image $\im D$. This image is a subbundle, proving exactness of the spinor sequences. In even dimension $DD'$ preserves parity, giving the same conclusion on each parity space. The ranks of the images are locally constant on the connected quadric. Compute them at $o_+$, where $C_1$ sends wedges without $e_1$ to wedges with $e_1$. There are $2^{\kappa-1}$ such wedges in odd dimension and $2^{\kappa-2}$ in each parity in even dimension.

\paragraph{The vacuum row.}

We use the Clifford kernel $S_a$ and the spaces $\Sigma_j$ defined in Section~\ref{sec:quad:statement}. The identity $\ker\mathcal D=\im\mathcal D$ above gives~\eqref{eq:quad:spinor-sequence} and its splice~\eqref{eq:quad:prefix}. In even dimension the last matrix used to form the vacuum row acts from the odd space $\Sigma_{n-3}$ to the even space $\Sigma_{n-2}$.

Let $\operatorname{vac}$ select the coefficient of $1$ in $\Sigma_{n-2}$. Only the contractions $A_i$ can contribute a vacuum coefficient from a positive exterior degree, and each does so on $e_i$. In odd dimension, $\epsilon$ also fixes the vacuum. Thus the row $\operatorname{vac}\mathcal D$ on $\Sigma_{n-3}$ has the independent nonzero entries
\begin{equation}\label{eq:quad:row}
 y_1,\ldots,y_\kappa,x_0\quad(n\text{ odd}),\qquad y_1,\ldots,y_\kappa\quad(n\text{ even}).
\end{equation}
Set $\mathcal I=\{e_1,\ldots,e_\kappa\}$ in even dimension and adjoin $e_\varnothing$ in odd dimension. The corresponding column forms are $\lambda_{e_i}=y_i$ and, in odd dimension, $\lambda_{e_\varnothing}=x_0$. They all vanish at $o_+$. The number of these column forms is
\[
 |\mathcal I|=\frac{n+3}{2}\quad(n\text{ odd}),\qquad |\mathcal I|=\frac{n+2}{2}\quad(n\text{ even}).
\]

\begin{lemma}[The spinor summand]\label{lem:quad:path}
Let $n\ge3$, $m\ge2$ and $\ell\ge0$ satisfy~\eqref{eq:quad:size}. Use the complex $K_{\mathrm{wit}}$ of Section~\ref{sec:quad:witness} for the spinor $S_a$ fixed in Section~\ref{sec:quad:statement}, a nonzero $f\in H^0(V_{m-1})$, and a mutation basis $(j_i)$. Its $h_Q|\mathcal I|$ nonzero central entries are independent and vanish at $o_+$. For any pair $x,u$ normalized by~\eqref{eq:xu-evaluation} for the covectors of Lemma~\ref{lem:mutation:fibre-choice} at $o_+$, there are $\ell$ markers and a functor
\[
q:\add(\mathcal E_m^a)\longrightarrow\add(\Lcat_{n-2,\ell})
\]
giving compatible ladder data in $\mathcal A_m^a$. The central assignment selects $z=\eta_Hy_1j_1f$. The model chain splits off $q(K_{\mathrm{wit}})$ as a complex for any extension of the central assignment satisfying Lemma~\ref{lem:mutation:fibre-choice}.
\end{lemma}
\begin{proof}
Write $h_Q=n+2$ as in Section~\ref{sec:quad:mutations}. In any mutation basis $j_1,\ldots,j_{h_Q}$ the sections $j_i f$ are independent by Proposition~\ref{prop:resolution}. Apply Lemma~\ref{lem:sections} to the span of the forms in~\eqref{eq:quad:row}, with common zero $o_+$. Multiplication by the hyperplane equation $\eta_H=x_1$ is injective on sections of a bundle on the integral variety $Q$. The central entries
\[
 Z_{i,\gamma}=\eta_H\lambda_\gamma j_i f\qquad
 (1\le i\le h_Q,\ \gamma\in\mathcal I)
\]
are therefore independent and vanish at $o_+$. Their span $Z$ has dimension $|\mathcal I|h_Q$.

Apply Lemma~\ref{lem:mutation:fibre-choice} at $o_+$, trivializing the twists by $\eta_H$ and using global generation of $V(2)$ and the rank inequalities in Section~\ref{sec:quad:mutations}. Choose $\tau$ to select
\[
Z_{1,e_1}=\eta_Hy_1j_1f
\]
from the witness entries, so its image under $\pi$ is $\marr{z}$. For every normalized $x,u$, the lemma supplies the markers and the central assignment $\pi$, with coefficients $\phi_x,\phi_u$ at $\marr{x},\marr{u}$. The hypothesis~\eqref{eq:quad:size} gives $d_m-\dim Z-2\ge\ell$, as required for the markers.

The outgoing functional selects $b_1$. Follow the selected coefficient copies backward from the last line-bundle copy, which must be $e_1$ because $\pi$ reads $Z_{1,e_1}$. For $n\ge4$, take $R=\OO(-3)$ and use the unit vector in its fibre at $o_+$ for the incoming functional. The last of the $n-3$ linear maps then evaluates to $C_1$, with $C_1(1)=e_1$. On the earlier maps, alternate $o_-$ and $o_+$ backward, starting with $o_-$ so that $A_1(e_1)=1$. Thus the starting copy is $e_1$ when $n-3$ is even and $1$ when it is odd. For $n=4$ this is the path in~\eqref{eq:quad:fourfold-path}. For $n=3$ there are no internal line maps, so the starting copy is $e_1$.

Let $v$ be the starting wedge and $\iota$ the initial spinor inclusion. Evaluate at $o=o_-$ if $v=1$, and at $o=o_+$ if $v=e_1$. Since $A_1(1)=C_1(e_1)=0$, fibre exactness gives $v\in\ker\mathcal D(o)=\im\iota(o)$ after trivializing the twist. Choose a lift $r_v$ in the spinor fibre. The functional $a\mapsto a(o)(r_v)$ on $\Hom(S_a(1-n),\OO(1-n))$ has value $e_I^*(v)$ on the component $e_I^*\circ\iota$, where $e_I^*$ is the exterior coordinate. It therefore selects exactly the starting copy. In dimension three this is the incoming functional with $R=S_a(-2)$, evaluated at $o_+$. In higher dimension it is one of the earlier prefix functionals, which are free. Lemma~\ref{lem:mutation:fibre-choice} verifies the composition conditions at $o_+$, and Proposition~\ref{uni:thm:extension} gives $q$.

In the full exterior basis, $C_1$ sends each wedge without $e_1$ to the corresponding wedge with $e_1$, up to sign, and kills the wedges with $e_1$. The operator $A_1$ reverses these pairs and kills the wedges without $e_1$. Thus the selected pair $(1,e_1)$ has no other incoming or outgoing entry at any step, including after restriction to the relevant parities. At the last line-bundle term, the central assignment sends only the $(i,\gamma)=(1,e_1)$ entry of~\eqref{eq:quad:centralwitness} to $\marr{z}$, with every other entry sent to zero. The outgoing functional is zero on $b_i$ for $i\ne1$, so it also isolates the selected copy of $V$.

The selected copies in the image of the source complex form the path
\[
 q(S_a(1-n))\to q(\OO(1-n))\to\cdots\to q(U)\xrightarrow{\marr{z}} q(V)\xrightarrow\beta q(W).
\]
There is one selected line-bundle copy for each twist from $1-n$ through $-2$. The remaining coefficient copies form a separate subcomplex, so projection onto and inclusion of this path are chain maps whose composite is the identity. Rescaling the copies to absorb basis signs identifies the path with $K_{\Lcat}$. Its $1+(n-2)+2=n+1$ positions give $p=n-2$ and $N=n+1$ in either parity.
\end{proof}

\subsection{The enlarged ruling matrices}
\label{app:hirz:bundle-detector}

\begin{mainproof}{Proposition}{prop:hirz:bundle-detector}
Use the model functor $q$ of Theorem~\ref{thm:hirz:ladder-times}. The square complexes represent their cokernels and the rectangular complexes represent their kernels shifted by one. Shifting a summand only shifts its cohomology, so we may test the enlarged complexes themselves.

\subsubsection{The added terms.}
The extra source entries lie in $s_1H^0(V)\subset\Hom(R,V)$. Their restrictions to $F_0$ vanish, so the incoming coefficients defining $q$ both vanish. Thus in every realization the added columns split off, giving
\[
\Phi\widehat D(\mathbf c)\simeq
\Phi D(\mathbf c)\oplus(\Phi R)^{\oplus h\nu}[1].
\]
For $Q=B,C$, projection to the original square gives a triangle
\[
T^{\oplus m_Q}\longrightarrow\widehat Q\longrightarrow Q
\longrightarrow T^{\oplus m_Q}[1],
\qquad m_B=e,\quad m_C=2e,\quad e=h^0(T).
\]
On either segment the square differential is injective, since it is triangular with the inclusion $\iota$ on the diagonal. Thus $\Phi Q$ has cohomology only in degrees $-1,0$. The object $\Phi T=S_M[2]$ is concentrated in degree $-2$, so the long exact sequence gives
\[
H^{-2}(\Phi\widehat Q)=S_M^{\oplus m_Q},\qquad
 H^j(\Phi\widehat Q)\simeq H^j(\Phi Q)\quad(j\ne-2).
\]
For $\widehat G_0$ use $r=0$ and $p=1$. Then $\Phi R=S_1[-1]$. Proposition~\ref{prop:ladder:detector} gives the summand $[1,5][2]$ and semisimplicity for the original blocks. The extra terminal simples preserve semisimplicity.

\subsubsection{The modified segment maps.}
For the longer words set $h=2s-1$, so $L'=h+3$. Use the objects of the repeated detector for $p=1$, in particular $\Phi R=[0,1][-1]$, and its maps for $\marr{x},\delta,\marr{z},\beta$. On each segment $c_{\ge t}$ is the diagonal map that acts by the identity at indices $i\ge t$ and by zero below $t$. Thus $c_{\ge2}$ is the full diagonal and $c_{=2}=c_{\ge2}-c_{\ge3}$ is its index-two component. Put $t_j=L'-1-2j\ge3$ for $1\le j<s$.

The two ends of the witness impose different conditions. On the left, $\delta$ enters the index-two summand, so each $\marr{w}_j$ must vanish there to give $\marr{w}_j\delta=0$. On the right, $\beta$ reads the index-one summand, which every same-index diagonal map misses. This leaves freedom at index two on the right. Write $F=c_{\ge2}$, $E_2=c_{=2}$, and $C_j=c_{\ge t_j}$. The ladder entries act as follows.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Entry & Left segment & Right, odd word & Right, even word\\
\midrule
$u$ & $F$ & $F$ & $F-E_2$\\
$m_j$ $(1\le j<s)$ & $C_j+E_2$ & $C_j$ & $C_j$\\
$v$ & $F$ & $F$ & $F$\\
\bottomrule
\end{tabular}
\end{center}
The differences $m_j-u$ and $v-u$ give the maps for $\marr{w}_j$ and $\marr{w}_0$. Every other marker maps to zero. Since $t_j\ge3$, the differences vanish at index two on the left. On the even right, removing $E_2$ from $u$ kills the first arrow on the cokernel of the square. The last source column of the rectangle meets only the final superdiagonal entry. Using $v=u+w_0$ there restores its index-two pivot. These assignments preserve the chain-map relations of Lemma~\ref{lem:ladder:strict-realization}. Applying Lemma~\ref{lem:tools:interval-cancellation} to $\delta,\marr{z},\beta$ gives the witness summand $[0,M][2]$.

\subsubsection{The segment cohomology.}
For the rectangles the changes from the repeated-word calculation concern only the coefficients $\epsilon_j(2)$ with $j<h$. They are below $i+j=h+2$, so Lemma~\ref{uni:lem:path-block} gives the same kernel $\mathsf I_{L'-1}\oplus\mathsf I_{L'}$. In the cokernel a change at index two alters only $1\to2$ by~\eqref{uni:eq:block-relations}. All two-arrow paths starting at vertex two or later still kill the left cokernel. On the right nonzero coefficients below the threshold can occur only in odd rows, so every two-arrow path kills the cokernel. The kernels have intervals of at most two vertices. The same two-arrow bound holds for the square blocks by the calculation with arbitrary diagonal coefficients in Lemma~\ref{uni:lem:rep-block}.

On the even right segment the first arrow also acts by zero. The kernel starts at $L'-1$. In the rectangular cokernel, a low strand $g$ can use the first arrow only through $\epsilon_{g-2}(2)$, where $3\le g\le h+1$. These rows precede the last one and have coefficient zero at index two. The square $C$ uses $c_{\ge2}-c_{=2}$ there, so its coefficient at two also vanishes. The basic block has semisimple cokernel.

On the left rectangular cokernel the path $1\to2\to3$ has rank $s-1$. It vanishes for $s=1$ and survives for $s>1$, which accounts for its exclusion from the general path partition. Indeed it survives on strand $g$ precisely when $4\le g\le h+1$ and $\epsilon_{g-2}(2)\epsilon_{g-3}(3)\ne0$. The first coefficient is one. Since $3+(g-3)=g<h+2$, the second is one exactly when $g-3$ is odd. Thus the surviving strands are $g=4,6,\ldots,2s$. At $s=1$ the rectangular cokernel is $S_1$ and the path acts by zero. This accounts for starting the two-arrow paths on the left at vertex two.

\subsubsection{The paths.}
For $\widehat G_0$, every arrow acts by zero because the generator cohomology is semisimple. In the two longer families, the first path $0\to2$ has one endpoint outside the prefix $[0,1]$ and the other outside the left segment. Every path internal to the left segment has two arrows and starts at vertex two or later. The paths internal to the right segment have two arrows except for its first arrow in the partition for $\widehat H_s^{\mathrm{even}}$. These paths act by zero by the preceding calculation. Each remaining path crosses between the two segments or ends at the terminal vertex, so its endpoints lie in different supports.
\end{mainproof}

\Needspace{7\baselineskip}
\paragraph{Acknowledgements.}
I used OpenAI's ChatGPT as an aid in exploring mathematical arguments
and preparing the manuscript. I also used Anthropic's Claude for selected
reviews and mathematical checks. I take full responsibility for the
mathematical content and the final text.

\bigskip
\noindent\textsc{Nuno Filipe Cardoso}\\*[2pt]
\textit{Email address:} \href{mailto:nuno.caardoso@gmail.com}{\texttt{nuno.caardoso@gmail.com}}

\end{document}